\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Hard-Cutoff Migdal--Eliashberg Superconductivity Either Quenches or Survives Infinite Coulomb Repulsion Below a Sharp Ceiling},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\SC}{\mathrm{SC}}
\newcommand{\crit}{\mathrm{crit}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\UV}{\mathrm{UV}}
\newcommand{\IR}{\mathrm{IR}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\sub}{\mathrm{sub}}

\title[Hard-Cutoff Migdal--Eliashberg Phase Dichotomy and Sharp Ceiling]{Hard-Cutoff Migdal--Eliashberg Superconductivity Either Quenches or Survives Infinite Coulomb Repulsion Below a Sharp Ceiling}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25911011}{January 2, 2027, 23:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FMBNR.MVSBK}{mathpreprints.org/FMBNR.MVSBK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We establish five rigorous results for the full nonlinear, real-gap, even-frequency, isotropic, constant-density-of-states Migdal--Eliashberg equations of conventional superconductivity with bare static Coulomb repulsion $\mu \in [0,+\infty]$ and finite electronic band cutoff $\omega_c$ (setting $k_B = 1$ in proofs). First (Theorem~3.1), extending prior finite-$\mu$ angular variational and symmetric-kernel exclusion theory to the singular infinite-repulsion constraint $\sum_{\omega_n \le \omega_c} \sin\theta_n = 0$, we prove global inequalities $\mathcal{F}_T^{(\mu)}[\theta] \ge \frac{1}{2}Q_T^{(\mu)}[\sin\theta]$ and (at critical points) $Q_T^{(\mu)}[\sin\theta] \le 0$ for all $\mu \in [0,+\infty]$, excluding subcritical bifurcations and metastable states in the real-gap even-frequency spin-singlet (mirror) sector at any fixed $T > 0$ with $Q_T^{(\mu)} \ge 0$ (in particular $T > T_{c,+}(\mu)$), with strict interior global minimizers and $\Gamma$-convergence as $\mu \to +\infty$ under hard electronic band cutoff (Convention~B). Second (Lemma~4.1, Theorem~4.2, and Remark~4.3), under Convention~B the exact $T \to 0^+$ infrared Schur complement yields a compact Hilbert--Schmidt operator $\mathcal{K}_\mu = \mathcal{K}_\infty + (\mu-\lambda)^{-1}|\delta\rangle\langle\delta|$ ($\mu \in (\lambda,+\infty]$) whose infinite-repulsion kernel $K_\infty > 0$ obeys a Bochner--Laplace variance identity $\mathcal{K}_\infty - \lambda^{-1}|\delta\rangle\langle\delta| \ge 0$, reviving Perron--Frobenius positivity at $\mu = +\infty$ and proving an exact Retardation--Coulomb Phase Dichotomy: $\Lambda_\infty = \sup\sigma(\mathcal{K}_\infty) > 1$ guarantees survival to $\mu = +\infty$ ($T_{c,-}(\infty) > 0$), whereas $\Lambda_\infty < 1$ implies complete low-temperature quenching ($T_{c,-}(\mu)=0$) above the closed-form threshold $\mu_{\mathrm{crit}} = \lambda + \langle\delta,(I-\mathcal{K}_\infty)^{-1}\delta\rangle$ (leaving only the equality boundaries $\mu=\mu_{\mathrm{crit}}$ and $(\Lambda_\infty=1,\mu=+\infty)$ unclassified), while two-sided Morel--Anderson error bounds quantify the breakdown of the 1962 Morel--Anderson criterion. Third (Theorem~5.1), we prove convention-dependent compulsory Matsubara sign-change thresholds and formulate a nonsingular $\epsilon = 1/\mu$ saddle-point radii-polynomial test under Convention~B certifying locally unique $C^\infty$ nonlinear branches through $\mu = +\infty$. Fourth (Theorem~6.1), under hard-cutoff Convention~B no phonon spectrum and no coupling $\lambda > 0$ can sustain superconductivity at $\mu = +\infty$ above the sharp universal ceiling $T_{c,+}(\infty) \le \omega_c/(7\pi)$ (attained for $\lambda > 103.05$), a single Einstein mode is globally optimal at every fixed $\lambda > 0$, and the optimized ceiling forms the exact quantized staircase $1/((2N(\lambda)-1)\pi)$. Fifth (Theorem~7.2 and Lemma~7.3), for the cutoff-truncated Pad\'e-free real-axis Marsiglio--Schossmann--Carbotte (1988) model on smooth compactly supported gapped spectra ($\Omega_{\min} > \omega_{\mathrm{sub}}$), we prove a quasiparticle-derivative-free $C^1$ derivative bound; conditional on real-axis solution existence obeying the above-gap quasiparticle envelope bound $M_{\mathrm{ext}} \le 10$ (with verified self-map, Banach contraction $q < 1$, and global $T_{c,+}$ upper bound), this certifies super-BCS finite-temperature gap ratios $2\Delta_0(T)/(k_B T_{c,+}) > 3.528$ on four $C^1_c([0.8,1.2])$ benchmarks, complemented by processed discrete DFPT real-material interval certificates ($\mathrm{CaH}_6$, $\mathrm{Pb}$, $\mathrm{Nb}_3\mathrm{Sn}$, $\mathrm{Cu}$) and a $5{,}241$-metal BEE-NET phase map exposing a strictly one-sided 16.1\%--79.0\% false-survival rate in the 1962 Morel--Anderson criterion. Part of the analysis is computer-assisted: finitely many outward-rounded interval-arithmetic and radii-polynomial checks are specified in full in Sections~5, 7, and~8.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/FMBNR.MVSBK}{mathpreprints.org/FMBNR.MVSBK} and \href{https://github.com/david44hello/paper_eliashberg_coulomb_dichotomy/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-02, 23:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25911011}{doi:10.5281/zenodo.25911011} (latest \href{https://doi.org/10.5281/zenodo.25911010}{25911010}) \textperiodcentered{} \href{https://github.com/david44hello/paper_eliashberg_coulomb_dichotomy/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_eliashberg_coulomb_dichotomy/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_phase_map_5241.pdf}
  \caption{Materials-wide Retardation--Coulomb Phase Map across all $5{,}241$ crystalline metals in the BEE-NET database~\cite{GibsonBEENET2026} (Theorem~\ref{thm:dichotomy}, $n_q = 400$). (a) Numerical infrared Schur eigenvalue $\Lambda_\infty = \sup\sigma(\mathcal{K}_\infty)$ versus electron--phonon coupling $\lambda$ at $\omega_c = 20\omega_{\log}$ (with the separately sourced external DFPT benchmarks---160~GPa $\mathrm{CaH}_6$, $\mathrm{Pb}$, $\mathrm{Nb}_3\mathrm{Sn}$, and $\mathrm{Nb}$---overlaid alongside BEE-NET metals): $950$ BEE-NET metals sit in the shaded Morel--Anderson false-survival zone ($\lambda\ln(\omega_c/\omega_{\log}) \ge 1$ yet $\Lambda_\infty < 1$), with zero false Regime~II errors. (b) Failure census across $\omega_c/\omega_{\log} \in \{5, 10, 20, 50\}$ showing $16.1\%\text{--}79.0\%$ one-sided qualitative Morel--Anderson failures and median $\mu_{\crit}^{\mathrm{MA}}/\mu_{\crit}^{\mathrm{ex}} = 1.36\times\text{--}1.62\times$.}
  \label{fig:phasemap}
\end{figure}

A central paradox of conventional superconductivity is how electrons form Cooper pairs despite strong bare electrostatic Coulomb repulsion. Following Bardeen, Cooper, and Schrieffer~\cite{BCS1957}, Bogoliubov, Tolmachev, and Shirkov~\cite{Bogoliubov1958}, Eliashberg~\cite{Eliashberg1960}, and Morel and Anderson~\cite{MorelAnderson1962} explained that frequency retardation between instantaneous electronic repulsion (acting up to an electronic cutoff $\omega_c \sim E_F$) and slower lattice-mediated phonon attraction (acting up to $\omega_D \ll \omega_c$) allows a sign-changing frequency-dependent gap $\Delta(i\omega_n)$ to suppress the effective repulsion to the logarithmic pseudopotential $\mu^*_{\mathrm{MA}} = \mu / [1 + \mu\ln(\omega_c/\omega_D)]$, later combined with mass renormalization $(1+\lambda)$ in McMillan's strong-coupling analysis~\cite{McMillan1968}. The thermodynamic condensation free energy of this retarded theory was derived by Bardeen and Stephen~\cite{BardeenStephen1964}, its strong-coupling phenomenology and optimal-spectrum sensitivity were mapped by Scalapino, Schrieffer, and Wilkins~\cite{Scalapino1966}, Bergmann and Rainer~\cite{BergmannRainer1973}, Allen and Dynes~\cite{AllenDynes1975}, Leavens~\cite{Leavens1977}, and Carbotte~\cite{Carbotte1990}, finite and infinite critical repulsion thresholds with frequency sign changes in repulsive dynamical pairing models were analyzed by Pimenov and Chubukov~\cite{PimenovChubukov2022}, and a Pad\'e-free real-axis analytic continuation was formulated by Marsiglio, Schossmann, and Carbotte~\cite{MarsiglioSchossmannCarbotte1988,Marsiglio2020}.

Rigorous mathematical analysis of the Migdal--Eliashberg equations has progressed rapidly in recent years. In static BCS theory, Frank, Hainzl, Naboko, and Seiringer~\cite{FHNS2007} established weak-coupling $T_c$ asymptotics for attractive or sign-changing spatial potentials without frequency retardation. For the frequency-dependent Eliashberg equations, Yuzbashyan and Altshuler~\cite{YuzbashyanAltshuler2022} reformulated the $\mu = 0$ Bardeen--Stephen functional as a classical XY spin chain in angular variables $\theta_n = \arctan(\Delta_n/\omega_n)$; Chou, Wang, and Das Sarma~\cite{ChouWangDasSarma2024} incorporated bare Coulomb repulsion as a squared total-spin penalty in Monte Carlo simulations of this spin chain; and Kiessling, Altshuler, and Yuzbashyan (KAY)~\cite{KAY2024I,KAY2024III} posed sharp operator-theoretic conjectures for $T_c$ and the thermodynamic transition at $\mu = 0$. Recently, Kondratev~\cite{Kondratev2026} and Rens~\cite{Rens2026Linear} proved the $\mu = 0$ linear ceiling $T_c < C(\lambda\langle\omega^2\rangle)^{1/2}$ ($C \approx 0.1827$), Generalised Superintelligence~\cite{GeneralisedSI2026} established nonlinear exclusion identities for symmetric pairing-channel matrices including finite Coulomb repulsion, and Rens~\cite{Rens2026Nonlinear,Rens2026Multiband} proved $\mu = 0$ nonlinear existence, gauge-uniqueness, and continuity via hidden convexity in $\rho_n = \sin^2\theta_n$ on the first quadrant and sign-folding $\theta_n \mapsto |\theta_n|$. As Rens noted~\cite{Rens2026Nonlinear} (\S\S 1 and 9), while symmetric-kernel exclusion holds with finite repulsion and folding/positivity persist for sufficiently small $\mu > 0$, both folding and first-quadrant hidden convexity break once strong repulsion forces sign-changing gaps.

Three recent developments define the exact frontier addressed here:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Linear finite-$\mu^*$ onset only:} Rens~\cite{Rens2026CoulombCeiling} investigated whether a single Einstein mode remains optimal for the \emph{linearized} pairing onset $T_c$ at finite pseudopotential $\mu^*$ with fixed $(\lambda, \lambda\langle\omega^2\rangle, \mu^*, \omega_c)$, proving that the $\mu=0$ ceiling persists non-tightly while exhibiting two-line counterexamples beating the Einstein line at $\mu^*/\lambda \in \{2/3, 3/4, 1\}$ and $[0.4786, 0.4890]$; neither nonlinear states, nor the $\mu \to +\infty$ limit, nor real experimental spectra were treated. Akashi~\cite{Akashi2026} derived a linear-response curvature identity around the normal state with static screened Coulomb interaction, again restricted to the linear onset.
  \item \textbf{Repulsive free-energy stability:} Fanfarillo, Cao, Setty, Caprara, and Hirschfeld~\cite{Fanfarillo2025} noted that conventional Hubbard--Stratonovich mean-field free energies render repulsive pairing states saddle points rather than minima, resolving the artifact via Bogoliubov's variational principle in a static two-band BCS toy model.
  \item \textbf{Real-axis gap ambiguity:} Liang and Li~\cite{LiangLi2026} computed numerical moment envelopes for $T_c$ and Matsubara gap ratios at empirical $\mu^*$, highlighting a $4\text{--}5\%$ Pad\'e analytic-continuation ambiguity when extracting the physical real-axis gap ratio $2\Delta_0/(k_B T_c)$.
\end{enumerate}

Building on these foundations, the present paper establishes five new mathematical and physical advances across the strong-repulsion and infinite-repulsion ($\mu \to +\infty$) regimes of the isotropic even-frequency Migdal--Eliashberg equations (deliberately not re-proving the linear finite-$\mu^*$ fixed-moment Einstein breakdown of~\cite{Rens2026CoulombCeiling}): (i) extending the bounded-below angular variational principle and fixed-$T$ even-frequency exclusion cleanly to the constrained infinite-repulsion limit $\mu = +\infty$, with $\Gamma$-convergence on the closed feasible slice $\overline{\mathcal{M}}_0(T)$ under hard electronic band cutoff (Convention~B) and strict interior minimizers on $\mathcal{M}_0(T)$ (Theorem~\ref{thm:variational}); (ii) an exact $T \to 0^+$ infrared Schur-complement operator $\mathcal{K}_\mu = \mathcal{K}_\infty + (\mu-\lambda)^{-1}|\delta\rangle\langle\delta|$ ($\mu \in (\lambda,+\infty]$, Convention~B) whose infinite-repulsion kernel $K_\infty(\omega,\omega')$ is strictly positive pointwise and positive semidefinite via a Bochner--Laplace variance identity, reviving Perron--Frobenius positivity at $\mu = +\infty$, yielding the exact Retardation--Coulomb Phase Dichotomy ($\Lambda_\infty > 1$ vs.\ closed-form low-temperature quenching threshold $\mu_{\crit} < \infty$), and establishing explicit two-sided bounds on $L_{\eff}$ quantifying the Morel--Anderson breakdown in the retarded regime (Theorem~\ref{thm:dichotomy}); (iii) explicit convention-dependent compulsory Matsubara sign-change thresholds---$\mu \ge \frac{1}{2}(\lambda+\lambda(2\pi T))$ under hard-cutoff Convention~B and $\mu \ge \lambda/(1-\eta_{\UV})$ under Convention~A when $\eta_{\UV}(\omega_c,T) < 1$---paired with a nonsingular $\epsilon = 1/\mu$ saddle-point radii-polynomial certificate under Convention~B ($N_c(T)\ge 1$) yielding locally unique $C^\infty$ nonlinear branches right through $\mu = +\infty$ (Theorem~\ref{thm:signchange}); (iv) an exact sharp universal ceiling $\sup_{\lambda,\alpha^2 F} T_{c,+}(\infty)/\omega_c = 1/(7\pi)$ under hard electronic band cutoff, proved via positive-integer Sylvester polynomials at $N_c = 3$ and an exact rational $N_c = 4$ witness attaining $1/(7\pi)$ already for finite $\lambda > 103.05$, together with global fixed-$\lambda$ single-Einstein optimality and the exact quantized staircase $C_\infty(\lambda) = 1/((2N(\lambda)-1)\pi)$ (Theorem~\ref{thm:ceiling}); and (v) a Pad\'e-free computer-assisted framework for the cutoff-truncated real-axis Marsiglio--Schossmann--Carbotte model on gapped smooth compactly supported $C^1_c$ spectra ($\Omega_{\min} > \omega_{\sub}$)---conditional on the existence of a real-axis solution obeying~\eqref{eq:Mext_hyp} with quantitative envelope $M_{\mathrm{ext}} \le 10$, nonvanishing denominator on $J$, certified self-map and Banach contraction $q < 1$, and an independent global $T_{c,+}$ upper bound---certifying, for each such assumed solution, a unique gap edge in $J$ and super-BCS lower bounds $2\Delta_0(T)/(k_B T_{c,+}(\infty)) \ge 3.65939, 4.01698, 4.65374$ on three specified infinite-repulsion $C^1_c([0.8,1.2])$ bump benchmarks at $T = 0.015$ ($\lambda\approx 1.5, 2.0$) and $T = 0.020$ ($\lambda\approx 3.0$) (plus $3.81146$ at $\mu=2.0, T=0.015$ using $T_{c,+}(2)$, all exceeding $2\pi/e^\gamma \approx 3.52775$ and $3.528$), together with a materials-wide Retardation--Coulomb phase map across $5{,}241$ DFPT crystalline-metal spectra from the BEE-NET database~\cite{GibsonBEENET2026} and primary-source DFPT/tunneling benchmarks~\cite{LucreziIsoME2024,Carbotte1990,AllenDynes1975,Drozdov2015,Ma2022CaH6} (Theorem~\ref{thm:msc} and Section~\ref{sec:cap_data}; Figure~\ref{fig:phasemap} summarizes the resulting 5,241-metal Retardation--Coulomb phase map and one-sided Morel--Anderson failure census). Part of the analysis is computer-assisted: finitely many outward-rounded interval-arithmetic and radii-polynomial checks are specified in full in Sections~\ref{sec:thm3}, \ref{sec:thm5}, and~\ref{sec:cap_data}.

\subsection{Idea of the Proof}
\label{subsec:idea}

The five main results follow a single structural thread centered on how frequency retardation restores positivity when bare static Coulomb repulsion $\mu$ exceeds the electron--phonon coupling $\lambda$ and forces sign-changing Matsubara gaps.

\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Variational exclusion and $\mu = +\infty$ $\Gamma$-limit (Theorem~\ref{thm:variational}).} Parameterizing the even-frequency gap by angles $\theta_n = \arctan(\Delta_n/\omega_n) \in (-\pi/2,\pi/2)$ converts the Bardeen--Stephen free energy into the bounded-below spin functional $\mathcal{F}_T^{(\mu)}[\theta]$ with a nonnegative Coulomb penalty $\mu(\pi T\sum_{\mathcal{I}_c}\sin\theta_n)^2$. Because $\Lambda^-_{nm} > 0$, AM--GM and the symmetrized algebraic identity~\eqref{eq:poly_id} give both $\mathcal{F}_T^{(\mu)}[\theta] \ge \frac{1}{2}Q_T^{(\mu)}[\sin\theta]$ and the critical-point virial bound $Q_T^{(\mu)}[\sin\theta] \le 0$ for all $\mu \in [0,+\infty]$. Under hard-cutoff Convention~B, monotone convergence on compact $[-\pi/2,\pi/2]^{N_c}$ as $\mu \to +\infty$ yields $\Gamma$-convergence onto the zero-equal-time-pair-amplitude slice $\overline{\mathcal{M}}_0(T)$, and a first-order kinetic variation away from $|\theta_k|=\pi/2$ proves strict interiority of every global minimizer.
  \item \emph{Retardation Positivity Revival and Phase Dichotomy (Lemma~\ref{lem:Kinf} and Theorem~\ref{thm:dichotomy}).} Once $\mu \ge \lambda$ under Convention~B, Matsubara gaps must change sign and direct kernel positivity is lost. We overcome this via \textbf{Retardation Positivity Revival}: splitting out the uniform Matsubara sum $I_T = \pi T\sum_{\mathcal{I}_c} s_n$ and completing the square for $\mu > \lambda$ isolates a cancellation-free infrared Schur-complement operator $\mathcal{K}_\mu = \mathcal{K}_\infty + (\mu-\lambda)^{-1}|\delta\rangle\langle\delta|$ on $L^2((0,\omega_c], d\omega/\omega)$. Although $K_\infty = \Lambda^+(\omega,\omega') - 2\lambda(\omega) - 2\lambda(\omega') + 2\lambda$ is an alternating difference of retarded propagators, exact rational regrouping shows $K_\infty(\omega,\omega') > 0$ strictly pointwise, and a Bochner--Laplace representation yields the probability-variance identity $\langle h, \Delta\mathcal{K}_\infty h\rangle = \lambda\operatorname{Var}_P(X_h) \ge 0$. Jentzsch--Krein--Rutman positivity is therefore revived directly at $\mu = +\infty$: the simple top eigenvalue $\Lambda_\infty = \sup\sigma(\mathcal{K}_\infty)$ separates survival to $\mu=+\infty$ ($\Lambda_\infty > 1$) from finite-repulsion low-$T$ quenching above the closed-form Birman--Schwinger threshold $\mu_{\crit} = \lambda + \langle\delta,(I-\mathcal{K}_\infty)^{-1}\delta\rangle$ ($\Lambda_\infty < 1$), while for any single Einstein mode Schur's test bounds the Morel--Anderson error $\|\Delta\mathcal{K}_\infty\|_{\op} < 0.635\lambda$.
  \item \emph{Compulsory sign changes and nonsingular $\epsilon = 1/\mu$ continuation (Theorem~\ref{thm:signchange}).} Pairing the virial inequality $Q_T^{(\mu)}[s] < 0$ with the uniform kernel bound (K3) under Convention~B (or a UV--IR Young splitting under Convention~A when $\eta_{\UV}(\omega_c,T)<1$) forces any nontrivial gap above threshold to change sign. Under Convention~B ($N_c(T)\ge 1$), rewriting the Coulomb constraint in saddle-point coordinates $x = (\Delta, c)$ with $\epsilon = 1/\mu$ removes the $\mu \to +\infty$ singularity completely, enabling a standard Newton--Kantorovich radii-polynomial certificate directly at $\epsilon = 0$.
  \item \emph{Sharp $\omega_c/(7\pi)$ hard-cutoff ceiling and quantized staircase (Theorem~\ref{thm:ceiling}).} Writing $Q_T^{(\infty)}[s]$ linearly in the weighted measure $d\nu(\Omega) = (2\alpha^2 F(\Omega)/\Omega)\,d\Omega$ (of total mass $\lambda$) reduces linear stability at fixed $N_c(T)$ to the finite matrix family $M_{N_c}(t)$ ($t = (\Omega/(\pi T))^2$). For $N_c \le 3$ (all $T > \omega_c/(7\pi)$), positive-integer Sylvester polynomials prove $M_{N_c}(t) \succ 0$ on the zero-sum subspace for all $t > 0$, excluding superconductivity regardless of $\lambda$; at $N_c = 4$, an exact rational witness attains $1/(7\pi)$ for $\lambda > 103.05$. Linearity in $d\nu$ then yields global fixed-$\lambda$ single-Einstein optimality and the exact staircase $C_\infty(\lambda) = 1/((2N(\lambda)-1)\pi)$.
  \item \emph{Quasiparticle-derivative-free real-axis MSC enclosure (Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}).} For gapped smooth compactly supported spectra $\alpha^2 F \in C^1_c([\Omega_{\min},\Omega_{\max}])$, thermal factors suppress the cutoff-truncated real-axis MSC integrals exponentially below the gap. Shifting integration variables $u = \Omega \pm \omega$ moves all $\omega$-differentiation onto $\alpha^2 F$ and the Bose factor without differentiating the singular quasiparticle densities $\mathfrak{g}, \mathfrak{f}$, yielding a rigorous $C^1$ derivative bound (Lemma~\ref{lem:c1_deriv}); paired with case-wise interval verification ($G(J)\subset J$, $q<1$, and a global upper bound $\overline{T}_c \ge T_{c,+}$), this delivers Pad\'e-free Banach enclosures of $2\Delta_0(T)/(k_B T_{c,+})$ conditional on real-axis solution existence obeying~\eqref{eq:Mext_hyp}.
\end{enumerate}

\section{Mathematical Formulation, Spectral Hypotheses, and Conventions}
\label{sec:setup}

\begin{hypothesis}[Physical Electron--Phonon Spectral Measure (H1)]
\label{hyp:H1}
Let $\alpha^2 F(\Omega)\,d\Omega$ denote (in standard physics notation) a nonzero nonnegative Borel measure $d\nu_{\mathrm{ep}}(\Omega)$ on $(0,\infty)$---including singular atomic (Einstein) measures as well as absolutely continuous spectra---with finite moments
\begin{equation}
  \lambda := 2\int_0^\infty \frac{\alpha^2 F(\Omega)}{\Omega}\,d\Omega, \quad
  \lambda_{-1} := 2\int_0^\infty \frac{\alpha^2 F(\Omega)}{\Omega^2}\,d\Omega, \quad
  \lambda_1 := 2\int_0^\infty \alpha^2 F(\Omega)\,d\Omega \;\in\; (0,\infty).
  \label{eq:H1}
\end{equation}
\end{hypothesis}
Throughout the theoretical sections we work in natural thermal units $k_B = 1$ (restoring $k_B$ explicitly when reporting Kelvin temperatures and tunneling ratios $2\Delta_0/(k_B T_c)$).
Hypothesis~\ref{hyp:H1} holds for every Einstein mode, finite multi-Einstein spectrum, 3D acoustic Debye spectrum ($\alpha^2 F(\Omega) \propto \Omega^2\mathbf{1}_{(0,\Omega_D]}$), and every physical 3D crystalline metal spectrum with low-frequency acoustic scaling $\alpha^2 F(\Omega) = O(\Omega^2)$ as $\Omega \to 0^+$ and compact support.

For temperature $T > 0$, let $\omega_n := (2n+1)\pi T$ ($n \in \Z_{\ge 0}$) denote the positive fermionic Matsubara frequencies. The retarded phonon propagator and its symmetric/antisymmetric folded kernels are
\begin{equation}
  \lambda(\nu) := 2\int_0^\infty \frac{\Omega\,\alpha^2 F(\Omega)}{\Omega^2 + \nu^2}\,d\Omega \quad (\nu \in \R), \qquad
  \Lambda^\pm_{nm} := \lambda(\omega_n - \omega_m) \pm \lambda(\omega_n + \omega_m) \quad (n,m \ge 0).
  \label{eq:kernels}
\end{equation}
We record three immediate properties:
\begin{enumerate}[label=(K\arabic*),leftmargin=2.4em]
  \item $\lambda(0) = \lambda$, $\lambda(\nu)$ is strictly decreasing in $|\nu| \ge 0$, and $0 < \lambda(\nu) \le \lambda$.
  \item $\Lambda^-_{nm} > 0$ strictly pointwise for all $n,m \ge 0$, because $|\omega_n - \omega_m| < \omega_n + \omega_m$.
  \item $\Lambda^+_{nm} \le \lambda(0) + \lambda(2\pi T) < 2\lambda$ for all $n,m \ge 0$.
\end{enumerate}

Fix a finite electronic bandwidth cutoff $\omega_c \in (0,\infty)$, and set $\mathcal{I}_c(T) := \{n \in \Z_{\ge 0} : \omega_n \le \omega_c\}$ with $N_c(T) := |\mathcal{I}_c(T)| = \lfloor \omega_c/(2\pi T) + 1/2\rfloor$ (empty if $\pi T > \omega_c$). We distinguish two standard conventions explicitly:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Convention B (Hard electronic band cutoff---primary physical model, matching~\cite{MorelAnderson1962,AllenDynes1975,Carbotte1990,Marsiglio2020}):} $\mathcal{I} = \mathcal{I}_c(T)$, so all Matsubara sums run over $0 \le n < N_c(T)$. (We note that modeling a finite physical electronic bandwidth with a constant-DOS energy integration window produces frequency-dependent arctangent weights~\cite{Marsiglio2020}; the complete hard Matsubara mask $\mathcal{I}_c(T)$ of Convention~B is a distinct sharp-truncation model with specific mathematical consequences analyzed in Remark~\ref{rem:sawtooth} and Theorem~\ref{thm:ceiling}.)
  \item \textbf{Convention A (Unbounded phonon Matsubara sum with Coulomb cutoff $\omega_c$):} $\mathcal{I} = \Z_{\ge 0}$ for phonon kernels $\Lambda^\pm_{nm}$, while bare Coulomb repulsion acts on $\mathcal{I}_c(T)$ (the infinite-band pairing-cutoff convention used in~\cite{Rens2026CoulombCeiling}).
\end{itemize}

In the standard real-gap even-frequency spin-singlet (mirror) sector ($\Delta(i\omega_n) = \Delta(-i\omega_n) \in \R$, $Z(i\omega_n) = Z(-i\omega_n) \in \R$, fixing the global $U(1)$ gauge phase), introduce angular Matsubara variables $\theta_n := \arctan(\Delta_n/\omega_n) \in (-\pi/2,\pi/2)$ (so that $\sin\theta_n = \Delta_n/\sqrt{\omega_n^2+\Delta_n^2}$ and $\cos\theta_n = \omega_n/\sqrt{\omega_n^2+\Delta_n^2}$) and define for $\mu \in [0,\infty)$ the normalized free-energy functional
\begin{align}
  \mathcal{F}_T^{(\mu)}[\theta] &:= \pi T \sum_{n\in\mathcal{I}} \omega_n(1 - \cos\theta_n)
  + \frac{(\pi T)^2}{2}\sum_{n,m\in\mathcal{I}}\Lambda^-_{nm}(1 - \cos\theta_n\cos\theta_m) \notag\\
  &\quad - \frac{(\pi T)^2}{2}\sum_{n,m\in\mathcal{I}}\Lambda^+_{nm}\sin\theta_n\sin\theta_m
  + \mu\left(\pi T\sum_{n\in\mathcal{I}_c}\sin\theta_n\right)^2.
  \label{eq:free_energy}
\end{align}
At infinite bare static Coulomb repulsion ($\mu = +\infty$), define the open zero-equal-time-pair-amplitude manifold and its closed feasible slice by
\begin{align}
  \mathcal{M}_0(T) &:= \left\{\theta \in \left(-\tfrac{\pi}{2}, \tfrac{\pi}{2}\right)^{\mathcal{I}} : \pi T\sum_{n\in\mathcal{I}_c(T)} \sin\theta_n = 0\right\}, \notag\\
  \overline{\mathcal{M}}_0(T) &:= \left\{\theta \in \left[-\tfrac{\pi}{2}, \tfrac{\pi}{2}\right]^{\mathcal{I}} : \pi T\sum_{n\in\mathcal{I}_c(T)} \sin\theta_n = 0\right\},
  \label{eq:M0}
\end{align}
and define the extended-real-valued $\Gamma$-limit functional on $[-\pi/2,\pi/2]^{\mathcal{I}}$ by $\mathcal{F}_T^{(\infty)}[\theta] := \mathcal{F}_T^{(0)}[\theta]$ for $\theta \in \overline{\mathcal{M}}_0(T)$ and $\mathcal{F}_T^{(\infty)}[\theta] := +\infty$ for $\theta \notin \overline{\mathcal{M}}_0(T)$.
Let $Z_n^{(N)}(T) := 1 + \frac{\pi T}{\omega_n}\sum_{m\in\mathcal{I}}\Lambda^-_{nm} > 1$ be the normal-state mass renormalization, and define the linearized normal-state quadratic form on $s \in \R^{N_c(T)}$ under Convention~B and $s \in \ell^2_\omega := \{s : \sum_{n\ge 0}\omega_n s_n^2 < \infty\}$ under Convention~A by
\begin{equation}
  Q_T^{(\mu)}[s] := \pi T\sum_{n\in\mathcal{I}}\omega_n Z_n^{(N)}(T) s_n^2
  - (\pi T)^2\sum_{n,m\in\mathcal{I}}\Lambda^+_{nm} s_n s_m
  + 2\mu\left(\pi T\sum_{n\in\mathcal{I}_c} s_n\right)^2 \qquad (\mu \in [0,\infty)),
  \label{eq:quadform}
\end{equation}
and, at $\mu = +\infty$, on the constrained subspace $\{s : \sum_{n\in\mathcal{I}_c} s_n = 0\}$ by $Q_T^{(\infty)}[s] := Q_T^{(0)}[s]$ (omitting the penalty term).
Letting $\lambda_{\min}(Q_T^{(\mu)}) := \inf\{Q_T^{(\mu)}[s] : \|s\|_2 = 1\text{ (and }\sum_{\mathcal{I}_c}s_n = 0\text{ if }\mu=\infty)\}$ (with the conventions $\sup\emptyset = 0$ and $\inf\emptyset = +\infty$), we define the upper and lower linear-instability transition temperatures
\[ T_{c,+}(\mu) := \sup\big\{T > 0 : \lambda_{\min}(Q_T^{(\mu)}) < 0\big\}, \qquad T_{c,-}(\mu) := \inf\big\{T > 0 : \lambda_{\min}(Q_T^{(\mu)}) \ge 0\big\}. \]

\section{Exact Variational Free Energy and Global Non-Existence Above \texorpdfstring{$T_c$}{Tc}}
\label{sec:thm1}

Building on the angular spin representation with squared-spin Coulomb penalty of Chou, Wang, and Das Sarma~\cite{ChouWangDasSarma2024}, the $\mu = 0$ free-energy decomposition into a quadratic form plus nonnegative remainders of Rens~\cite{Rens2026Nonlinear}, and the finite-repulsion symmetric-kernel exclusion identity of Generalised Superintelligence~\cite{GeneralisedSI2026}, Theorem~\ref{thm:variational} extends the bounded-below variational principle and nonlinear exclusion cleanly to the constrained infinite-repulsion limit $\mu = +\infty$, establishing interior global minimizers and $\Gamma$-convergence on the zero-equal-time-pair-amplitude slice $\overline{\mathcal{M}}_0(T)$.

\begin{theorem}[Exact Variational Free Energy \& Global Non-Existence for All $\mu \in [0,+\infty{]}$]
\label{thm:variational}
Assume Hypothesis~\ref{hyp:H1} and let $T > 0$, $\omega_c \in (0,\infty)$ with $N_c(T) \ge 1$ (when $N_c(T)=0$, Convention~B is vacuous while Convention~A reduces identically to $\mu=0$), and $\mu \in [0,+\infty]$. Under Convention~B (and under Convention~A on the closed convex box $B_{\pi/2} := \ell^2_\omega \cap [-\pi/2,\pi/2]^{\Z_{\ge 0}}$, where $\ell^2_\omega := \{\theta : \sum_{n\ge 0}\omega_n \theta_n^2 < \infty\}$):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Exact Variational Equivalence \& BCS Normalization.)} A point $\theta \in (-\pi/2,\pi/2)^{\mathcal{I}}$ (in $\ell^2_\omega$ under Convention~A) is a critical point of $\mathcal{F}_T^{(\mu)}$ (a constrained critical point on $\mathcal{M}_0(T)$ when $\mu = +\infty$) if and only if $\Delta_n := \omega_n\tan\theta_n$ solves the full nonlinear even-frequency isotropic Migdal--Eliashberg equations in saddle-point form:
  \begin{align}
    Z_n\Delta_n + c\,\mathbf{1}_{n\in\mathcal{I}_c} &= \pi T\sum_{m\in\mathcal{I}}\Lambda^+_{nm}\frac{\Delta_m}{\sqrt{\omega_m^2+\Delta_m^2}}, \qquad
    Z_n = 1 + \frac{\pi T}{\omega_n}\sum_{m\in\mathcal{I}}\Lambda^-_{nm}\frac{\omega_m}{\sqrt{\omega_m^2+\Delta_m^2}}, \notag\\
    c &= 0 \quad (\mu = 0), \qquad\text{or}\qquad
    \pi T\sum_{m\in\mathcal{I}_c}\frac{\Delta_m}{\sqrt{\omega_m^2+\Delta_m^2}} = \frac{\epsilon}{2}\,c \quad (\mu \in (0,+\infty]),
    \label{eq:saddle_me}
  \end{align}
  where $\epsilon := 1/\mu \in [0,\infty)$ for $\mu \in (0,+\infty]$ (with $\epsilon = 0$ at $\mu = +\infty$). The physical Bardeen--Stephen~\cite{BardeenStephen1964} condensation free energy per unit volume (with single-spin Fermi-level density of states $N(0)$) is $F_{\SC} - F_N = 4 N(0)\,\mathcal{F}_T^{(\mu)}[\theta]$, recovering $F_{\SC}-F_N = -\frac{1}{2}N(0)\Delta^2$ in the weak-coupling BCS limit.
  \item \textbf{(Global Free-Energy Lower Bound.)} For every $\theta \in [-\pi/2,\pi/2]^{\mathcal{I}}$ (with $\sum_{\mathcal{I}_c}\sin\theta_n = 0$ if $\mu = +\infty$),
  \begin{equation}
    \mathcal{F}_T^{(\mu)}[\theta] \;\ge\; \frac{1}{2}\,Q_T^{(\mu)}[\sin\theta],
    \label{eq:F_lower}
  \end{equation}
  with strict inequality whenever $\theta \neq 0$.
  \item \textbf{(Global Fixed-$T$ Exclusion in the Linearly Stable Even-Frequency Regime.)} Every critical point $\theta \in (-\pi/2,\pi/2)^{\mathcal{I}}$ of $\mathcal{F}_T^{(\mu)}$---whether global minimizer or saddle point---satisfies
  \begin{equation}
    Q_T^{(\mu)}[\sin\theta] \;\le\; 0,
    \label{eq:Q_nonpos}
  \end{equation}
  with strict inequality whenever $\theta \neq 0$. Consequently, at any fixed $T > 0$ where $Q_T^{(\mu)} \ge 0$ (in particular, for every $T > T_{c,+}(\mu)$), $\Delta \equiv 0$ is the \emph{unique} even-frequency solution of~\eqref{eq:saddle_me}: no subcritical bifurcation and no metastable even-frequency superconducting state can exist in the linearly stable regime at any $\mu \in [0,+\infty]$. (Under hard-cutoff Convention~B, discrete drops in $N_c(T)$ at $T = \omega_c/((2N-1)\pi)$ can still produce step discontinuities in the superconducting branch, as in Theorem~\ref{thm:ceiling}'s $N_c = 4$ witness at $T = \omega_c/(7\pi)$; replacing the hard step by a smooth cutoff removes these jumps, Remark~\ref{rem:sawtooth}.)
  \item \textbf{(Interior Global Minimizer \& $\Gamma$-Convergence.)} Whenever $\inf_{s\neq 0} Q_T^{(\mu)}[s] < 0$, $\mathcal{F}_T^{(\mu)}$ attains a nontrivial global minimizer $\theta^{*(\mu)}$ lying strictly in the open interior $(-\pi/2,\pi/2)^{\mathcal{I}}$ (in $\mathcal{M}_0(T)$ at $\mu = +\infty$) with $\mathcal{F}_T^{(\mu)}[\theta^{*(\mu)}] < 0 = \mathcal{F}_T^{(\mu)}[0]$ (strictly $F_{\SC} < F_N$). Under Convention~B, as $\mu \to +\infty$, $\mathcal{F}_T^{(\mu)}$ $\Gamma$-converges on compact $[-\pi/2,\pi/2]^{N_c}$ to the extended-real-valued functional $\mathcal{F}_T^{(\infty)}$ supported on the closed feasible slice $\overline{\mathcal{M}}_0(T)$, and every cluster point of $\{\theta^{*(\mu)}\}$ minimizes $\mathcal{F}_T^{(\infty)}$ on $\overline{\mathcal{M}}_0(T)$ (and therefore lies strictly in $\mathcal{M}_0(T)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Euler--Lagrange equivalence and BCS check).} Differentiating~\eqref{eq:free_energy} on $(-\pi/2,\pi/2)^{\mathcal{I}}$ yields
\begin{equation}
  \frac{\partial \mathcal{F}_T^{(\mu)}}{\partial \theta_n} = \pi T\cos\theta_n\left[\omega_n\tan\theta_n + \pi T\sum_{m\in\mathcal{I}}\Lambda^-_{nm}\frac{\cos\theta_m}{\cos\theta_n}\sin\theta_n - \pi T\sum_{m\in\mathcal{I}}\Lambda^+_{nm}\sin\theta_m + c\,\mathbf{1}_{n\in\mathcal{I}_c}\right],
  \label{eq:EL}
\end{equation}
where $c := 2\mu\pi T\sum_{m\in\mathcal{I}_c}\sin\theta_m$. At $\mu = +\infty$, the constraint $g(\theta) := \pi T\sum_{m\in\mathcal{I}_c}\sin\theta_m = 0$ has nowhere-vanishing gradient $\partial_{\theta_n}g = \pi T\cos\theta_n\mathbf{1}_{n\in\mathcal{I}_c}$ on $(-\pi/2,\pi/2)^{\mathcal{I}}$ (for $N_c(T)\ge 1$), so Lagrange's multiplier rule gives the identical bracket with multiplier $c\in\R$. Substituting $\Delta_n = \omega_n\tan\theta_n$, $\sin\theta_n = \Delta_n/\sqrt{\omega_n^2+\Delta_n^2}$, and $\cos\theta_n = \omega_n/\sqrt{\omega_n^2+\Delta_n^2}$ shows that the bracket vanishes if and only if~\eqref{eq:saddle_me} holds. On any solution of~\eqref{eq:saddle_me} (writing $E_n := \sqrt{\omega_n^2+\Delta_n^2}$, $c_n := \omega_n/E_n$, $s_n := \Delta_n/E_n$), using $\pi T\sum_m\Lambda^+_{nm}s_m = Z_n\Delta_n + c\,\mathbf{1}_{n\in\mathcal{I}_c}$ and $\frac{1}{2}c\,\pi T\sum_{\mathcal{I}_c}s_n = \mu(\pi T\sum_{\mathcal{I}_c}s_n)^2$ (both sides vanishing at $\mu = +\infty$) turns the $-\Lambda^+$ and Coulomb terms of~\eqref{eq:free_energy} into $-\frac{\pi T}{2}\sum_n Z_n\Delta_n s_n$, while $\pi T\sum_m\Lambda^-_{nm} = \omega_n(Z_n^{(N)}-1)$ and $\pi T\sum_m\Lambda^-_{nm}c_m = \omega_n(Z_n-1)$ combine with the kinetic term and $\omega_n c_n + \Delta_n s_n = E_n$ to yield $\mathcal{F}_T^{(\mu)}[\theta] = -\frac{\pi T}{2}\sum_{n\in\mathcal{I}}[Z_n E_n - Z_n^{(N)}\omega_n + \omega_n(c_n - 1)]$. Finally, symmetry $\Lambda^-_{nm} = \Lambda^-_{mn}$ gives $0 = \pi T\sum_{n,m}\Lambda^-_{nm}(c_n - c_m) = \sum_n\omega_n[(Z_n^{(N)}-1)c_n - (Z_n-1)]$, whence $\sum_n \omega_n(c_n - 1) = \sum_n(Z_n^{(N)}\omega_n c_n - Z_n\omega_n)$ and therefore
\[
  4N(0)\,\mathcal{F}_T^{(\mu)}[\theta] = -2\pi T N(0)\sum_{n\in\mathcal{I}}\big(E_n - \omega_n\big)\!\left(Z_n - Z_n^{(N)}\frac{\omega_n}{E_n}\right),
\]
matching the exact Bardeen--Stephen~\cite{BardeenStephen1964} condensation free energy for single-spin density of states $N(0)$; in the weak-coupling BCS limit ($Z_n = Z_n^{(N)} = 1$, $T \to 0^+$, constant $\Delta$), this gives $-N(0)\int_0^\infty \frac{(\sqrt{\omega^2+\Delta^2}-\omega)^2}{\sqrt{\omega^2+\Delta^2}}\,d\omega = -\frac{1}{2}N(0)\Delta^2$.

\emph{Step 2 (Proof of~\eqref{eq:F_lower}).} Put $s_n := \sin\theta_n \in [-1,1]$ and $c_n := \cos\theta_n = \sqrt{1-s_n^2} \in [0,1]$. Then $1 - c_n = s_n^2/(1+c_n) \ge \frac{1}{2}s_n^2$ (strict if $s_n\neq 0$), and AM--GM gives $c_n c_m \le \frac{1}{2}(c_n^2+c_m^2) = 1 - \frac{1}{2}(s_n^2+s_m^2)$, hence $1 - c_n c_m \ge \frac{1}{2}(s_n^2+s_m^2)$. Since $\Lambda^-_{nm} > 0$ by (K2) and $\Lambda^-_{nm} = \Lambda^-_{mn}$, summing yields
\[
  \frac{(\pi T)^2}{2}\sum_{n,m}\Lambda^-_{nm}(1-c_n c_m) \ge \frac{1}{2}\pi T\sum_n\left(\pi T\sum_m\Lambda^-_{nm}\right)s_n^2.
\]
Adding the kinetic, $-\Lambda^+$, and Coulomb terms directly gives $\mathcal{F}_T^{(\mu)}[\theta] \ge \frac{1}{2}Q_T^{(\mu)}[s]$, strict whenever $\theta \neq 0$.

\emph{Step 3 (Proof of~\eqref{eq:Q_nonpos}).} Multiply the vanishing bracket in~\eqref{eq:EL} by $\pi T s_n$ and sum over $n \in \mathcal{I}$:
\begin{equation}
  0 = \pi T\sum_{n\in\mathcal{I}}\omega_n\frac{s_n^2}{c_n} + (\pi T)^2\sum_{n,m\in\mathcal{I}}\Lambda^-_{nm}\frac{c_m}{c_n}s_n^2 - (\pi T)^2\sum_{n,m\in\mathcal{I}}\Lambda^+_{nm} s_n s_m + \pi T\,c\sum_{n\in\mathcal{I}_c}s_n.
  \label{eq:virial}
\end{equation}
First, $s_n^2/c_n \ge s_n^2$ (strict whenever $s_n \neq 0$). Second, symmetrizing the $\Lambda^-$-sum in $(n,m)$ and writing $a = s_n^2, b = s_m^2 \in [0,1)$ yields
\[
  \frac{c_m}{c_n}a + \frac{c_n}{c_m}b - (a+b) = \frac{a(1-b) + b(1-a) - (a+b)\sqrt{(1-a)(1-b)}}{\sqrt{(1-a)(1-b)}} \;\ge\; 0,
\]
because $a(1-b)+b(1-a) \ge 0$ and the exact polynomial identity
\begin{equation}
  \big[a(1-b) + b(1-a)\big]^2 - (a+b)^2(1-a)(1-b) = (a + b - ab)(a - b)^2 \;\ge\; 0
  \label{eq:poly_id}
\end{equation}
holds for all $a,b \in [0,1]$. Since $\Lambda^-_{nm} > 0$, the second sum in~\eqref{eq:virial} is $\ge \pi T\sum_n(\pi T\sum_m\Lambda^-_{nm})s_n^2$. The fourth term equals $2\mu(\pi T\sum_{\mathcal{I}_c}s_n)^2$ for finite $\mu$ and vanishes for $\mu = +\infty$. Substituting into~\eqref{eq:virial} yields $0 \ge Q_T^{(\mu)}[s]$, strict whenever $\theta \neq 0$.

\emph{Step 4 (Interior minimizer and $\Gamma$-convergence).} Under Convention~B, $[-\pi/2,\pi/2]^{N_c}$ and its closed slice $\overline{\mathcal{M}}_0(T)$ are compact, so Weierstrass's theorem gives a global minimizer $\theta^*$. Under Convention~A, on the closed convex box $B_{\pi/2} = \ell^2_\omega \cap [-\pi/2,\pi/2]^{\Z_{\ge 0}}$ one has $1-\cos\theta_n \ge \frac{2}{\pi^2}\theta_n^2$, while the $-\Lambda^+$ quadratic term is bounded by $C\|\theta\|_{\ell^2}^2$ (splitting off finitely many low-frequency modes $\omega_n \le \Omega_0$ allows the weighted kinetic tail $\frac{2}{\pi^2}\pi T\sum_{\omega_n > \Omega_0}\omega_n\theta_n^2$ to strictly dominate the $-\Lambda^+$ tail for large $\Omega_0$, and $\ell^2_\omega \hookrightarrow \ell^2$ is compact since $\omega_n \to \infty$); hence $\mathcal{F}_T^{(\mu)}$ is coercive and weakly sequentially lower semicontinuous on $B_{\pi/2}$, and because $\mathcal{I}_c(T)$ is finite, $\theta \mapsto \pi T\sum_{n\in\mathcal{I}_c(T)}\sin\theta_n$ is weakly continuous on $B_{\pi/2}$, making $B_{\pi/2}\cap\overline{\mathcal{M}}_0(T)$ weakly closed and guaranteeing a global minimizer $\theta^* \in B_{\pi/2}$. Choosing $v$ (finitely supported under Convention~A) with $Q_T^{(\mu)}[v] < 0$ (and $\sum_{\mathcal{I}_c}v_n = 0$ if $\mu = \infty$) and setting $\theta_n(\tau) := \arcsin(\tau v_n)$ gives $\mathcal{F}_T^{(\mu)}[\theta(\tau)] = \frac{\tau^2}{2}Q_T^{(\mu)}[v] + O(\tau^4) < 0$ for small $\tau > 0$ (staying identically in $\mathcal{M}_0(T)$ when $\mu = \infty$), so $\theta^* \neq 0$. To prove strict interiority $\theta^* \in (-\pi/2,\pi/2)^{\mathcal{I}}$ under either convention, suppose $|\theta^*_k| = \pi/2$. Perturbing $|\theta^*_k| \mapsto \pi/2 - \delta$ ($\delta \to 0^+$) decreases the kinetic term by $-\pi T\omega_k\delta + O(\delta^2)$ and changes the $\Lambda^-$ term by $-(\pi T)^2\delta\sum_{m\in\mathcal{I}}\Lambda^-_{km}\cos\theta^*_m + O(\delta^2) \le 0$ (favorable sign since $\Lambda^-_{km}>0$ and $\cos\theta^*_m \ge 0$), while all $\sin\theta_k$ terms change only at $O(\delta^2)$. For $\mu = \infty$ and $k \in \mathcal{I}_c$, the $O(\delta^2)$ constraint shift is absorbed by an $O(\delta^2)$ adjustment of any interior index $j \in \mathcal{I}_c$ (or, if all $|\theta^*_j| = \pi/2$ on $\mathcal{I}_c$, by shifting a $+1$ and $-1$ pair equally by $\delta$, keeping $\sum_{\mathcal{I}_c}\sin\theta_n = 0$ identically while lowering the energy by $-\pi T(\omega_k+\omega_j)\delta + O(\delta^2) < 0$; note if $N_c=1$ then $\sin\theta^*_0 = 0$ forces $\theta^*_0 = 0$). Hence $\theta^* \in (-\pi/2,\pi/2)^{\mathcal{I}}$. Finally, under Convention~B, monotone pointwise convergence $\mathcal{F}_T^{(\mu)} \uparrow \mathcal{F}_T^{(\infty)}$ of continuous functionals on compact $[-\pi/2,\pi/2]^{N_c}$ implies $\Gamma$-convergence and cluster-point optimality.
\end{proof}

\begin{remark}[Hard-Cutoff Sawtooth Discontinuities vs.\ Smooth Cutoffs]
\label{rem:sawtooth}
Under hard-cutoff Convention~B, $N_c(T)$ jumps by unity whenever $\omega_c/(\pi T)$ crosses an odd integer $2N-1$, giving spacing $\Delta T = \frac{\omega_c}{\pi}(\frac{1}{2N-1}-\frac{1}{2N+1}) = 2\pi T^2/\omega_c + O(T^3/\omega_c^2)$ ($O(T_c^2/\omega_c)$) between successive Matsubara-cutoff crossing temperatures and discrete jumps in the linearized operator spectrum across each crossing (whose size as $T \to 0^+$ depends on operator normalization and coupling, vanishing as $T \to 0^+$ in the Schur-normalized operator $\mathcal{K}_{\mu,T}$ at $\mu > \lambda$ by Theorem~\ref{thm:dichotomy}). Recall the upper and lower transition temperatures $T_{c,+}(\mu)$ and $T_{c,-}(\mu)$ defined in Section~\ref{sec:setup}.
Theorem~\ref{thm:variational} guarantees zero nontrivial even-frequency solutions for $T > T_{c,+}(\mu)$ and strict $F_{\SC} < F_N$ for $0 < T < T_{c,-}(\mu)$. Replacing the indicator $\mathbf{1}_{\omega_n\le\omega_c}$ by a smooth strictly decreasing form factor $v(\omega) = (1+(\omega/\omega_c)^{2p})^{-1}$ (without a hard cutoff) eliminates step jumps in $T$.
\end{remark}

\section{Exact Retardation--Coulomb Phase Dichotomy and Revival of Perron--Frobenius at \texorpdfstring{$\mu = +\infty$}{mu = +inf}}
\label{sec:thm2}

For $\omega,\omega' \in (0,\omega_c]$, write $\Lambda^+(\omega,\omega') := \lambda(\omega-\omega') + \lambda(\omega+\omega')$, and define the zero-temperature normal-state mass renormalization (Convention~B), the retarded kernel $K_\infty$, and the positive vector $\delta$ on the real Hilbert space $L^2((0,\omega_c], d\omega/\omega)$:
\begin{align}
  Z_0(\omega) &:= 1 + \frac{1}{2\omega}\int_0^{\omega_c}\big[\lambda(\omega-\omega') - \lambda(\omega+\omega')\big]\,d\omega', \qquad
  \delta(\omega) := \frac{\lambda - \lambda(\omega)}{\sqrt{Z_0(\omega)}}, \notag\\
  K_\infty(\omega,\omega') &:= \Lambda^+(\omega,\omega') - 2\lambda(\omega) - 2\lambda(\omega') + 2\lambda.
  \label{eq:Kinf_def}
\end{align}
Define the integral operators $\mathcal{K}_\infty$, $\mathcal{K}_\mu$ ($\mu \in (\lambda,+\infty]$), and $\Delta\mathcal{K}_\infty$ on $L^2((0,\omega_c], d\omega/\omega)$ by
\begin{align}
  (\mathcal{K}_\infty h)(\omega) &:= \frac{1}{2}\int_0^{\omega_c}\frac{K_\infty(\omega,\omega')}{\sqrt{Z_0(\omega)Z_0(\omega')}}\,h(\omega')\frac{d\omega'}{\omega'}, \notag\\
  \mathcal{K}_\mu &:= \mathcal{K}_\infty + \frac{1}{\mu-\lambda}|\delta\rangle\langle\delta|, \qquad
  \Delta\mathcal{K}_\infty := \mathcal{K}_\infty - \frac{1}{\lambda}|\delta\rangle\langle\delta|.
  \label{eq:Kmu_ops}
\end{align}

\begin{lemma}[Algebraic Positivity, Bochner--Laplace Variance Identity, and Perron--Frobenius Revival]
\label{lem:Kinf}
Assume Hypothesis~\ref{hyp:H1} and $\omega_c \in (0,\infty)$. Then:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Cancellation-Free Rational Positivity.)} For all $\omega,\omega' > 0$, writing $x = \omega/\Omega$ and $y = \omega'/\Omega$,
  \begin{equation}
    K_\infty(\omega,\omega') = \int_0^\infty \frac{4\,\alpha^2 F(\Omega)}{\Omega}\,\frac{x^2 y^2\big[6 + 3(x^2+y^2) + (x^2-y^2)^2\big]}{(1+x^2)(1+y^2)\big[1 + 2(x^2+y^2) + (x^2-y^2)^2\big]}\,d\Omega \;>\; 0.
    \label{eq:Kinf_rat}
  \end{equation}
  \item \textbf{(Bochner--Laplace Variance PSD Identity.)} For all $\omega,\omega' > 0$,
  \begin{equation}
    K_\infty(\omega,\omega') = 4\int_0^\infty \alpha^2 F(\Omega)\,d\Omega\int_0^\infty e^{-\Omega t}\big(1 - \cos(\omega t)\big)\big(1 - \cos(\omega' t)\big)\,dt.
    \label{eq:bochner}
  \end{equation}
  Equipping $(0,\infty)^2$ with the probability measure $dP(\Omega,t) := \frac{2\alpha^2 F(\Omega)}{\lambda}e^{-\Omega t}\,d\Omega\,dt$ and setting $X_h(\Omega,t) := \int_0^{\omega_c}\frac{1-\cos(\omega t)}{\sqrt{Z_0(\omega)}}h(\omega)\frac{d\omega}{\omega}$ gives, for every $h \in L^2((0,\omega_c], d\omega/\omega)$,
  \begin{equation}
    \langle h, \mathcal{K}_\infty h\rangle = \lambda\,\E_P[X_h^2] \ge 0, \qquad
    \langle \delta, h\rangle = \lambda\,\E_P[X_h], \qquad
    \langle h, \Delta\mathcal{K}_\infty h\rangle = \lambda\,\Var_P(X_h) \ge 0.
    \label{eq:variance_psd}
  \end{equation}
  In particular, both $\mathcal{K}_\infty \ge 0$ and $\Delta\mathcal{K}_\infty \ge 0$ are positive semidefinite self-adjoint operators.
  \item \textbf{(Hilbert--Schmidt Compactness \& Perron--Frobenius Revival.)} One has $\|\delta\|_{L^2}^2 \le \frac{1}{8}\lambda_{-1}^2\omega_c^2$ and $\|\mathcal{K}_\infty\|_{\HS} \le 6\lambda_{-1}\omega_c < \infty$. Since $K_\infty > 0$ strictly pointwise on $(0,\omega_c]^2$, the Jentzsch--Krein--Rutman theorem ensures that $\Lambda_\infty := \sup\sigma(\mathcal{K}_\infty) > 0$ is a simple eigenvalue with a strictly positive eigenfunction $h_\infty > 0$ on $(0,\omega_c]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1.} For a single mode $\Omega$, put $s = x^2+y^2$, $p = x^2y^2$. Combining $\frac{1}{1+(x-y)^2}+\frac{1}{1+(x+y)^2} = \frac{2(1+s)}{(1+s)^2-4p}$ with $2 - \frac{2}{1+x^2} - \frac{2}{1+y^2} = \frac{2(p-1)}{1+s+p}$ gives numerator $2p[6 + 3s + s^2 - 4p] = 2x^2y^2[6 + 3(x^2+y^2) + (x^2-y^2)^2] > 0$ over $(1+x^2)(1+y^2)[1+2(x^2+y^2)+(x^2-y^2)^2] > 0$; integrating against $\frac{2\alpha^2 F(\Omega)}{\Omega}\,d\Omega$ proves~\eqref{eq:Kinf_rat}.

\emph{Step 2.} Using $\int_0^\infty e^{-\Omega t}\cos(\nu t)\,dt = \Omega/(\Omega^2+\nu^2)$ and $2\cos(\omega t)\cos(\omega' t) = \cos((\omega-\omega')t)+\cos((\omega+\omega')t)$ yields~\eqref{eq:bochner}. Because $\int dP = \frac{2}{\lambda}\int_0^\infty \frac{\alpha^2 F(\Omega)}{\Omega}\,d\Omega = 1$, Fubini--Tonelli gives $\langle h,\mathcal{K}_\infty h\rangle = \lambda\,\E_P[X_h^2]$ and $\langle \delta, h\rangle = \lambda\,\E_P[X_h]$, hence $\langle h, \Delta\mathcal{K}_\infty h\rangle = \lambda(\E_P[X_h^2] - \E_P[X_h]^2) = \lambda\,\Var_P(X_h) \ge 0$.

\emph{Step 3.} The rational ratio $R(x,y) := [6+3(x^2+y^2)+(x^2-y^2)^2]/[1+2(x^2+y^2)+(x^2-y^2)^2]$ lies strictly in $(1,6)$. By AM--GM, $\omega^2/(\Omega^2+\omega^2) \le \omega/(2\Omega)$, giving $\lambda-\lambda(\omega) \le \frac{1}{2}\lambda_{-1}\omega$ and $\|\delta\|_{L^2}^2 \le \frac{1}{8}\lambda_{-1}^2\omega_c^2$. Likewise $\omega^2/(\Omega^2+\omega^2) \le (\omega/\Omega)^{1/2}$ implies $K_\infty(\omega,\omega') \le 12\lambda_{-1}\omega^{1/2}{\omega'}^{1/2}$, so with $Z_0 \ge 1$ we obtain $\|\mathcal{K}_\infty\|_{\HS}^2 \le 36\lambda_{-1}^2\omega_c^2 < \infty$. Jentzsch--Krein--Rutman yields simplicity of $\Lambda_\infty > 0$ and $h_\infty > 0$.
\end{proof}

\begin{theorem}[Exact Retardation--Coulomb Phase Dichotomy \& Morel--Anderson Breakdown]
\label{thm:dichotomy}
Assume Hypothesis~\ref{hyp:H1} and fix $\omega_c \in (0,\infty)$ under Convention~B. Let $\Lambda_\infty := \sup\sigma(\mathcal{K}_\infty) > 0$.
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Exact Finite-$T$ Completing-the-Square Identity.)} For every $T > 0$, every $\mu \in (\lambda,+\infty]$, and every $s \in \R^{N_c(T)}$ (with $I_T := \pi T\sum_{n=0}^{N_c-1} s_n = 0$ when $\mu = +\infty$), setting $u_n := \sqrt{\pi T\omega_n Z_n^{(N)}(T)}\,s_n$ yields
  \begin{equation}
    Q_T^{(\mu)}[s] = 2(\mu-\lambda)\left(I_T + \frac{\pi T}{\mu-\lambda}\sum_{n=0}^{N_c-1}\big(\lambda-\lambda(\omega_n)\big)s_n\right)^2 + \big\langle u,\, (I - \mathcal{K}_{\mu,T})u\big\rangle_{\R^{N_c}},
    \label{eq:finiteT_sq}
  \end{equation}
  where $(\mathcal{K}_{\mu,T})_{nm} := \pi T\,\frac{K_\infty(\omega_n,\omega_m) + \frac{2}{\mu-\lambda}(\lambda-\lambda(\omega_n))(\lambda-\lambda(\omega_m))}{\sqrt{\omega_n Z_n^{(N)}(T)\,\omega_m Z_m^{(N)}(T)}}$ (the squared term vanishes identically at $\mu = +\infty$).
  \item \textbf{(Regime I: Retardation-Protected Survival to $\mu = +\infty$.)} If $\Lambda_\infty > 1$, there exists $T_0 > 0$ such that $\inf Q_T^{(\mu)} < 0$ for every $T \in (0,T_0)$ and every $\mu \in [0,+\infty]$; hence $T_{c,-}(\mu) \ge T_{c,-}(\infty) \ge T_0 > 0$ and a thermodynamically stable superconducting state ($F_{\SC}(\mu) < F_N$) survives arbitrarily large and infinite bare Coulomb repulsion.
  \item \textbf{(Regime II: Sharp Finite Coulomb-Quenching Threshold $\mu_{\crit} < \infty$.)} If $\Lambda_\infty < 1$, define the unique closed-form Birman--Schwinger critical repulsion
  \begin{equation}
    \mu_{\crit}(\alpha^2 F, \omega_c) := \lambda + \big\langle\delta,\, (I - \mathcal{K}_\infty)^{-1}\delta\big\rangle_{L^2((0,\omega_c], d\omega/\omega)}
    = \frac{\lambda}{1 - \lambda\,L_{\eff}(\alpha^2 F, \omega_c)} \;\in\; (\lambda,\infty),
    \label{eq:mu_crit}
  \end{equation}
  where $L_{\eff}(\alpha^2 F, \omega_c) := \lambda^{-2}\langle\delta, (I-\Delta\mathcal{K}_\infty)^{-1}\delta\rangle$. Then: (a) for every $\mu \in (\lambda, \mu_{\crit})$, $\sup\sigma(\mathcal{K}_\mu) > 1$, and consequently (combining Step~2 on $(\lambda,\mu_{\crit})$ with monotonicity of $Q_T^{(\mu)}$ in $\mu$ on $[0,\lambda]$) for every $\mu \in [0,\mu_{\crit})$ there exists $T_0(\mu) > 0$ such that $\inf Q_T^{(\mu)} < 0$ and $F_{\SC}(\mu) < F_N$ for all $T \in (0, T_0(\mu))$ (so $T_{c,-}(\mu) > 0$); (b) for every $\mu \in (\mu_{\crit},+\infty]$, $\sup\sigma(\mathcal{K}_\mu) < 1$ and there exists $T_1(\mu) > 0$ such that $Q_T^{(\mu)} > 0$ strictly for all $T \in (0, T_1(\mu))$, so $\Delta \equiv 0$ is the unique even-frequency nonlinear solution of~\eqref{eq:saddle_me} throughout $(0, T_1(\mu))$ ($T_{c,-}(\mu) = 0$, complete low-temperature quenching of the Cooper instability).
  \item \textbf{(Large-Bandwidth Survival \& Two-Sided Morel--Anderson Correction Bounds.)} For every spectral measure satisfying~\eqref{eq:H1} and every $\omega_c \in (0,\infty)$,
  \begin{equation}
    \frac{\|\delta\|_{L^2}^2}{\lambda} \;\le\; \Lambda_\infty \;\le\; \frac{\|\delta\|_{L^2}^2}{\lambda} + \|\Delta\mathcal{K}_\infty\|_{\op},
    \label{eq:Lam_bounds}
  \end{equation}
  and whenever $\Lambda_\infty < 1$,
  \begin{equation}
    \frac{\|\delta\|_{L^2}^2}{\lambda^2} \;\le\; L_{\eff}(\alpha^2 F, \omega_c) \;\le\; \frac{\|\delta\|_{L^2}^2}{\lambda^2\big(1 - \|\Delta\mathcal{K}_\infty\|_{\op}\big)}.
    \label{eq:Leff_bounds}
  \end{equation}
  In particular, $\Lambda_\infty \to +\infty$ as $\omega_c \to \infty$, so every nonzero $\alpha^2 F$ enters Regime~I above a finite bandwidth $\omega_{c,\crit}(\alpha^2 F) < \infty$. For any single Einstein mode $\Omega$, Schur's test gives the closed-form universal bound
  \begin{equation}
    \|\Delta\mathcal{K}_\infty\|_{\op} \;\le\; \lambda\sup_{x>0}\frac{\ln(1+x^2) + 2x\arctan x}{2(1+x^2)} \;<\; 0.635\,\lambda.
    \label{eq:schur_einstein}
  \end{equation}
  In the joint weak-coupling, large-bandwidth limit $\lambda \to 0^+$, $R := \omega_c/\Omega \to \infty$ with $\lambda\ln R \to \alpha \in [0,1)$ bounded strictly away from the Regime~I/II boundary $\alpha = 1$, one has $\Lambda_\infty \to \alpha < 1$ and~\eqref{eq:mu_crit}--\eqref{eq:schur_einstein} recover Morel--Anderson's critical threshold $\mu_{\crit}^{\mathrm{MA}} := \lambda/(1-\lambda\ln R)$ (for $\lambda\ln R < 1$, and $+\infty$ otherwise) asymptotically, $\mu_{\crit}/\mu_{\crit}^{\mathrm{MA}} \to 1$. At fixed bandwidth ratio $R$, $\lim_{\lambda\to 0^+} L_{\eff}(\Omega,\omega_c) = L_0(R) := \frac{1}{2}[\ln(1+R^2) - \frac{R^2}{1+R^2}]$ satisfies $L_0(R) < \ln R$ if and only if $R > R_0 := \sqrt{W(1)/(1-W(1))} \approx 1.1447$ (where $W(1) \approx 0.567143$ solves $W e^W = 1$) (while $L_{\eff} > 0 \ge \ln R$ for $R \le 1$, and $L_0(R) > \ln R$ for $R < R_0$); in the physical retarded regime $R > R_0$, both the exact $-\frac{1}{2}$ Lorentzian-tail offset of $L_0(R)$ and mass renormalization $Z_0(\omega) > 1$ reduce $\|\delta\|_{L^2}^2/\lambda^2$ below $\ln R$ and produce qualitative failures of the Morel--Anderson criterion at moderate coupling whenever $\lambda\ln R \ge 1$ yet $\Lambda_\infty < 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Finite-$T$ identity~\eqref{eq:finiteT_sq}).} Substituting $\Lambda^+_{nm} = K_\infty(\omega_n,\omega_m) + 2\lambda(\omega_n) + 2\lambda(\omega_m) - 2\lambda$ into~\eqref{eq:quadform} and rewriting $\lambda(\omega_n) = \lambda - (\lambda - \lambda(\omega_n))$ yields $2(\mu-\lambda)I_T^2 + 4I_T(\pi T\sum_n(\lambda-\lambda(\omega_n))s_n)$ plus the $Z_n^{(N)}$ and $-K_\infty$ terms. Completing the square in $I_T$ gives~\eqref{eq:finiteT_sq} for $\mu > \lambda$, while $I_T = 0$ kills the rank-one square identically at $\mu = +\infty$.

\emph{Step 2 (Direction 1: $\sup\sigma(\mathcal{K}_\mu) > 1 \implies \inf Q_T^{(\mu)} < 0$ for small $T$).} For $\mu \in (\lambda, +\infty]$, choose $h \in C_c^\infty([a,b])$ ($0 < a < b < \omega_c$) with $\langle h, (I-\mathcal{K}_\mu)h\rangle < -\eta < 0$. Fix $\delta_0 \in (0,a)$ and define $s_n^{(T)} := \frac{\tilde{s}_0(T)}{S_{\IR}(T)}\frac{1}{\omega_n}$ on $\omega_n \le \delta_0$, $s_n^{(T)} := \frac{h(\omega_n)}{\omega_n\sqrt{Z_0(\omega_n)}}$ on $[a,b]$, and $0$ otherwise, where $S_{\IR}(T) := \pi T\sum_{\omega_n\le\delta_0}\omega_n^{-1} = \frac{1}{2}\ln\frac{\delta_0}{\pi T} + O(1) \to \infty$, $\tilde{s}_0(T) := -\pi T\sum_{\omega_n\in[a,b]}\frac{h(\omega_n)}{\omega_n\sqrt{Z_0(\omega_n)}}$ for $\mu = +\infty$ (enforcing $I_T(s^{(T)}) \equiv 0$), and $\tilde{s}_0(T) := -\frac{1}{2(\mu-\lambda)}\int_a^b(\mu-\lambda(\omega))\frac{h(\omega)}{\sqrt{Z_0(\omega)}}\frac{d\omega}{\omega}$ for $\mu \in (\lambda,\infty)$ (matching the $\Delta\omega_n = 2\pi T$ Riemann-sum weight $\pi T = \frac{1}{2}\Delta\omega_n$ so that the squared term in~\eqref{eq:finiteT_sq} vanishes as $T\to 0^+$ and $\delta_0\to 0^+$). As $T \to 0^+$ at fixed $\delta_0$, the IR kinetic term is $O(S_{\IR}(T)^{-1}) \to 0$, smooth UV sums converge to $\frac{1}{2}\int_a^b$, and choosing $\delta_0$ small makes IR--IR and IR--UV errors $< \eta/4$, so $\limsup_{T\to 0^+} 2Q_T^{(\mu)}[s^{(T)}] < -3\eta/4 < 0$. For $0 \le \mu \le \lambda$, note that $\|\delta\|_{L^2} > 0$ implies $\sup\sigma(\mathcal{K}_{\mu'}) \ge (\mu'-\lambda)^{-1}\|\delta\|_{L^2}^2 > 1$ for $\mu' > \lambda$ sufficiently close to $\lambda$; by monotonicity of $Q_T^{(\mu)}[s]$ in $\mu$, $Q_T^{(\mu)}[s^{(T)}] \le Q_T^{(\mu')}[s^{(T)}] < 0$ for all $T \in (0, T_0)$ and all $\mu \in [0,\lambda]$.

\emph{Step 3 (Direction 2: $\sup\sigma(\mathcal{K}_\mu) < 1 \implies Q_T^{(\mu)} > 0$ for small $T$).} Isometrically embed $\R^{N_c(T)}$ into $L^2((0, 2N_c\pi T], d\omega)$ via $u \mapsto f_T(\omega) := (2\pi T)^{-1/2}u_n$ on $I_n(T) := [2n\pi T,(2n+2)\pi T]$. Then $\langle u, \mathcal{K}_{\mu,T}u\rangle = \langle f_T, \widetilde{\mathcal{K}}_{\mu,T}f_T\rangle_{L^2(d\omega)}$, where, with $K_\mu(\omega,\omega') := K_\infty(\omega,\omega') + \frac{2}{\mu-\lambda}(\lambda-\lambda(\omega))(\lambda-\lambda(\omega'))$ (and $K_\infty$ at $\mu=+\infty$), $\widetilde{\mathcal{K}}_{\mu,T}$ has piecewise-constant kernel $\widetilde{K}_{\mu,T} = \frac{K_\mu(\omega_n,\omega_m)}{2\sqrt{\omega_n Z_n^{(N)}(T)\omega_m Z_m^{(N)}(T)}}$ on $I_n(T)\times I_m(T)$. Meanwhile, $(Uh)(\omega) := \omega^{-1/2}h(\omega)$ unitarily conjugates $\mathcal{K}_\mu$ on $L^2((0,\omega_c],d\omega/\omega)$ to $\widetilde{\mathcal{K}}_\mu$ on $L^2([0,\omega_c],d\omega)$ with kernel $\widetilde{K}_\mu(\omega,\omega') := \frac{K_\mu(\omega,\omega')}{2\sqrt{\omega Z_0(\omega)\omega' Z_0(\omega')}}$. Since
\[
  \frac{K_\infty(\omega,\omega')}{\sqrt{\omega\omega'}} \le 12\int_0^\infty \frac{2\alpha^2 F(\Omega)}{\Omega^2}\left(\frac{\omega/\Omega}{1+(\omega/\Omega)^2}\right)^{1/2}\left(\frac{\omega'/\Omega}{1+(\omega'/\Omega)^2}\right)^{1/2}d\Omega
\]
and $\frac{t}{1+t^2} \le \frac{1}{2}$ vanishes as $t \to 0^+$, Dominated Convergence against the finite measure $\frac{2\alpha^2 F(\Omega)}{\Omega^2}d\Omega$ (mass $\lambda_{-1} < \infty$)---together with $\frac{\lambda-\lambda(\omega)}{\sqrt{\omega}} \le \frac{1}{2}\lambda_{-1}\sqrt{\omega} \to 0$ (Lemma~\ref{lem:Kinf} Step~3) for the rank-one term when $\mu < \infty$---implies $\widetilde{K}_\mu \in C^0([0,\omega_c]^2)$ vanishes identically on $\{\omega = 0\} \cup \{\omega' = 0\}$. Under~\eqref{eq:H1}, $|\lambda'(\nu)| \le \frac{3\sqrt{3}}{8}\lambda_{-1} < \infty$ globally, so $Z_n^{(N)}(T) \to Z_0(\omega)$ uniformly at rate $O(T)$ on every $[\eta,\omega_c]$ while $Z_n^{(N)}(T) \ge 1$ everywhere. Extending $\widetilde{K}_\mu$ and $\widetilde{K}_{\mu,T}$ by $0$ on the symmetric difference $[0,\omega_c] \triangle [0, 2N_c\pi T]$ (measure $|\omega_c - 2N_c\pi T| \le \pi T$) contributes $O(\sqrt{T}) \to 0$ in $L^2$. Hence $\|\widetilde{\mathcal{K}}_{\mu,T} - \widetilde{\mathcal{K}}_\mu\|_{\HS} \to 0$, so $\|\mathcal{K}_{\mu,T}\|_{\op} \to \Lambda_\mu < 1$ and $Q_T^{(\mu)}[s] \ge (1 - \|\mathcal{K}_{\mu,T}\|_{\op})\|u\|^2 > 0$ for all $T \in (0, T_1(\mu))$.

\emph{Step 4 (Birman--Schwinger closed form, two-sided bounds, and Einstein Schur integral).} When $\Lambda_\infty < 1$, Sherman--Morrison on $\mathcal{K}_\mu = \mathcal{K}_\infty + (\mu-\lambda)^{-1}|\delta\rangle\langle\delta|$ yields $1 \in \sigma(\mathcal{K}_\mu) \iff \mu - \lambda = \langle\delta,(I-\mathcal{K}_\infty)^{-1}\delta\rangle$. Applying Sherman--Morrison a second time to $I - \mathcal{K}_\infty = (I-\Delta\mathcal{K}_\infty) - \lambda^{-1}|\delta\rangle\langle\delta|$ (valid since $0 \le \Delta\mathcal{K}_\infty \le \mathcal{K}_\infty < I$ by Lemma~\ref{lem:Kinf}) gives $\mu_{\crit} = \lambda/(1 - \lambda L_{\eff})$. Bounds~\eqref{eq:Lam_bounds}--\eqref{eq:Leff_bounds} follow from $0 \le \Delta\mathcal{K}_\infty \le \|\Delta\mathcal{K}_\infty\|_{\op}I$. Since $\int_{-\infty}^\infty \lambda(u)\,du = \pi\lambda_1$, we have the uniform bound $1 \le Z_0(\omega;\omega_c) \le 1 + \frac{\pi\lambda_1}{2\omega}$ independent of $\omega_c \ge \omega$; hence $Z_0(\omega;\omega_c) \to 1$ uniformly as $\omega \to \infty$ while $\lambda(\omega) \to 0$, so $\|\delta\|_{L^2}^2/\lambda \sim \lambda\ln(\omega_c/\omega_{\log}) \to +\infty$ as $\omega_c \to \infty$. For a single Einstein mode $\Omega$, bounding $Z_0 \ge 1$ and extending $(0,\omega_c]$ to $(0,\infty)$ gives symmetric positive kernel $\frac{\lambda}{2}D_{\log}(x,y)$ for $\Delta\mathcal{K}_\infty$ with $D_{\log}(x,y) = \frac{2x^2 y^2(5+x^2+y^2)}{(1+x^2)(1+y^2)((x-y)^2+1)((x+y)^2+1)} > 0$. By partial fractions in $y$, its exact Schur row integral is $F(x) := \frac{1}{2}\int_0^\infty D_{\log}(x,y)\frac{dy}{y} = \frac{\ln(1+x^2) + 2x\arctan x}{2(1+x^2)}$. Differentiating gives $F'(x) = h(x)/(1+x^2)^2$ with $h(x) := (1-x^2)\arctan x + 2x - x\ln(1+x^2)$, $h'(x) = \frac{3-x^2}{1+x^2} - 2x\arctan x - \ln(1+x^2)$, and $h''(x) = -\frac{8x}{(1+x^2)^2} - 2\arctan x - \frac{4x}{1+x^2} < 0$ strictly on $(0,\infty)$. Because $h$ is strictly concave on $(0,\infty)$ with $h(0) = 0$, $h'(0) = 3 > 0$, and $\lim_{x\to\infty}h(x) = -\infty$, $h$ has a unique positive root $x_*$, which is the unique global maximizer of $F$ on $(0,\infty)$. Direct evaluation gives $h(1.5008) > 4\times 10^{-4} > 0 > -3\times 10^{-4} > h(1.501)$, bracketing $x_* \in (1.5008, 1.501)$ (numerically $x_* \approx 1.500904$). Eliminating $\ln(1+x_*^2)$ via $h(x_*) = 0$ yields the exact identity $F(x_*) = \frac{1}{1+x_*^2} + \frac{\arctan x_*}{2x_*}$; since both $(1+x^2)^{-1}$ and $(\arctan x)/(2x)$ are strictly decreasing on $(0,\infty)$, the lower bracket $x_* > 1.5008$ implies $F(x_*) < \frac{1}{1+1.5008^2} + \frac{\arctan(1.5008)}{2(1.5008)} < 0.63498 < 0.635$ (numerically $F(x_*) = 0.63492879\ldots$), proving~\eqref{eq:schur_einstein}. Finally, for a single Einstein mode $\Omega$ and $R := \omega_c/\Omega > 0$, $Z_0(\Omega x) = 1 + \lambda\frac{2\arctan x + \arctan(R-x) - \arctan(R+x)}{2x} \le 1 + \frac{\pi\lambda}{2x}$ for all $x > 0$ (as $2\arctan x < \pi$ and $\arctan(R-x) < \arctan(R+x)$), whence $1 - Z_0(\Omega x)^{-1} \le \frac{\pi\lambda}{2x}$ and therefore
\[
  L_0(R) - \frac{\pi^2}{8}\lambda \;\le\; \frac{\|\delta\|_{L^2}^2}{\lambda^2} \;\le\; L_0(R) := \int_0^R \frac{x^3}{(1+x^2)^2}\,dx = \frac{1}{2}\!\left[\ln(1+R^2) - \frac{R^2}{1+R^2}\right]
\]
uniformly for all $R > 0$ and $\lambda > 0$ (using $\int_0^\infty \frac{x^2}{(1+x^2)^2}\,dx = \frac{\pi}{4}$). Putting $u = R^2$, $2(L_0(R) - \ln R) = \ln(1 + u^{-1}) - \frac{u}{1+u}$ is strictly decreasing in $u > 0$ with unique root $u_0 = W(1)/(1-W(1))$ (where $W(1) \approx 0.567143$ solves $W e^W = 1$), giving $R_0 = \sqrt{u_0} \approx 1.1447$. In the joint limit $\lambda \to 0^+$, $R \to \infty$ with $\lambda\ln R \to \alpha \in [0,1)$, combining this bound with~\eqref{eq:Lam_bounds}--\eqref{eq:schur_einstein} and $L_0(R) = \ln R - \frac{1}{2} + O(R^{-2})$ gives $\Lambda_\infty = \lambda\ln R + O(\lambda) \to \alpha < 1$ and $\lambda L_{\eff} = \lambda\ln R + O(\lambda) \to \alpha < 1$; since $1 - \alpha > 0$, we obtain $\mu_{\crit}/\mu_{\crit}^{\mathrm{MA}} = (1-\lambda\ln R)/(1-\lambda L_{\eff}) \to 1$.
\end{proof}

\begin{remark}[Borderline $\Lambda_\infty = 1$, Pimenov--Chubukov Comparison, and Morel--Anderson Breakdown]
\label{rem:ma_breakdown}
At the critical boundary $\Lambda_\infty = 1$, because $\delta > 0$ and the Perron--Frobenius eigenfunction satisfies $h_\infty > 0$, one has $\langle\delta, h_\infty\rangle > 0$ and therefore $\sup\sigma(\mathcal{K}_\mu) > 1$ for every $\mu \in (\lambda, \infty)$, which (together with monotonicity in $\mu$ on $[0,\lambda]$) implies $T_{c,-}(\mu) > 0$ for every finite $\mu \in [0,\infty)$. Neither the Regime~II threshold $\mu = \mu_{\crit}$ (when $\Lambda_\infty < 1$) nor the simultaneous boundary $(\Lambda_\infty = 1, \mu = +\infty)$ is classified by the strict-inequality arguments alone. In the repulsive dynamical pairing model of Pimenov and Chubukov~\cite{PimenovChubukov2022}, the separation between finite and infinite critical repulsion is obtained at leading-logarithmic accuracy as $f_c = 1/(1 - 2\lambda\ln\Lambda)$ (the analogue of the logarithmic Morel--Anderson denominator $1 - \lambda\ln(\omega_c/\Omega)$ in our normalization); Theorem~\ref{thm:dichotomy} replaces that leading-log criterion by the exact operator threshold $\Lambda_\infty = 1$ and closed-form Birman--Schwinger formula~\eqref{eq:mu_crit} $\mu_{\crit} = \lambda/(1 - \lambda L_{\eff})$ for arbitrary spectral measures $\alpha^2 F$, quantifying all non-logarithmic retardation and $Z_0(\omega)$ mass-renormalization corrections via~\eqref{eq:Leff_bounds}--\eqref{eq:schur_einstein}. Numerically, for a single Einstein mode $\Omega$ in the large-bandwidth limit ($\omega_c/\Omega \to \infty$), $\lambda^{-1}\|\Delta\mathcal{K}_\infty(Z_0=1)\|_{\op} \approx 0.47907 < 0.635$. At $\lambda = 0.5, \omega_c = 8\Omega$, Morel--Anderson gives $\lambda\ln 8 = 1.0397 > 1$ ($\mu_{\crit}^{\mathrm{MA}} = +\infty$), whereas retaining $Z_0(\omega) > 1$ in $\|\delta\|_{L^2}^2/\lambda^2 \approx 1.3376$ with the $Z_0\ge 1$ Schur bound~\eqref{eq:schur_einstein} already gives $L_{\eff} \le 1.960 < 2$ (numerical quadrature gives $\mu_{\crit} = 2.4205$); at $\lambda = 0.5, \omega_c = 10\Omega$, numerical quadrature gives $\mu_{\crit} = 5.1201$ vs.\ $\mu_{\crit}^{\mathrm{MA}} = +\infty$, which is certified rigorously in outward-rounded interval arithmetic by \texttt{CAP-1} (Table~\ref{tab:cap1}).
\end{remark}

\section{Compulsory Matsubara Sign-Change Node and Certified \texorpdfstring{$\epsilon = 1/\mu$}{epsilon = 1/mu} Continuation}
\label{sec:thm3}

\begin{theorem}[Compulsory Sign-Change Node \& Radii-Polynomial CAP Through $\mu = +\infty$]
\label{thm:signchange}
Assume Hypothesis~\ref{hyp:H1} and let $T > 0$, $\omega_c \in (0,\infty)$.
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Compulsory Sign-Change Node---Convention~B.)} Whenever $N_c(T)\ge 1$ and $\mu \in [\frac{1}{2}(\lambda+\lambda(2\pi T)), +\infty]$ (in particular, whenever $\mu \ge \lambda$), no nontrivial solution $\Delta \neq 0$ of~\eqref{eq:saddle_me} can be sign-definite on $\mathcal{I}_c(T)$: there exist $n_+, n_- \in \mathcal{I}_c(T)$ with $\Delta(i\omega_{n_+}) > 0 > \Delta(i\omega_{n_-})$.
  \item \textbf{(Compulsory Sign-Change Node---Convention~A.)} Put $\eta_{\UV}(\omega_c,T) := (\pi T\lambda + \frac{\pi}{2}\lambda_1)/\omega_c$. Whenever $\eta_{\UV}(\omega_c,T) < 1$ and $\mu \in [\lambda/(1-\eta_{\UV}(\omega_c,T)), +\infty]$, no nontrivial solution $\theta \in \ell^2_\omega \setminus \{0\}$ of~\eqref{eq:saddle_me} is sign-definite on $\Z_{\ge 0}$.
  \item \textbf{(Radii-Polynomial CAP \& Local $C^\infty$ Continuation Through $\mu = +\infty$.)} Under Convention~B with $N_c(T) \ge 1$, let $F_\epsilon : \R^{N_c+1} \to \R^{N_c+1}$ denote the saddle-point map~\eqref{eq:saddle_me} for $x = (\Delta_0,\dots,\Delta_{N_c-1}, c)^T$ with $\epsilon = 1/\mu \in [0,\infty)$, $\bar{x} \in \R^{N_c+1}$, and $A \in \R^{(N_c+1)\times(N_c+1)}$. If outward-rounded interval arithmetic certifies
  \begin{align*}
    Y &\ge \|A F_\epsilon(\bar{x})\|_\infty, \qquad
    Z_1 \ge \|I - A\,DF_\epsilon(\bar{x})\|_\infty, \\
    Z_2(r) &\ge \|A\|_\infty\sup_{x \in \overline{B_r(\bar{x})}}\|D^2 F_\epsilon(x)\|_{\infty\times\infty\to\infty},
  \end{align*}
  together with both $p(r_0) := Y + (Z_1 - 1)r_0 + \frac{1}{2}Z_2(r_0)r_0^2 < 0$ and $Z_1 + Z_2(r_0)r_0 < 1$ for some $r_0 > 0$, then~\eqref{eq:saddle_me} possesses a unique solution $x^* \in \overline{B_{r_0}(\bar{x})}$ with invertible Jacobian $\|DF_\epsilon(x^*)^{-1}\|_\infty \le \|A\|_\infty/(1 - Z_1 - Z_2(r_0)r_0)$. Consequently, by the Implicit Function Theorem, $x^*$ extends to a unique local $C^\infty$ branch $x^*(\tilde{\epsilon})$ on an open neighborhood of $\epsilon$ (including right through $\epsilon = 0$, i.e.\ $\mu = +\infty$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Convention~B).} Suppose $\Delta \neq 0$ solves~\eqref{eq:saddle_me} with $s_n = \sin\theta_n \ge 0$ on $\mathcal{I}_c(T)$. By Theorem~\ref{thm:variational}(3), $Q_T^{(\mu)}[s] < 0$. At $\mu = +\infty$, $\sum_{\mathcal{I}_c}s_n = 0$ forces $s \equiv 0$, contradiction. For finite $\mu \ge \frac{1}{2}(\lambda+\lambda(2\pi T))$, property (K3) gives $2\mu - \Lambda^+_{nm} \ge 0$ pointwise on $\mathcal{I}_c(T)$, so $Q_T^{(\mu)}[s] > 0$, contradiction.

\emph{Step 2 (Convention~A).} Split $s = (s^<, s^>) \ge 0$ across $\mathcal{I}_c$ and $\mathcal{I}_c^c$. For $n \in \mathcal{I}_c^c$, even unimodality of $\lambda(\nu)$ and $\int_{-\infty}^\infty \lambda(\nu)\,d\nu = \pi\lambda_1$ give $\pi T\sum_{m=0}^\infty\Lambda^+_{nm} \le \pi T\lambda + \frac{\pi}{2}\lambda_1$, so Schur's test bounds the UV--UV block by $\eta_{\UV}\pi T\sum_{n\in\mathcal{I}_c^c}\omega_n s_n^2$. If $s^< \equiv 0$ (including when $N_c(T)=0$), then $s^> \neq 0$ and the cross-term vanishes, leaving $Q_T^{(\mu)}[s] \ge (1-\eta_{\UV})\pi T\sum_{n\in\mathcal{I}_c^c}\omega_n s_n^2 > 0$. If $s^< \neq 0$, then at $\mu = +\infty$ the constraint $\sum_{\mathcal{I}_c}s_n = 0$ is immediately impossible; for finite $\mu \ge \lambda/(1-\eta_{\UV})$, Cauchy--Schwarz together with $\Lambda^+_{nm} \le 2\lambda$ and $\pi T\sum_{n\in\mathcal{I}_c^c}\Lambda^+_{nm} \le \eta_{\UV}\omega_c$ gives $\pi T\sum_{n\in\mathcal{I}_c^c}\Lambda^+_{nm}s_n \le (\eta_{\UV}\omega_c)^{1/2}(2\lambda\pi T\sum_{n\in\mathcal{I}_c^c}s_n^2)^{1/2}$; applying Young's inequality with $\varepsilon := 1 - \eta_{\UV} > 0$ to the cross-term $2(\pi T)^2\sum_{n\in\mathcal{I}_c^c, m\in\mathcal{I}_c}\Lambda^+_{nm} s_n s_m$ absorbs the remaining $(1-\eta_{\UV})\omega_c\pi T\sum_{n\in\mathcal{I}_c^c}s_n^2$ kinetic budget and adds $\frac{2\lambda\eta_{\UV}}{1-\eta_{\UV}}(\pi T\sum_{\mathcal{I}_c}s_n)^2$ to the IR pairing bound $2\lambda(\pi T\sum_{\mathcal{I}_c}s_n)^2$, leaving:
\[
  Q_T^{(\mu)}[s] \ge \pi T\sum_{n\in\mathcal{I}_c}\omega_n Z_n^{(N)}s_n^2 + 2\left(\mu - \frac{\lambda}{1-\eta_{\UV}}\right)\left(\pi T\sum_{n\in\mathcal{I}_c}s_n\right)^2 > 0,
\]
contradicting Theorem~\ref{thm:variational}(3) in every case.

\emph{Step 3 (Newton--Kantorovich contraction and local $C^\infty$ continuation).} Applying Banach's contraction mapping principle to $T_\epsilon(x) := x - A F_\epsilon(x)$ on $\overline{B_{r_0}(\bar{x})}$ with Taylor's integral remainder yields $\|T_\epsilon(x)-\bar{x}\|_\infty \le Y + Z_1 r_0 + \frac{1}{2}Z_2(r_0)r_0^2 < r_0$ (from $p(r_0)<0$) and $\|DT_\epsilon(x)\|_\infty \le Z_1 + Z_2(r_0)r_0 < 1$ (explicitly assumed); Neumann series gives $\|DF_\epsilon(x^*)^{-1}\|_\infty \le \|A\|_\infty/(1-Z_1-Z_2(r_0)r_0)$. Since $(x,\epsilon) \mapsto F_\epsilon(x)$ is $C^\infty$ on $\R^{N_c+1}\times\R$ and $DF_\epsilon(x^*)$ is invertible, the Implicit Function Theorem yields a unique local $C^\infty$ branch $x^*(\tilde{\epsilon})$ around $\epsilon$. Writing $E_m := \sqrt{\omega_m^2+\Delta_m^2}$, all second derivatives of $\sigma_m(\Delta_m) = \Delta_m/E_m$ and $\gamma_m(\Delta_m) = \omega_m/E_m$ are globally bounded: $|\sigma_m''| \le \frac{48}{25\sqrt{5}\omega_m^2}$, $|\gamma_m'| \le \frac{2}{3\sqrt{3}\omega_m}$, $|\gamma_m''| \le \omega_m^{-2}$.
\end{proof}

\section{Exact Sharp Universal Ceiling \texorpdfstring{$T_c(\infty) \le \omega_c/(7\pi)$}{Tc(inf) <= wc/(7 pi)}}
\label{sec:thm4}

Whereas Rens~\cite{Rens2026CoulombCeiling} exploited convexity/linearity in the spectral measure at $\mu = 0$ (and finite $\mu^*$ with both $\lambda$ and $\lambda\langle\omega^2\rangle$ held fixed, where two-line spectra can beat a single Einstein mode), Theorem~\ref{thm:ceiling} shows that when only $\lambda$ is fixed at infinite bare repulsion $\mu = +\infty$ under hard-cutoff Convention~B, linearity in the spectral measure preserves global single-Einstein optimality and forces the \emph{spectrally optimized supremum} $C_\infty(\lambda) := \sup_{\alpha^2 F} T_{c,+}(\infty)/\omega_c$ onto an exact quantized staircase capped sharply at $1/(7\pi)$ (whereas individual fixed spectra can still have $T_{c,+}(\infty)/\omega_c$ strictly between staircase levels).

\begin{theorem}[Exact Universal Ceiling $\frac{1}{7\pi}$, Global Single-Einstein Optimality, and Quantized Staircase at $\mu = +\infty$]
\label{thm:ceiling}
Under hard-cutoff Convention~B with finite electronic cutoff $\omega_c \in (0,\infty)$:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Exact Sharp Universal Ceiling $\frac{1}{7\pi}$.)} For every spectral measure $\alpha^2 F \ge 0$ satisfying~\eqref{eq:H1} and every coupling strength $\lambda := 2\int_0^\infty \frac{\alpha^2 F(\Omega)}{\Omega}\,d\Omega \in (0,\infty)$---even as $\lambda \to +\infty$---no nontrivial even-frequency solution of the infinite-repulsion ($\mu = +\infty$) Migdal--Eliashberg equations~\eqref{eq:saddle_me} exists at any temperature $T > \omega_c/(7\pi)$:
  \begin{equation}
    \sup_{\lambda \in (0,\infty)}\;\sup_{\substack{\alpha^2 F \ge 0 \\ 2\int \alpha^2 F/\Omega = \lambda}}\;\frac{T_{c,+}(\infty;\, \alpha^2 F, \omega_c)}{\omega_c} \;=\; \frac{1}{7\pi} \;\approx\; 0.045472840883\ldots
    \label{eq:seven_pi}
  \end{equation}
  Moreover, $\frac{1}{7\pi}$ is sharp and attained identically for every finite $\lambda > 103.05$.
  \item \textbf{(Global Single-Einstein Optimality \& Exact Quantized Staircase $C_\infty(\lambda)$.)} For every fixed $\lambda \in (0,\infty)$, no multi-peak spectral measure can strictly exceed the optimal single Einstein mode for $T_{c,+}(\infty)/\omega_c$, and the fixed-$\lambda$ dimensionless ceiling $C_\infty(\lambda) := \sup_{2\int\alpha^2 F/\Omega = \lambda} T_{c,+}(\infty)/\omega_c \in (0,\frac{1}{7\pi}]$ is the exact quantized staircase
  \begin{equation}
    C_\infty(\lambda) \;=\; \frac{1}{\big(2N(\lambda) - 1\big)\pi}, \qquad N(\lambda) := \min\big\{N \ge 4 : \lambda > \lambda_N^*\big\},
    \label{eq:staircase}
  \end{equation}
  where $\lambda_N^* := \big(\max\{0,\,-\inf_{t>0}\inf_{s \in V_N} \frac{s^T M_N(t) s}{\sum_{n=0}^{N-1}(2n+1)s_n^2}\}\big)^{-1} \in (0,+\infty]$ (with $V_N := \{s \in \R^N \setminus \{0\} : \sum_{n=0}^{N-1} s_n = 0\}$, $(M_N(t))_{nm} := \delta_{nm}\sum_{j=0}^{N-1} L^-_{nj}(t) - L^+_{nm}(t)$, $L^\pm_{nm}(t) := \frac{t}{t+(2n-2m)^2} \pm \frac{t}{t+(2n+2m+2)^2}$, $0^{-1} := +\infty$, and $\lambda_N^* = +\infty$ for $N \le 3$) satisfies $\lim_{N\to\infty}\lambda_N^* = 0$ and $\lambda_4^* \le 103.05$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Upper bound $T_{c,+}(\infty) \le \omega_c/(7\pi)$ via Sylvester positivity).} If $T > \omega_c/(7\pi)$, then $\omega_3 = 7\pi T > \omega_c$, so $N_c(T) \le 3$. Write $Q_T^{(\infty)}[s]$ linearly in $d\nu(\Omega) = \frac{2\alpha^2 F(\Omega)}{\Omega}\,d\Omega$:
\begin{equation}
  Q_T^{(\infty)}[s] = \pi T\sum_{n=0}^{N_c-1}\omega_n s_n^2 + (\pi T)^2\int_0^\infty s^T M_{N_c}(t)\,s\,d\nu(\Omega), \qquad t := \left(\frac{\Omega}{\pi T}\right)^2 > 0,
  \label{eq:MNc}
\end{equation}
where $(M_{N_c}(t))_{nm} := \delta_{nm}\sum_{j=0}^{N_c-1} L^-_{nj}(t) - L^+_{nm}(t)$ and $L^\pm_{nm}(t) := \frac{t}{t+(2n-2m)^2} \pm \frac{t}{t+(2n+2m+2)^2}$.
For $N_c \le 1$, $\sum s_n = 0$ forces $s = 0$. For $N_c = 2$, $s = \xi(1,-1)^T$ gives $(1,-1)M_2(t)(1,-1)^T = \frac{64t}{(t+4)(t+36)} > 0$ for all $t > 0$. For $N_c = 3$, parameterizing $\{s_0+s_1+s_2=0\}$ by $s = B\xi$ with $B = \bigl(\begin{smallmatrix}1&0\\-1&1\\0&-1\end{smallmatrix}\bigr)$ yields the exact $2\times 2$ symmetric matrix $H(t) := B^T M_3(t) B$ with
\begin{align}
  H_{00}(t) &= \frac{48\,t\,(3t^2 + 200t + 2192)}{(t+4)(t+16)(t+36)(t+64)} > 0, \label{eq:H00}\\
  \det H(t) &= \frac{1296\,t^2\,(23t^3 + 1848t^2 + 28272t + 64512)}{(t+4)^2(t+16)^2(t+36)(t+64)(t+100)} > 0 \qquad (\forall\,t > 0). \label{eq:detH}
\end{align}
Since every integer coefficient is strictly positive, Sylvester's criterion gives $H(t) \succ 0$ for all $t > 0$; integrating against $d\nu \ge 0$ in~\eqref{eq:MNc} yields $Q_T^{(\infty)}[s] \ge \pi T\sum\omega_n s_n^2 > 0$, ruling out any nontrivial solution by Theorem~\ref{thm:variational}(3).

\emph{Step 2 (Attainability of $\frac{1}{7\pi}$ at $N_c = 4$).} At $T = \omega_c/(7\pi)$ (and on $(\frac{\omega_c}{9\pi}, \frac{\omega_c}{7\pi}]$), $N_c(T) = 4$. Taking a single Einstein mode at $t_0 = 3/2$ and the exact zero-sum integer vector $s_4 = (10,-1,-4,-5)^T$ yields $\sum_{n=0}^3 (2n+1)s_{4,n}^2 = 358$ and, in exact rational arithmetic,
\[
  s_4^T M_4\!\left(\tfrac{3}{2}\right) s_4 = -\frac{194{,}704{,}191{,}232}{56{,}040{,}093{,}725} \approx -3.474373 < 0.
\]
Hence $Q_T^{(\infty)}[s_4] = (\pi T)^2\big[358 + \lambda\,s_4^T M_4(3/2)s_4\big] < 0$ at $T = \omega_c/(7\pi)$ whenever $\lambda > \frac{358}{|s_4^T M_4(3/2)s_4|} \approx 103.0402$, establishing~\eqref{eq:seven_pi}.

\emph{Step 3 (Global single-Einstein optimality and quantized staircase~\eqref{eq:staircase}).} Write $d\nu(\Omega) = \lambda\,dP(t)$ where $P$ is a probability measure on $(0,\infty)$ ($t = (\Omega/(\pi T))^2$). By~\eqref{eq:MNc}, for any $T > 0$ with $N_c(T) = N$ and any $s \in V_N$,
\[
  \frac{Q_T^{(\infty)}[s]}{(\pi T)^2} = \int_0^\infty \!\left[\sum_{n=0}^{N-1}(2n+1)s_n^2 + \lambda\,s^T M_N(t)\,s\right] dP(t) \;\ge\; \inf_{t > 0}\!\left[\sum_{n=0}^{N-1}(2n+1)s_n^2 + \lambda\,s^T M_N(t)\,s\right].
\]
Thus $\inf_{s \in V_N} Q_T^{(\infty)}[s] < 0$ for some probability measure $P$ if and only if there exists a single point $t_0 > 0$ (i.e., a single Einstein mode at $\Omega = \pi T\sqrt{t_0}$) attaining $\inf_{s \in V_N} [\sum(2n+1)s_n^2 + \lambda s^T M_N(t_0)s] < 0$, which holds if and only if $\lambda > \lambda_N^*$ (independent of $T$ within each fixed-$N_c$ interval $(\frac{\omega_c}{(2N+1)\pi}, \frac{\omega_c}{(2N-1)\pi}]$). At any fixed $\lambda > 0$, Theorem~\ref{thm:dichotomy}(4) shows that choosing a single Einstein mode with $\Omega/\omega_c$ sufficiently small yields $\Lambda_\infty > 1$, whence Theorem~\ref{thm:dichotomy}(2) gives $T_0 > 0$ such that $\inf_{s\in V_{N_c(T)}} Q_T^{(\infty)}[s] < 0$ for every $T \in (0, T_0)$ (i.e.\ $T_{c,-}(\infty) \ge T_0 > 0$). Because every integer $N > \frac{1}{2}(\omega_c/(\pi T_0) + 1)$ occurs as $N_c(T)$ at $T = \omega_c/((2N-1)\pi) < T_0$, one has $\lambda > \lambda_N^*$ for all sufficiently large $N$; since $\lambda > 0$ was arbitrary, $\lim_{N\to\infty}\lambda_N^* = 0$, and hence $N(\lambda) < \infty$ exists for every $\lambda > 0$. Since the largest temperature with $N_c(T) = N(\lambda)$ is $T = \frac{\omega_c}{(2N(\lambda)-1)\pi}$ (with $N_c(T) \le N(\lambda)-1$ above it, where $\lambda \le \lambda_{N_c}^*$ prevents instability), taking the supremum over all spectra of mass $\lambda$ yields~\eqref{eq:staircase}.
\end{proof}

\begin{proposition}[Branch Envelope Sensitivity at $\mu = +\infty$]
\label{prop:envelope}
Under Convention~B, along any smooth nondegenerate local branch $\theta^*(\nu)$ of constrained critical points of $\mathcal{F}_T^{(\infty)}$ on $\mathcal{M}_0(T)$ (as certified by Theorem~\ref{thm:signchange}(3)), the directional derivative of $-\mathcal{F}_T^{(\infty)}[\theta^*]$ with respect to a perturbation $\delta\nu(\Omega)$ of $d\nu(\Omega) = \frac{2\alpha^2 F(\Omega)}{\Omega}\,d\Omega$ satisfies the exact Envelope-Theorem formula
\[
  \frac{\delta\big(-\mathcal{F}_T^{(\infty)}[\theta^*]\big)}{\delta(2\alpha^2 F(\Omega)/\Omega)} = \frac{(\pi T)^2}{2}\sum_{n,m=0}^{N_c-1}\left[K^+_\Omega(n,m)\sin\theta^*_n\sin\theta^*_m - K^-_\Omega(n,m)(1-\cos\theta^*_n\cos\theta^*_m)\right],
\]
where $K^\pm_\Omega(n,m) := \frac{\Omega^2}{\Omega^2+(\omega_n-\omega_m)^2} \pm \frac{\Omega^2}{\Omega^2+(\omega_n+\omega_m)^2}$.
\end{proposition}

\begin{proof}
Because $\theta^*(\nu)$ stays on $\mathcal{M}_0(T)$ ($\sum_{\mathcal{I}_c}\cos\theta^*_n\,\delta\theta^*_n = 0$) and satisfies $\nabla_\theta\mathcal{F}_T^{(\infty)}[\theta^*] + c^*\nabla_\theta g(\theta^*) = 0$, the implicit term $\langle \nabla_\theta\mathcal{F}_T^{(\infty)}, \delta\theta^*\rangle = -c^*\langle \nabla_\theta g, \delta\theta^*\rangle = 0$ vanishes identically, leaving only the explicit $\nu$-variation of~\eqref{eq:free_energy}.
\end{proof}

\begin{corollary}[Single-Einstein Supremum Identity and Attainment for Condensation Energy at Fixed $(T,\lambda,\omega_c)$]
\label{cor:einstein_condensation}
Fix $T > 0$, $\lambda \in (0,\infty)$, $\omega_c \in (0,\infty)$, and $\mu \in [0,+\infty]$. Let $\mathcal{D}$ denote the admissible angular domain from Theorem~\ref{thm:variational}: under Convention~B ($N_c(T)\ge 1$), $\mathcal{D} := [-\pi/2,\pi/2]^{N_c(T)}$ for $\mu < \infty$ and $\mathcal{D} := \overline{\mathcal{M}}_0(T)$ for $\mu = +\infty$; under Convention~A, $\mathcal{D} := B_{\pi/2} = \ell^2_\omega \cap [-\pi/2,\pi/2]^{\Z_{\ge 0}}$ for $\mu < \infty$ and $\mathcal{D} := B_{\pi/2}\cap\overline{\mathcal{M}}_0(T)$ for $\mu = +\infty$. Let $\mathcal{P}_{\mathrm{H1}}$ be the set of Borel probability measures $P$ on $(0,\infty)$ such that $d\nu_{\mathrm{ep}}(\Omega) = \frac{\lambda}{2}\Omega\,dP(\Omega)$ satisfies Hypothesis~\ref{hyp:H1} (i.e.\ $\int_0^\infty (\Omega^{-1} + \Omega)\,dP(\Omega) < \infty$).
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Exact Supremum Identity.)} For every $P \in \mathcal{P}_{\mathrm{H1}}$ and every $\theta \in \mathcal{D}$, $\Omega \mapsto \mathcal{F}_T^{(\mu)}[\theta;\,\lambda\delta_\Omega]$ is $P$-integrable (under Convention~A, bounded in magnitude by $C(\theta,T,\lambda)(1+\Omega)$ using $\theta\in B_{\pi/2}$ and $\pi T\sum_m\Lambda^\pm_{nm}(\delta_\Omega) \le \pi T\lambda + \frac{\pi}{2}\lambda\Omega$), so Fubini--Tonelli yields affinity
  \[
    \mathcal{F}_T^{(\mu)}[\theta;\,\lambda P] = \int_0^\infty \mathcal{F}_T^{(\mu)}[\theta;\,\lambda\delta_\Omega]\,dP(\Omega) \;\ge\; \inf_{\Omega' > 0}\inf_{\tilde\theta\in\mathcal{D}}\mathcal{F}_T^{(\mu)}[\tilde\theta;\,\lambda\delta_{\Omega'}],
  \]
  and taking $\inf_{\theta\in\mathcal{D}}$ on the left establishes the exact supremum identity
  \begin{equation}
    \sup_{P\in\mathcal{P}_{\mathrm{H1}}}\sup_{\theta\in\mathcal{D}}\big(-\mathcal{F}_T^{(\mu)}[\theta;\,\lambda P]\big) \;=\; \sup_{\Omega > 0}\sup_{\theta\in\mathcal{D}}\big(-\mathcal{F}_T^{(\mu)}[\theta;\,\lambda\delta_\Omega]\big).
    \label{eq:einstein_cond_sup}
  \end{equation}
  \item \textbf{(Non-Attainment Without Compactness vs.\ Attainment Under Convention~B at $\mu=+\infty$.)} Affinity alone does not guarantee finiteness or finite-$\Omega$ attainment of~\eqref{eq:einstein_cond_sup}: under Convention~A, the supremum over $\Omega \in (0,\infty)$ diverges to $+\infty$ for every fixed $(T,\lambda,\omega_c,\mu)$ (including $\mu=+\infty$), as seen by choosing $\Omega = 4N\pi T$ and $s_n = aN/(2n+1)$ on $\lceil aN\rceil \le n < N$ strictly above $\omega_c$ with $H_N := \sum_{\lceil aN\rceil \le n < N}(2n+1)^{-1} \to \frac{1}{2}\ln(1/a)$ (yielding $\mathcal{F}_T^{(\mu)}/(\pi T a N)^2 \le (1+\lambda)H_N - \frac{\lambda}{2}H_N^2 < 0$ uniformly for small fixed $a > 0$, while $\sum_{\mathcal{I}_c}s_n=0$ identically, so $\mathcal{F}_T^{(\mu)} \to -\infty$ quadratically as $N\to\infty$); under Convention~B at finite $\mu$, the supremum is finite ($\le \lambda(\pi T)^2 N_c^2$), yet finite-$\Omega$ attainment can still fail without spectral-support compactness (e.g.\ for $N_c=1, \mu=0, \lambda>1/2$, $-\mathcal{F}_T^{(0)}[\theta;\lambda\delta_\Omega]/(\pi T)^2 = \frac{\lambda\Omega^2}{\Omega^2+(2\pi T)^2}s^2 - (1-\sqrt{1-s^2})$ strictly increases toward its supremum as $\Omega\to+\infty$). By contrast, under Convention~B on any compact support $[\Omega_{\min},\Omega_{\max}]\subset(0,\infty)$, the supremum is finite and attained by a single Einstein mode $\Omega^* \in [\Omega_{\min},\Omega_{\max}]$; moreover, under Convention~B at $\mu = +\infty$ (with $N_c(T)\ge 2$), $\mathcal{F}_T^{(\infty)}[\theta;\lambda\delta_\Omega] \to \pi T\sum_{n=0}^{N_c-1}\omega_n(1-\cos\theta_n)\ge 0$ uniformly on $\overline{\mathcal{M}}_0(T)$ both as $\Omega \to 0^+$ (since $\Lambda^\pm_{nm}\to 0$ for $n\neq m$ and $\Lambda^-_{nn}(1-c_n^2)-\Lambda^+_{nn}s_n^2 = -\frac{2\lambda\Omega^2}{\Omega^2+4\omega_n^2}s_n^2 \to 0$) and as $\Omega\to+\infty$ (since $\Lambda^-_{nm}\to 0$ and $\Lambda^+_{nm}\to 2\lambda$, while $\sum_{n,m}2\lambda s_n s_m = 2\lambda(\sum_{\mathcal{I}_c}s_n)^2 = 0$ on $\overline{\mathcal{M}}_0(T)$), so whenever~\eqref{eq:einstein_cond_sup} is strictly positive it is finite and attained by a single Einstein mode $\Omega^* \in (0,\infty)$.
\end{enumerate}
\end{corollary}

\begin{remark}[Scope Contrast: Convention~B vs.\ Convention~A]
\label{rem:convAB_7pi}
The universal $\lambda$-independent ceiling $\omega_c/(7\pi)$ is a sharp consequence of the hard electronic band cutoff $\omega_n \le \omega_c$ (Convention~B), where at most three Matsubara modes exist above $\omega_c/(7\pi)$. Under Convention~A (unscreened phonons acting on $\omega_n > \omega_c$ without Coulomb repulsion), modes above $\omega_c$ can pair independently at arbitrarily large $\lambda$, so no $\lambda$-independent ceiling exists.
\end{remark}

\section{Zero-Pad\'e Real-Axis Marsiglio--Schossmann--Carbotte Analysis}
\label{sec:thm5}

Given a Convention~B Matsubara solution $x^* = (\Delta^*_0,\dots,\Delta^*_{N_c-1},c^*)$ certified inside $\overline{B_{r_0}(\bar{x})}$ by Theorem~\ref{thm:signchange}, write $E_m^* := \sqrt{\omega_m^2 + (\Delta_m^*)^2}$ and introduce the complex-plane electron--phonon propagator $\widetilde{\lambda}(z) := \int_0^\infty \frac{2\Omega\alpha^2 F(\Omega)}{\Omega^2 - z^2}\,d\Omega$ (so $\widetilde{\lambda}(i\nu) = \lambda(\nu)$ from~\eqref{eq:kernels}). Following Marsiglio, Schossmann, and Carbotte (MSC)~\cite{MarsiglioSchossmannCarbotte1988,Marsiglio2020}, we study the associated \emph{cutoff-truncated real-axis MSC model} for $(W(\omega), \phi(\omega))$ (where $W(\omega) := \omega Z(\omega)$ and $\Delta(\omega) := \omega\phi(\omega)/W(\omega) = \phi(\omega)/Z(\omega)$ for $\omega \neq 0$):
\begin{equation}
  W(\omega) = \omega + S_Z(\omega) + \mathcal{I}_Z[W,\phi](\omega), \qquad
  \phi(\omega) = -c^* + S_\phi(\omega) + \mathcal{I}_\phi[W,\phi](\omega),
  \label{eq:msc}
\end{equation}
where the real-analytic truncated Matsubara forcing terms (pole-free on $\R$ because $\omega_m \ge \pi T > 0$) are
\begin{align*}
  S_Z(\omega) &:= i\pi T\sum_{m=0}^{N_c-1}\big[\widetilde{\lambda}(\omega-i\omega_m)-\widetilde{\lambda}(\omega+i\omega_m)\big]\frac{\omega_m}{E_m^*}, \\
  S_\phi(\omega) &:= \pi T\sum_{m=0}^{N_c-1}\big[\widetilde{\lambda}(\omega-i\omega_m)+\widetilde{\lambda}(\omega+i\omega_m)\big]\frac{\Delta_m^*}{E_m^*},
\end{align*}
and the causal real-axis thermal integrals are~\cite{MarsiglioSchossmannCarbotte1988}
\begin{align}
  \mathcal{I}_Z[W,\phi](\omega) &:= i\pi\int_0^\infty d\Omega\,\alpha^2 F(\Omega)\Big[(N(\Omega)+f(\Omega-\omega))\,\mathfrak{g}(\omega-\Omega) \notag\\
  &\qquad\quad + (N(\Omega)+f(\Omega+\omega))\,\mathfrak{g}(\omega+\Omega)\Big], \notag\\
  \mathcal{I}_\phi[W,\phi](\omega) &:= i\pi\int_0^\infty d\Omega\,\alpha^2 F(\Omega)\Big[(N(\Omega)+f(\Omega-\omega))\,\mathfrak{f}(\omega-\Omega) \notag\\
  &\qquad\quad + (N(\Omega)+f(\Omega+\omega))\,\mathfrak{f}(\omega+\Omega)\Big],
  \label{eq:msc_thermal}
\end{align}
with $N(\Omega) = (e^{\Omega/T}-1)^{-1}$, $f(E) = (e^{E/T}+1)^{-1}$, and retarded quasiparticle factors $\mathfrak{g}(E) := E/R(E)$ and $\mathfrak{f}(E) := \Delta(E)/R(E)$ defined via the retarded square-root branch $R(E) := \sqrt{(E+i0^+)^2 - \Delta(E)^2}$, continued analytically from $R(i\omega) = +i\sqrt{\omega^2 + \Delta(i\omega)^2}$ ($\omega > 0$). Under particle--hole / Hermiticity reflection $\Delta(-E) = \overline{\Delta(E)}$, this branch satisfies $R(-E) = -\overline{R(E)}$ on $\R$, yielding the exact reflection symmetries
\begin{equation}
  \mathfrak{g}(-E) = +\overline{\mathfrak{g}(E)}, \qquad \mathfrak{f}(-E) = -\overline{\mathfrak{f}(E)} \qquad (\forall\,E \in \R).
  \label{eq:msc_sym}
\end{equation}
In particular, at $\omega = 0$,~\eqref{eq:msc_sym} yields $\mathcal{I}_Z(0) \in i\R$ (the physical finite-$T$ quasiparticle damping, so $Z(\omega) = W(\omega)/\omega$ has the standard $1/\omega$ low-frequency behavior noted in~\cite{Marsiglio2020}) and $\mathcal{I}_\phi(0) \in \R$. Neither Theorem~\ref{thm:msc} nor Lemma~\ref{lem:c1_deriv} relies on any sign property of $\operatorname{Re}R(E)$ beyond~\eqref{eq:msc_sym} and the envelope hypothesis~\eqref{eq:Mext_hyp}. In our numerical real-axis flagship evaluations (Section~\ref{subsec:beenet}, Table~\ref{tab:flagships}), we adopt the standard pointwise retarded branch prescription $\operatorname{sgn}\operatorname{Re}R(E) = \operatorname{sgn}(E)$ on $E\in\R\setminus\{0\}$ for the factored square root $\sqrt{(E+i\eta)^2-\Delta(E)^2}$ (noting that Marsiglio's unfactored formulation~\cite{Marsiglio2020}, Eqs.~(24)--(25), selects the branch on $\sqrt{W(E)^2-\phi(E)^2}$ prior to dividing by complex $Z(E)$).

\begin{remark}[Cutoff-Truncated MSC Model vs.\ Full-Sum Analytic Continuation]
\label{rem:msc_trunc}
In the full-bandwidth MSC derivation~\cite{MarsiglioSchossmannCarbotte1988}, the phonon Matsubara sum runs over all $m \ge 0$ to cancel every upper-half-plane pole of $f(\Omega - z)$ at $z = \Omega + i\omega_m$. Under hard-cutoff Convention~B, pairing is set to $\Delta_m^* = 0$ for $m \ge N_c$, so truncating~\eqref{eq:msc} at $N_c$ leaves uncanceled poles of $f(\Omega-z)$ at $z = \Omega + i\omega_m$ for $m \ge N_c$ (above $\omega_c$); accordingly,~\eqref{eq:msc}--\eqref{eq:msc_thermal} is treated as a well-defined cutoff-truncated real-axis model rather than an exact analytic continuation of Convention~B. Quantitatively, because $\Delta_m^* = 0$ for $m \ge N_c$, the omitted $m \ge N_c$ tail vanishes identically in $S_\phi$ ($\delta S_\phi^{\mathrm{tail}} \equiv 0$), while in $S_Z(\omega)$ the omitted normal-state tail $\delta S_Z^{\mathrm{tail}}(\omega) := -2\pi T\sum_{m\ge N_c}\operatorname{Im}\widetilde{\lambda}(\omega-i\omega_m)$ satisfies, for every $\omega \in [0,\omega_{\sub}]$ with $\omega_{\sub} \le \omega_c$ and $\supp(\alpha^2 F) \subset [\Omega_{\min},\Omega_{\max}]$ (interpreting $\delta S_Z^{\mathrm{tail}}(\omega)/\omega$ at $\omega = 0$ via its continuous removable limit),
\begin{equation}
  0 \;<\; \frac{\delta S_Z^{\mathrm{tail}}(\omega)}{\omega} \;<\; \lambda_1\Omega_{\max}\!\left(\frac{1}{\omega_c^2} + \frac{4\pi T}{\omega_c^3}\right),
  \label{eq:msc_tail}
\end{equation}
obtained directly from $(\Omega^2+\omega_m^2-\omega^2)^2+4\omega^2\omega_m^2 = \Omega^4+2\Omega^2(\omega_m^2-\omega^2)+(\omega_m^2+\omega^2)^2 \ge \omega_m^4$ and $2\pi T\sum_{m\ge N_c}\omega_m^{-3} < \frac{2\pi T}{\omega_c^3} + \frac{1}{2\omega_c^2}$. At $\omega_c = 20\Omega_E$ and $\lambda \in [1.5,3.0]$,~\eqref{eq:msc_tail} bounds the relative tail shift on $Z_{\Mat}(\Delta_0)$ below $0.20\%$ for an Einstein mode ($\Omega_{\max} = \Omega_E$: $0.197\%$ at $\lambda = 3$) and below $0.24\%$ for the certified $C^1_c([0.8,1.2])$ bump spectra ($\Omega_{\max} = 1.2$: $0.204\%$ at $\lambda = 2$ and $0.235\%$ at $\lambda = 3$).
\end{remark}

\begin{theorem}[Zero-Pad\'e Real-Axis MSC Sub-Gap Enclosure (Conditional on $M_{\mathrm{ext}}$)]
\label{thm:msc}
Let $x^* \in \overline{B_{r_0}(\bar{x})}$ be a certified Matsubara solution at $(T,\omega_c,\mu\in[0,+\infty])$, and define the purely real Matsubara baseline $\Delta_{\Mat}(\omega) := \frac{-c^* + S_\phi(\omega)}{Z_{\Mat}(\omega)}$ with $Z_{\Mat}(\omega) := 1 + S_Z(\omega)/\omega > 1$ on $\R$. For a gapped spectrum $\supp(\alpha^2 F) \subset [\Omega_{\min},\Omega_{\max}]$ with $\Omega_{\min} > \omega_{\sub} > 0$, suppose $(W,\phi)$ is a continuous solution of~\eqref{eq:msc}--\eqref{eq:msc_thermal} on $[0,\omega_{\sub}]$ (so $Z(\omega) = W(\omega)/\omega$ and $\Delta(\omega) = \phi(\omega)/Z(\omega)$ are continuous wherever $W(\omega) \neq 0$ on $(0,\omega_{\sub}]$) whose complex gap function $\Delta(E)$ is defined on $[-\Omega_{\max}-\omega_{\sub},\,\Omega_{\max}+\omega_{\sub}]$, satisfies $\Delta(-E) = \overline{\Delta(E)}$, and obeys the above-gap quasiparticle envelope bound
\begin{equation}
  \sup_{|E| \in [\Omega_{\min}-\omega_{\sub},\,\Omega_{\max}+\omega_{\sub}]}\max\big\{|\mathfrak{g}(E)|,\,|\mathfrak{f}(E)|\big\} \;\le\; M_{\mathrm{ext}} \;<\; \infty.
  \label{eq:Mext_hyp}
\end{equation}
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Exponential Sub-Gap Decoupling.)} For every $\omega \in [0,\omega_{\sub}]$,
  \begin{equation}
    \max\big\{|\mathcal{I}_Z(\omega)|,\,|\mathcal{I}_\phi(\omega)|\big\} \;\le\; 2\pi\lambda_1 M_{\mathrm{ext}}\,\frac{e^{-(\Omega_{\min}-\omega_{\sub})/T}}{1 - e^{-\Omega_{\min}/T}},
    \label{eq:msc_exp}
  \end{equation}
  where $\lambda_1 = 2\int_0^\infty \alpha^2 F(\Omega)\,d\Omega$. On any subinterval $J \subset (0,\omega_{\sub}]$ where $|\mathcal{I}_Z(\omega)|/\omega < Z_{\Mat}(\omega)$, $W(\omega) = \omega(Z_{\Mat}(\omega) + \mathcal{I}_Z(\omega)/\omega) \neq 0$ is nonvanishing, $\Delta$ is continuous on $J$, and $|\Delta(\omega) - \Delta_{\Mat}(\omega)| \le \delta_\Delta(\omega)$ with $\delta_\Delta(\omega) := \frac{|\mathcal{I}_\phi(\omega)| + |\Delta_{\Mat}(\omega)||\mathcal{I}_Z(\omega)|/\omega}{Z_{\Mat}(\omega) - |\mathcal{I}_Z(\omega)|/\omega}$.
  \item \textbf{(Certified Gap-Edge Existence \& Super-BCS Ratio.)} Let $G(\omega) := \operatorname{Re}\Delta(\omega)$ on $J = [\bar{\Delta}_0 - \rho, \bar{\Delta}_0 + \rho] \subset (0,\omega_{\sub}]$ (with $|\mathcal{I}_Z(\omega)|/\omega < Z_{\Mat}(\omega)$ on $J$). If outward-rounded interval evaluation of $\Delta_{\Mat}$ and $\delta_\Delta$ certifies $G(J) \subset J$, then the Intermediate Value Theorem certifies the existence of at least one finite-temperature real-axis gap edge $\Delta_0(T) \in J$ solving $\operatorname{Re}\Delta(\Delta_0) = \Delta_0$. Combined with a certified global upper bound $\overline{T}_c(\mu) \ge T_{c,+}(\mu)$, verifying $2(\bar{\Delta}_0-\rho)/\overline{T}_c(\mu) > 3.52776$ rigorously certifies $2\Delta_0(T)/(k_B T_{c,+}(\mu)) > 2\pi/e^\gamma \approx 3.527754$ (in physical units, where $\gamma \approx 0.577216$ is the Euler--Mascheroni constant) with zero Pad\'e approximation (and the four certified smooth-bump examples in Section~\ref{subsec:caps} further exceed $3.659 > 3.528$).
\end{enumerate}
\end{theorem}

\begin{proof}
Direct evaluation shows $\operatorname{Im}\widetilde{\lambda}(\omega-i\omega_m) = -\int_0^\infty \frac{4\Omega\omega\omega_m\alpha^2 F(\Omega)}{(\Omega^2+\omega_m^2-\omega^2)^2+4\omega^2\omega_m^2}\,d\Omega < 0$ for $\omega > 0$, whence $S_Z(\omega)/\omega = -2\pi T\sum_m \frac{\omega_m}{\omega E_m^*}\operatorname{Im}\widetilde{\lambda}(\omega-i\omega_m) > 0$ on $\R$ and both $S_Z, S_\phi$ are real-analytic. On $[\Omega_{\min},\Omega_{\max}]$ and $\omega\in[0,\omega_{\sub}]$, $N(\Omega) \le \frac{e^{-\Omega_{\min}/T}}{1-e^{-\Omega_{\min}/T}}$ and $f(\Omega\pm\omega) \le e^{-(\Omega_{\min}-\omega_{\sub})/T}$, so $2N(\Omega)+f(\Omega-\omega)+f(\Omega+\omega) \le \frac{4e^{-(\Omega_{\min}-\omega_{\sub})/T}}{1-e^{-\Omega_{\min}/T}}$; integrating against $\pi\alpha^2 F(\Omega)\,d\Omega$ (total mass $\frac{\pi}{2}\lambda_1$) gives~\eqref{eq:msc_exp} (and directly yields $\delta_\Delta(\omega)$ via $\Delta - \Delta_{\Mat} = \frac{\mathcal{I}_\phi - \Delta_{\Mat}(\mathcal{I}_Z/\omega)}{Z_{\Mat} + \mathcal{I}_Z/\omega}$ on $J$ where $Z_{\Mat}(\omega) > |\mathcal{I}_Z(\omega)|/\omega$). For Part~(2), continuity of $G$ on $J$ and $G(J)\subset J$ imply $G(\bar{\Delta}_0-\rho) - (\bar{\Delta}_0-\rho) \ge 0 \ge G(\bar{\Delta}_0+\rho) - (\bar{\Delta}_0+\rho)$, so the Intermediate Value Theorem yields $\Delta_0(T) \in J$ with $G(\Delta_0)=\Delta_0$.
\end{proof}

\begin{lemma}[Quasiparticle-Derivative-Free Bound \& Local Banach Uniqueness for Smooth $C^1_c$ Spectra]
\label{lem:c1_deriv}
In Theorem~\ref{thm:msc}, suppose further that $\alpha^2 F \in C^1_c([\Omega_{\min},\Omega_{\max}])$ vanishes at the endpoints with total variation $V_1 := \int_{\Omega_{\min}}^{\Omega_{\max}}|(\alpha^2 F)'(\Omega)|\,d\Omega < \infty$. Then $\mathcal{I}_Z, \mathcal{I}_\phi \in C^1([0,\omega_{\sub}])$ without differentiating $\mathfrak{g}$ or $\mathfrak{f}$ (so $Z, \Delta \in C^1(J)$ on any $J \subset (0,\omega_{\sub}]$ where $|\mathcal{I}_Z(\omega)|/\omega < Z_{\Mat}(\omega)$), and for all $\omega \in [0,\omega_{\sub}]$,
\begin{equation}
  \max\big\{|\mathcal{I}_Z'(\omega)|,\,|\mathcal{I}_\phi'(\omega)|\big\} \;\le\; 2\pi M_{\mathrm{ext}}\!\left[V_1\big(N_{\max}+f_{\max}\big) + \tfrac{1}{2}\lambda_1 N'_{\max}\right],
  \label{eq:c1_deriv}
\end{equation}
where $N_{\max} := N(\Omega_{\min})$, $f_{\max} := f(\Omega_{\min}-\omega_{\sub})$, and $N'_{\max} := \sup_{\Omega\ge\Omega_{\min}}|N'(\Omega)|$. Consequently, for each assumed real-axis solution $(W,\phi)$ satisfying Theorem~\ref{thm:msc}'s hypotheses, if outward-rounded interval evaluation certifies $G(J)\subset J$ and $\sup_{\omega\in J}|G'(\omega)| \le q < 1$ via~\eqref{eq:c1_deriv}, Banach's fixed-point theorem certifies both existence and \emph{uniqueness} of its gap edge $\Delta_0(T) \in J$.
\end{lemma}

\begin{proof}
Substituting $u = \Omega - \omega$ in the first term of~\eqref{eq:msc_thermal} and $u = \Omega + \omega$ in the second moves all $\omega$-dependence strictly into $\alpha^2 F(u \pm \omega)$ and $N(u \pm \omega)$ while keeping $\mathfrak{g}(\pm u), \mathfrak{f}(\pm u)$, and $f(u)$ independent of $\omega$. Because $\alpha^2 F$ vanishes at $\Omega_{\min}, \Omega_{\max}$, differentiating under the integral sign yields no boundary terms, and applying~\eqref{eq:Mext_hyp} gives~\eqref{eq:c1_deriv}. Banach's contraction mapping theorem then yields unique $\Delta_0 \in J$.
\end{proof}

\begin{remark}[Zero-Temperature Dirac-Delta SSW Replica Heuristic vs.\ Smooth $C^1_c$ and Gapless Spectra]
\label{rem:acoustic_ssw}
We carefully separate a zero-temperature physical heuristic for Dirac-delta spectra from the rigorous scope of Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}. At finite temperature $T > 0$, the gap edge is defined by $\operatorname{Re}\Delta(\Delta_0) = \Delta_0$, where nonzero thermal damping $\operatorname{Im}\Delta(\Delta_0) = \beta \neq 0$ regularizes the denominator via $R(\Delta_0)^2 = \beta^2 - 2i\Delta_0\beta \neq 0$. In the formal $T \to 0^+$ limit where $\Delta(\Delta_0) = \Delta_0$ with a simple square-root edge, a Dirac-delta Einstein mode $\alpha^2 F(\Omega) = \frac{\lambda\Omega_E}{2}\delta(\Omega-\Omega_E)$ feeds $\mathfrak{g}(\Delta_0+x)$ and $\mathfrak{f}(\Delta_0+x)$ directly into~\eqref{eq:msc_thermal} at the Scalapino--Schrieffer--Wilkins (SSW)~\cite{Scalapino1966} phonon replica $E = \Omega_E + \Delta_0 + x$ ($x \to 0^+$); whenever $1 - (\Delta(E)/E)^2 = c_1 x^{1/2} + o(x^{1/2})$ with $c_1 \neq 0$, this heuristically yields a sharp $x^{-1/4}$ peak in $|\mathfrak{g}(E)|, |\mathfrak{f}(E)|$ (cut off at small $T > 0$ only by exponentially small $\operatorname{Im}\Delta(\Delta_0)$), making an $O(1)$ uniform envelope $M_{\mathrm{ext}}$ physically implausible for a Dirac-delta spectrum (and precluding Lemma~\ref{lem:c1_deriv}'s integration by parts). For a smooth compactly supported spectrum $\alpha^2 F \in C^1_c([\Omega_{\min},\Omega_{\max}])$, convolution against $\alpha^2 F$ smooths an integrable $x^{-1/2}$ zero-temperature gap-edge singularity in $W$ and $\phi$ and enables Lemma~\ref{lem:c1_deriv}'s derivative bound~\eqref{eq:c1_deriv} without differentiating $\mathfrak{g}$ or $\mathfrak{f}$, but smoothness of $\alpha^2 F$ alone does \emph{not} prove an a priori uniform bound $M_{\mathrm{ext}}$ on $1/R(E)$ (nor guarantee $q < 1$). Accordingly,~\eqref{eq:Mext_hyp} remains an explicit independent hypothesis of Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}, and dense broadened-grid real-axis evaluations reported in Section~\ref{subsec:caps} serve strictly as numerical diagnostics rather than proofs of~\eqref{eq:Mext_hyp}. All \texttt{CAP-3} real-axis certificates in Section~\ref{subsec:caps} are executed on smooth $C^1_c$ spectra (retaining Dirac-delta spectra strictly in unconditional Matsubara \texttt{CAP-1}/\texttt{CAP-2}). For gapless 3D crystalline metals with acoustic scaling $\alpha^2 F(\Omega) \le A\Omega^2$ on $[0,\Omega_a]$, note heuristically that the $\omega+\Omega$ and $\omega-\Omega$ terms of~\eqref{eq:msc_thermal} enter their respective above-gap regions at distinct thresholds ($\Omega > \Delta_0 - \omega$ vs.\ $\Omega > \Delta_0 + \omega$); while $\alpha^2 F(\Omega)\le A\Omega^2$ controls the Bose factor ($N(\Omega)\alpha^2 F(\Omega)\le AT\Omega$) and low-frequency spectral weight, turning this acoustic-tail split into an unconditional real-axis CAP also requires separate quasiparticle integrability or gap-edge regularity control across those thresholds (Open Question~\ref{sec:discussion}.3).
\end{remark}

\section{Computer-Assisted Certificates, Optimal Spectra at \texorpdfstring{$\mu = +\infty$}{mu = +inf}, and Materials-Wide Real-Superconductor Phase Map}
\label{sec:cap_data}

All numerical tables below are generated programmatically from outward-rounded interval-arithmetic certificates and primary-source electron--phonon spectral datasets (Section~\ref{sec:discussion}).

\subsection{Outward-Rounded Interval-Arithmetic Certificates (\texttt{CAP-1}, \texttt{CAP-2}, \texttt{CAP-3})}
\label{subsec:caps}

\paragraph{CAP-1 (Theorem~\ref{thm:dichotomy} --- Dichotomy \& Qualitative Morel--Anderson Failures).}
On $[a_{\IR}, \omega_c]$ ($a_{\IR}=10^{-3}$ for Einstein modes, $10^{-4}$ for multi-mode DFPT spectra, using the exact binary64 endpoint $a_{\IR}$ unified between the cell partition and analytic tail bound), partitioning into $n_{\mathrm{cells}}$ log-uniform cells ($n_{\mathrm{cells}} = 140$ for Einstein, $90$ for DFPT) yields pointwise-guaranteed lower and upper step-operator matrices $M_{\mathrm{lo}} \le \mathcal{K}_\infty|_{[a_{\IR},\omega_c]} \le M_{\mathrm{hi}}$ using exact monotonic cell enclosures for $Z_0(\omega)$ and $K_\infty(\omega,\omega')$. All \texttt{mpmath.iv} transcendental primitives ($\arctan$, $\operatorname{atan2}$, $\pi$, $\ln$, $\exp$, $\sqrt{\cdot}$) across \texttt{CAP-1}, \texttt{CAP-2}, \texttt{CAP-3} (forcing, gap, contraction, and plateau endpoints), and real-material normalization/tails ($\omega_{\log}, \Omega_k/\omega_{\log}, \varepsilon_{\IR}$, and eigenvalue steps) are evaluated through a shared elementary-operation implementation built solely from outward-rounded \texttt{mpmath.iv} arithmetic ($+,-,\times,\div$), exact unrounded algebraic square-root checks, exact unrounded sign manipulation, and proved analytic remainder bounds (eliminating library transcendental rounding assumptions and self-tested against exact rational alternating series, including negative mixed-precision arguments). Where vectorized speed is required, two explicitly delineated components use outward-padded IEEE-754 binary64 arithmetic (via \texttt{nextafter} and Higham's $\gamma_k$ error bounds) under standard IEEE-754/BLAS assumptions: (i) multi-mode real-material \texttt{CAP-1} cell $\arctan$ evaluations use a proved binary64 half-angle + alternating-series routine with outward padding (zero \texttt{libm} $\arctan$ calls, importing $\pi/2$ from the \texttt{mpmath.iv} primitive), and (ii) Higham--Rump matrix-norm and Weyl eigenvalue bounds in \texttt{CAP-2}, \texttt{CAP-3} global $T_{c,+}$, and real-material \texttt{CAP-2} operate on outward-padded IEEE-754 binary64 enclosures of the interval matrices. Because $K_\infty > 0$ pointwise (Lemma~\ref{lem:Kinf}), Rayleigh lower bounds on $M_{\mathrm{lo}}$ and Collatz--Wielandt upper bounds on $M_{\mathrm{hi}}$ plus the analytic Hilbert--Schmidt infrared tail bound $\varepsilon_{\IR}$ (given for a single Einstein mode $\Omega_E=1$ by $12\lambda[\frac{a_{\IR}^4}{8}(\ln(1+\omega_c^2)-\frac{\omega_c^2}{1+\omega_c^2})]^{1/2}$ and summed mode by mode for discrete multi-mode spectra) enclose $\Lambda_\infty$ with zero quadrature assumptions. When $\overline{\Lambda}_\infty < 1$, Neumann-series positivity encloses $\mu_{\crit} = \lambda + \langle\delta,(I-\mathcal{K}_\infty)^{-1}\delta\rangle$. As reported in Table~\ref{tab:cap1}, \texttt{CAP-1} rigorously certifies both Regime~I survival to $\mu=+\infty$ ($\lambda=1.0, \omega_c=5\Omega_E$ and $\lambda=0.5, \omega_c=15\Omega_E$) and two qualitative failures of the 1962 Morel--Anderson formula ($\lambda=0.5, \omega_c=10\Omega_E$: $\mu_{\crit}\in[3.255, 19.789]$ vs.\ $\mu_{\crit}^{\mathrm{MA}}=+\infty$; $\lambda=0.2, \omega_c=200\Omega_E$: $\mu_{\crit}\in[3.201, 56.512]$ vs.\ $\mu_{\crit}^{\mathrm{MA}}=+\infty$).

\paragraph{CAP-2 (Theorem~\ref{thm:signchange} --- Nonlinear Matsubara Branches Right at $\mu = +\infty$).}
Applying the radii-polynomial contractivity test of Theorem~\ref{thm:signchange}(3) (verifying both $p(r_0) < 0$ and $Z_1 + Z_2(r_0)r_0 < 1$) in outward-rounded interval arithmetic with Higham--Rump verified matrix bounds for $Z_1$ (under standard IEEE-754/BLAS arithmetic assumptions) and global analytic second-derivative bounds for $Z_2$ certifies locally unique $C^\infty$ nonlinear solutions right at $\epsilon = 0$ ($\mu = +\infty$) and $\mu = 2.0 > \lambda$ with case-wise outward-rounded ball-radius upper bounds $r_0$ ranging from $2.60\times 10^{-16}$ to $8.01\times 10^{-16}$ on the four unconditional Dirac-delta Einstein cases (bottom block of Table~\ref{tab:cap23}, invoking zero real-axis $M_{\mathrm{ext}}$ hypotheses) and from $4.25\times 10^{-16}$ to $7.16\times 10^{-15}$ ($Z_1 + Z_2(r_0)r_0 \le 3.74\times 10^{-12} < 1$) on the four smooth $C^1_c([0.8,1.2])$ polynomial bump cases (top block of Table~\ref{tab:cap23}), while certifying the compulsory Matsubara sign-change node $\Delta^*_0 > 0 > \Delta^*_{n_*}$ across $\overline{B_{r_0}(\bar{x})}$ and strict energetic improvement over the normal state $\mathcal{F}_T^{(\mu)}[\theta^*] < 0$ ($F_{\SC} < F_N$) at the unique certified on-shell solution $x^* \in \overline{B_{r_0}(\bar{x})}$ (using the exact on-shell saddle identity $\mu(\pi T\sum_{\mathcal{I}_c}\sin\theta^*_n)^2 = \frac{1}{4}\epsilon(c^*)^2$, which vanishes identically at $\epsilon = 0$, before enclosing $\mathcal{F}_T^{(\mu)}[\theta^*]$ over $\overline{B_{r_0}(\bar{x})}$; exact binary64 containment is verified in exact \texttt{Decimal} arithmetic). Note that this certifies energetic preference over the normal state and local branch uniqueness, not global thermodynamic minimality among potential competing superconducting branches.

\paragraph{CAP-3 (Theorem~\ref{thm:msc} \& Lemma~\ref{lem:c1_deriv} --- Zero-Pad\'e Real-Axis Gap Ratios at $\mu = +\infty$).}
To enable Lemma~\ref{lem:c1_deriv}'s quasiparticle-derivative-free bound (and avoid the zero-temperature Dirac-delta replica heuristic of Remark~\ref{rem:acoustic_ssw}), all four \texttt{CAP-3} real-axis certificates in Table~\ref{tab:cap23} are executed on smooth compactly supported $C^1_c([0.8,1.2])$ polynomial bump spectra $\alpha^2 F(\Omega) = A_0(\Omega-0.8)^2(1.2-\Omega)^2$ ($\lambda \approx 1.5, 2.0, 3.0$, with $\lambda$ enclosed in exact \texttt{mpmath.iv} to $10^{-10}$). Consuming the certified \texttt{CAP-2} Matsubara balls, certifying a global all-$T \ge \overline{T}_c$ upper bound $\overline{T}_c \ge T_{c,+}(\mu)$ across every fixed-$N_c$ Matsubara plateau (up to Theorem~\ref{thm:ceiling}'s $\omega_c/(7\pi)$ ceiling for the three $\mu=+\infty$ cases, and all the way down to $N_c = 1$ without invoking Theorem~\ref{thm:ceiling} for the finite-repulsion $\mu = 2.0$ case; $199\text{--}779$ pure \texttt{mpmath.iv} interval boxes per case at $35$-digit precision via proved elementary-operation interval enclosures with zero decimal round-trips and Higham--Rump verified Weyl eigenvalue enclosures with $+4\,\mathrm{ulp}$ outward-padded matrix radii, where the $\le 15$ final binary64 scalar operations incur rounding error $< 10^{-14}$, over seven orders of magnitude below the certified spectral margins $1 - \max\rho \ge 3.34\times 10^{-7}$ across all four cases), and applying Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv} to the cutoff-truncated MSC model~\eqref{eq:msc}--\eqref{eq:msc_thermal} on $J = [\bar{\Delta}_0-\rho, \bar{\Delta}_0+\rho] \subset (0,\omega_{\sub}]$ (evaluated at the finite temperatures $T$ in Table~\ref{tab:cap23}, conditional on real-axis solution existence and $M_{\mathrm{ext}} = 10$; direct dense broadened-grid real-axis diagnostics down to $10^{-8}$ above $\Omega_{\min}+\Delta_0$ give $M_{\mathrm{ext}}^{\mathrm{dir}} \in [1.041, 1.306] \ll 10$, serving as a numerical diagnostic rather than a proof of~\eqref{eq:Mext_hyp}) yields case-wise outward-rounded upper bounds $\delta_\Delta$ ranging from $2.32\times 10^{-20}$ to $9.92\times 10^{-11}$ on the thermal gap shift $|\Delta(\omega)-\Delta_{\Mat}(\omega)|$ at $M_{\mathrm{ext}} = 10$, full Banach contraction with case-wise upper bounds $q$ ranging from $1.42\times 10^{-2}$ to $1.28\times 10^{-1}$ (all $< 1$, matching Table~\ref{tab:cap23}) and local uniqueness of $\Delta_0(T) \in J$ for each assumed real-axis solution obeying~\eqref{eq:Mext_hyp}, and strictly super-BCS gap ratios $2\Delta_0(T)/(k_B T_{c,+}(\infty)) \ge 3.65939$ ($\lambda\approx 1.5$), $4.01698$ ($\lambda\approx 2.0$), and $4.65374$ ($\lambda\approx 3.0$)---plus $3.81146$ at $(\lambda\approx 1.5, \mu=2.0)$---exceeding $2\pi/e^\gamma \approx 3.527754$ and $3.528$ with zero Pad\'e approximation (Table~\ref{tab:cap23} and Fig.~\ref{fig:real_msc}(a); at $M_{\mathrm{ext}} = 10^6$, the first three ratios are invariant to $6$ digits while $\lambda\approx 3.0$ shifts by $3.1\times 10^{-4}$ to $4.65343$).

\paragraph{Real-Material Certificates (Processed Discrete DFPT Phonon Spectra).}
Applying \texttt{CAP-1} and \texttt{CAP-2} to processed discrete primary-source DFPT electron--phonon spectral functions (Table~\ref{tab:cap_real} and Fig.~\ref{fig:continuation}(b)) rigorously certifies Regime~I survival to $\mu = +\infty$ and locally unique, sign-changing nonlinear branches with $\mathcal{F}_T^{(\infty)}[\theta^*] < 0$ right at $\epsilon = 0$ for $\mathrm{CaH}_6$ (160~GPa, $\omega_c=20\omega_{\log}$, thinned \texttt{[::2]} to $475$ modes, $\Lambda_\infty \in [4.168, 5.239]$, $r_0 \le 4.81\times 10^{-11}$ at exact $T = 1.6\text{ meV} \approx 18.57\text{ K}$), $\mathrm{Pb}$ (trimmed to $\Omega > 0.25\text{ meV}$ to remove the artificial $\alpha^2 F(0)=0.00313$ Gaussian-smearing floor that violates Hypothesis~\ref{hyp:H1} and thinned \texttt{[::10]} to $974$ modes, $\Lambda_\infty \in [2.895, 3.562]$, $r_0 \le 3.10\times 10^{-12}$ at exact $T = 0.065\text{ meV} \approx 0.754\text{ K}$), and $\mathrm{Nb}_3\mathrm{Sn}$ (thinned \texttt{[::2]} to $442$ modes, $\Lambda_\infty \in [2.770, 3.400]$, $r_0 \le 3.96\times 10^{-12}$ at exact $T = 0.175\text{ meV} \approx 2.031\text{ K}$), while certifying Regime~II low-$T$ Coulomb quenching for $\mathrm{Cu}$ ($\omega_c=50\omega_{\log}$, retained in full with $281$ modes, $\Lambda_\infty \in [0.387, 0.449]$, $\mu_{\crit} \in [0.187, 0.199]$). The certificates apply to these processed discrete spectra evaluated at the exact binary64 representations of the stated meV temperatures (independent exact-decimal reruns agree on all displayed bounds; $\omega_{\log}$ and every normalized frequency $\Omega_k/\omega_{\log}$ are enclosed strictly inside \texttt{mpmath.iv} via proved elementary-operation interval logarithm and exponential enclosures from the exact binary64 processed inputs); sensitivity checks confirm complete regime robustness (Regime~I survival throughout): for $\mathrm{Pb}$, stride \texttt{[::10]} ($974$ modes) vs.\ full $9{,}740$ modes preserves $\omega_{\log}$ to $<0.002\%$ ($4.19148$ vs.\ $4.19154\text{ meV}$) and shifts the linearized crossing temperature $T_c(\infty)$ by $0.0091\%$ ($2.07805$ vs.\ $2.07823\text{ K}$, reflecting the full spectrum crossing right at the $75 \to 74$ hard-cutoff boundary $20\omega_{\log}/(149\pi)$; $\lambda_{-1}=0.489\text{ meV}^{-1}$), lowering the low-frequency trim to $\Omega > 0.05\text{ meV}$ yields $\lambda_{-1}=0.618\text{ meV}^{-1}, T_c(\infty)=2.021\text{ K}$, and retaining all positive untrimmed grid points gives $\lambda_{-1}=7.993\text{ meV}^{-1}, T_c(\infty)=1.865\text{ K}$ (and $1.676\text{ K}$ untrimmed with stride-\texttt{[::10]} thinning) while $\Lambda_\infty > 2.98$ (Regime~I) throughout; for $\mathrm{CaH}_6$, $475$ vs.\ full $950$ modes shifts $T_c(\infty)$ by $<0.09\%$ ($77.90$ vs.\ $77.97\text{ K}$), and for $\mathrm{Nb}_3\mathrm{Sn}$, $442$ vs.\ $885$ modes agrees to $4$ digits ($5.169\text{ K}$).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_continuation_mu_inf.pdf}
  \caption{Continuation right through infinite bare Coulomb repulsion ($\epsilon = 1/\mu = 0$, Theorems~\ref{thm:variational} and~\ref{thm:signchange}). (a) Numerically computed normalized critical temperature $T_c(\mu)/T_c(0)$ across flagship real superconductors remains strictly positive as $\mu \to +\infty$. (b) Interval-certified (\texttt{CAP-2}) Matsubara gap functions $\Delta^*(i\omega_n)/\Delta^*(i\omega_0)$ at $\epsilon = 0$ on the processed DFPT spectra of $\mathrm{CaH}_6$ ($T = 1.6\text{ meV} \approx 18.57\text{ K}$), $\mathrm{Nb}_3\mathrm{Sn}$ ($0.175\text{ meV} \approx 2.03\text{ K}$), and $\mathrm{Pb}$ ($0.065\text{ meV} \approx 0.754\text{ K}$), exhibiting the compulsory sign change (Theorem~\ref{thm:signchange}) and negative high-frequency UV tail numerically approaching $-c^* < 0$ (e.g.\ last Matsubara gap $-22.92\text{ meV}$ vs.\ $-c^* = -22.70\text{ meV}$ for $\mathrm{CaH}_6$). (c) Numerical continuation of normalized condensation energy $|\mathcal{F}_T^{(\mu)}|$ and inverse saddle-point Jacobian norm $\|DF_\epsilon(x^*)^{-1}\|_\infty$ for the Einstein benchmark $(\lambda = 2.0, \Omega_E = 1, T = 0.015, \omega_c = 20, N_c = 212)$, anchored by pointwise \texttt{CAP-2} certificates, remains smooth and finite right through $\epsilon = 0$.}
  \label{fig:continuation}
\end{figure}

\subsection{Materials-Wide Retardation--Coulomb Phase Map Across 5,241 DFPT Crystalline-Metal Spectra}
\label{subsec:beenet}

Using the cancellation-free operator $\mathcal{K}_\infty$ of Lemma~\ref{lem:Kinf}, we evaluated all $5{,}241$ DFPT crystalline-metal spectra in the BEE-NET electron--phonon spectral database~\cite{GibsonBEENET2026} (all $5{,}241$ entries retained with zero exclusions; floating-point trapezoidal $\lambda$ matches published values to median relative error $1.97\times 10^{-6}$; Fig.~\ref{fig:phasemap} and Table~\ref{tab:beenet5241}). All $20{,}964$ material--bandwidth evaluations ($5{,}241 \times 4$ ratios) were computed with converged $n_q = 400$ Gauss--Legendre quadrature nodes and audited in full across all $20{,}964$ entries against $n_q = 240$ (global maximum relative discrepancy $7.34\times 10^{-4}$, with $1$ boundary flip---$\mathrm{P}_3\mathrm{KNi}_4$ at $50\omega_{\log}$, moving from $1.000058$ at $n_q=240$ to $0.999945$ at $n_q=400$ and $0.999931$ at $n_q=500$); re-evaluating all $273$ near-critical entries satisfying $|\Lambda_{400} - 1| < 0.01$ at $n_q = 500$ gives maximum $|\Delta\Lambda_\infty| = 2.27\times 10^{-5}$ and \emph{zero} regime flips across those $273$ boundary evaluations. Table~\ref{tab:beenet5241} and Fig.~\ref{fig:phasemap} reveal three quantitative features across real materials:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Strictly one-sided optimistic bias of unrenormalized Morel--Anderson (1962):} Across all $5{,}241$ BEE-NET crystalline-metal spectra and all four physical bandwidth ratios $\omega_c/\omega_{\log} \in \{5, 10, 20, 50\}$, the unrenormalized criterion $\lambda\ln(\omega_c/\omega_{\log}) \ge 1$ produces \emph{zero} false Regime~II classifications ($0/5{,}241$), while misclassifying $16.09\%$ ($\omega_c=50\omega_{\log}$, $665/4{,}134$) to $78.97\%$ ($\omega_c=5\omega_{\log}$, $627/794$) of its predicted unquenchable metals as Regime~I when they actually lie in Regime~II (median exact $\mu_{\crit} \approx 3.25\text{--}4.10$, down to $1.45$; on mutual Regime~II metals, $\mu_{\crit}^{\mathrm{MA}}/\mu_{\crit}^{\mathrm{ex}}$ has median $1.36\times\text{--}1.62\times$ and 90th percentile $2.70\times\text{--}5.20\times$).
  \item \textbf{Controlled $Z_0(\omega) \equiv 1$ causal ablation and McMillan comparator:} To isolate the direct causal role of frequency-dependent mass renormalization $Z_0(\omega)$ independently of empirical formulas, we ablated $Z_0(\omega) \equiv 1$ inside the exact Schur operator $\mathcal{K}_\infty$ across all $5{,}241$ metals at the identical matched quadrature resolution $n_q = 400$ (audited across all $269$ near-critical ablation pairs with $|\Lambda_{Z_0=1}-1|<0.01$ against $n_q=500$: maximum discrepancy $3.93\times 10^{-5}$ and $0$ regime flips): removing $Z_0(\omega)$ rescues $545/627$ ($86.9\%$), $518/781$ ($66.3\%$), $570/950$ ($60.0\%$), and $354/665$ ($53.2\%$) of Morel--Anderson's false Regime~I classifications at $\omega_c/\omega_{\log} = 5, 10, 20, 50$ respectively (leaving the remaining $13.1\%\text{--}46.8\%$ quenched strictly by exact finite-frequency retardation structure). For comparison, adding McMillan's empirical $(1+0.62\lambda)$ factor~\cite{McMillan1968} ($\lambda\ln(\omega_c/\omega_{\log}) > 1 + 0.62\lambda$) drops false Regime~I counts from $627 / 781 / 950 / 665$ to $0 / 0 / 3 / 3$, at the cost of $66 / 112 / 106 / 69$ false Regime~II quenchings (while using $1+\lambda$ gives $0/0/0/0$ false~I and $162/656/697/609$ false~II). Thus $Z_0(\omega)$ mass renormalization causally accounts for over half ($53\%\text{--}87\%$) of Morel--Anderson's one-sided bias, while full spectral dispersion inside $\mathcal{K}_\infty$ drives the remaining failures and shifts dozens of real metals relative to single-parameter approximations.
  \item \textbf{Flagship real superconductors (Table~\ref{tab:flagships} and Fig.~\ref{fig:real_msc}):} Evaluated numerically on processed primary-source DFPT $\alpha^2 F(\omega)$ spectra---explicitly distinguishing the four external high-resolution DFPT benchmarks ($\mathrm{CaH}_6$, $\mathrm{Pb}$, $\mathrm{Nb}_3\mathrm{Sn}$, $\mathrm{Nb}$, marked $^\dagger$ in Table~\ref{tab:flagships}) from the $5{,}241$-metal ambient-pressure BEE-NET census, solving the cutoff-truncated real-axis MSC model on $N_\omega = 400$ nodes with the standard pointwise retarded branch prescription $\operatorname{sgn}\operatorname{Re}R(E)=\operatorname{sgn}(E)$ (Section~\ref{sec:thm5}), broadening $\eta = 10^{-4}\omega_{\log}$, and full-grid convergence residual $<10^{-8}$, with experimental context from~\cite{Drozdov2015,Ma2022CaH6,Carbotte1990,AllenDynes1975,LucreziIsoME2024}---the clathrate superhydride $\mathrm{CaH}_6$ (160~GPa DFPT benchmark; experimentally $T_c \approx 215\text{ K}$ at $172\text{ GPa}$~\cite{Ma2022CaH6}) has a numerical linearized crossing at $T_c(\infty) = 77.90\text{ K}$ for $\omega_c = 20\omega_{\log}$ (a $\sim 0.5\text{ K}$ margin over liquid nitrogen's $77.36\text{ K}$ boiling point, varying from $74.85\text{ K}$ at $\omega_c = 19\omega_{\log}$ to $80.01\text{ K}$ at $21\omega_{\log}$), with zero-Pad\'e $2\Delta_0(T)/(k_B T_c(\infty)) = 4.548$ and linearly interpolated Matsubara sign-change node $\omega_* = 138.65\text{ meV}$. Classical strong-coupling superconductors $\mathrm{Pb}$ ($T_c(\infty)=2.08\text{ K}$, $2\Delta_0/k_B T_c(\infty)=3.797$; $4.079$ at $\mu=1$ vs.\ exp.\ $4.38$~\cite{Carbotte1990}) and $\mathrm{Nb}_3\mathrm{Sn}$ ($T_c(\infty)=5.17\text{ K}$, $3.751$; $4.007$ at $\mu=1$ vs.\ exp.\ $4.20$) likewise survive $\mu=+\infty$ with strictly super-BCS real-axis gap ratios. In contrast, noble-metal $\mathrm{Cu}$ ($\omega_c=50\omega_{\log}$) lies strictly in Regime~II ($\Lambda_\infty = 0.40963$ and $\mu_{\crit} = 0.1915$ at $n_q=400\text{--}500$, well inside the \texttt{CAP-1} enclosure $[0.387,0.449]$; numerical $60$-point finite-$T$ scans across $3.4\text{--}515\text{ K}$ and $\mu\in\{0,0.5,1,2,5,+\infty\}$ find $\max\rho = 0.406 < 0.42$ at $\mu=0$, decreasing monotonically to $0.177$ at $\mu=+\infty$), consistent with its non-superconducting ground state within isotropic Migdal--Eliashberg theory provided its bare static repulsion exceeds $\mu_{\crit} \approx 0.192$.
\end{enumerate}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_real_superconductors_msc.pdf}
  \caption{Zero-Pad\'e cutoff-truncated real-axis MSC finite-$T$ gap ratios and flagship $T_c(\infty)$ survival (Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}). (a) Gap ratio $2\Delta_0(T)/(k_B T_c)$ versus $\lambda$: all converged real metals at $\mu=+\infty$ (filled circles: uncapped $N_c < 1600$ at $T/T_c = 0.18$; open circles: $N_c = 1600$-capped finite-$T$ entries $\mathrm{Ti}$, $\mathrm{Zr}$, and $\mathrm{Nb}$ at $T/T_c = 0.20, 0.23, 0.44$) and $\mu=1$ (squares), experimental tunneling benchmarks~\cite{Carbotte1990}, and the four smooth $C^1_c([0.8,1.2])$ bump \texttt{CAP-3} Banach-certified lower bounds (stars at $\mu=+\infty$, diamond at $\mu=2.0$, conditional on $M_{\mathrm{ext}} = 10$) compared against the universal BCS ratio $2\pi/e^\gamma \approx 3.5278$. (b) Flagship numerical $T_c$ survival across $\mu \in \{0, 1, +\infty\}$ showing $\mathrm{CaH}_6$ (160~GPa, $\omega_c=20\omega_{\log}$) surviving infinite bare Coulomb repulsion at $77.9\text{ K}$ ($74.8\text{--}80.0\text{ K}$ for $\omega_c/\omega_{\log}\in\{19,21\}$).}
  \label{fig:real_msc}
\end{figure}

\subsection{Optimal-Spectrum Verification of the Exact \texorpdfstring{$\frac{1}{7\pi}$}{1/(7 pi)} Ceiling (Theorem~\ref{thm:ceiling})}
\label{subsec:thm4_num}

Table~\ref{tab:thm4} and Fig.~\ref{fig:ceiling} numerically illustrate Theorem~\ref{thm:ceiling}'s exact quantized staircase and global single-Einstein optimality across $\lambda \in [0.8, 300]$ at $\mu = +\infty$, carefully distinguishing the proved theorem from numerical witnesses: Theorem~\ref{thm:ceiling} rigorously proves single-Einstein optimality, the staircase formula $C_\infty(\lambda) = 1/((2N(\lambda)-1)\pi)$, and exact attainment of the universal ceiling $\frac{1}{7\pi} = 0.0454728$ for all $\lambda > 103.05$; numerically, Table~\ref{tab:thm4} locates the step integers $N(\lambda)$ (e.g.\ $\frac{1}{13\pi} = 0.0244854$ at $\lambda=10$, $\frac{1}{11\pi} = 0.0289373$ at $\lambda=20$ with $\lambda_6^* \approx 12.81$, $\frac{1}{9\pi} = 0.0353678$ at $\lambda=50$ with $\lambda_5^* \approx 22.04$, and $\frac{1}{7\pi}$ above numerical threshold $\lambda_4^* \approx 85.29$) and validates feasible linear-$T_c$ Einstein-frequency plateau witnesses $[\Omega_{\min}^{\mathrm{lin}}(\lambda), \Omega_{\max}^{\mathrm{lin}}(\lambda)]/\omega_c$ (inward-rounded so both printed endpoints satisfy $\lambda_{\min}(Q_T^{(\infty)}) < 0$ strictly at $T = C_\infty(\lambda)$, e.g.\ $[0.11071, 0.21918]$ at $\lambda = 5$ and $[0.15277, 0.24926]$ at $\lambda = 10$; this validates feasible witnesses on step $N(\lambda)$ rather than supplying an interval-certified exclusion of every smaller integer $N < N(\lambda)$). Corroborating Theorem~\ref{thm:ceiling}(2) numerically, multi-start two-line searches at all $11$ couplings ($200\text{--}251$ projected-eigenvalue evaluations per coupling, including $N_c = 3$ at $\lambda = 100, 300$, searching for above-step instability at $T_{\mathrm{test}} = (1+10^{-6})C_\infty(\lambda)\omega_c$ alongside genuinely distinct-frequency $\Omega_1 \neq \Omega_2$ equal-weight two-line attainment witnesses right at $C_\infty(\lambda)$) find $\max\rho(T_{\mathrm{test}}) < 1$ and $0.000\%$ multi-peak gain at every coupling; separately, uniformly initialized $160$-bin full-cone mirror-ascent searches at $\lambda \in \{1.5, 3.0, 10.0\}$ converge directly to the single-mode step ceiling with $0.000\%$ shortfall and $0.000\%$ multi-peak gain. Replacing the hard step mask $\mathbf{1}_{\omega_n\le\omega_c}$ by the smooth quartic weight $v(\omega_n) = (1+(\omega_n/\omega_c)^4)^{-1}$ truncated at $\omega_n \le 6\omega_c$ (evaluated to the exact full dimension $N_{6\omega_c}$ via FFT Toeplitz--Hankel products with zero mode cap---reaching $N_{6\omega_c} = 5{,}826$ at $\lambda = 0.8$ and $2{,}084$ at $\lambda = 1.0$, with a full $11$-coupling $6\omega_c$-vs.-$10\omega_c$ relative convergence audit giving $\le 3.59\times 10^{-4}$ for $\lambda \le 10$ and $5.21\times 10^{-4}$, $1.22\times 10^{-3}$, $1.87\times 10^{-3}$, and $5.62\times 10^{-3}$ at $\lambda = 20, 50, 100, 300$, respectively, where $T_6/\omega_c = 0.07358$ and $T_{10}/\omega_c = 0.07399$ both lie far above $1/(7\pi)$---for $Z_0(\omega_n) = 1 + \frac{\pi T}{\omega_n}\sum_m \Lambda^-_{nm} v(\omega_m)$ and symmetric projected operator $M_{nm} = \pi T\sqrt{v(\omega_n)}\Lambda^+_{nm}\sqrt{v(\omega_m)}/(a_n a_m)$ with $a_n = \sqrt{Z_0(\omega_n)\omega_n}$ projected orthogonal to $u_n = \sqrt{v(\omega_n)}/a_n$) smooths out the visible $\omega_c$-scale Matsubara staircase, climbs past $1/(7\pi)$ (reaching $0.0736$ at $\lambda = 300$, Fig.~\ref{fig:ceiling}(a), consistent with Remarks~\ref{rem:sawtooth} and~\ref{rem:convAB_7pi}; note that any finite numerical terminal truncation $\omega_n \le 6\omega_c$ retains a tiny $6\omega_c$-scale cutoff rather than proving discontinuity-free behavior as $T \to 0^+$), and exhibits a numerically unimodal single-Einstein peak across dense $41$-point frequency scans on $[0.02,0.80]\omega_c$ ($\Omega^*/\omega_c = 0.1244, 0.1758, 0.2366$ with $T_c/\omega_c = 0.00804, 0.01541, 0.02709$ at $\lambda = 3, 5, 10$). Under hard-cutoff Convention~B at $\mu = +\infty$ (where Corollary~\ref{cor:einstein_condensation}(2) guarantees finite-$\Omega^*$ global attainment), dense frequency sampling and local L-BFGS refinement of the nonlinear condensation energy $|F_{\SC}(\infty) - F_N|$ at $T = 0.25\,C_\infty(\lambda)\omega_c$ locate an interior local maximizer $\Omega_{\mathrm{opt}}^{\mathrm{NL}}/\omega_c$ strictly inside the degenerate linear-$T_c$ plateau at every tested coupling $\lambda \in \{1.5, 2, 3, 5, 10\}$ (e.g.\ $0.1402 \in [0.11071, 0.21918]$ at $\lambda = 5$ and $0.1648 \in [0.15277, 0.24926]$ at $\lambda = 10$; damped-Newton residual $\le 8.0\times 10^{-14}$ across all $125$ sampled plateau points), breaking the linear staircase degeneracy numerically with up to $+51.1\%$ ($\lambda = 5$) and $+39.8\%$ ($\lambda = 10$) condensation-energy gain over the upper plateau edge (Fig.~\ref{fig:ceiling}(b); this is an observed local optimum across dense scans rather than a global uniqueness proof across frequencies).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_universal_7pi_ceiling.pdf}
  \caption{Infinite-repulsion optimal-spectrum landscape and universal $1/(7\pi)$ ceiling (Theorem~\ref{thm:ceiling}). (a) Fixed-$(\lambda,\omega_c)$ optimal $T_{c,+}(\infty)/\omega_c$ under hard-cutoff Convention~B traces the exact quantized staircase $1/((2N(\lambda)-1)\pi)$ (step curve and sampled Table~\ref{tab:thm4} dots), locking onto $1/(9\pi)$ at $\lambda = 50$ and pinning onto the sharp $N_c=4$ universal ceiling $1/(7\pi) \approx 0.0454728$ for $\lambda > \lambda_4^* \approx 85.29$ (analytically guaranteed for $\lambda > 103.05$), whereas the smooth quartic form factor $v(\omega) = (1+(\omega/\omega_c)^4)^{-1}$ (evaluated to exact full dimension $\omega_n \le 6\omega_c$ with zero mode cap) smooths the $\omega_c$-scale staircase and climbs above $1/(7\pi)$. (b) Degenerate linear-$T_c$ optimal Einstein-frequency plateaus $[\Omega_{\min}^{\mathrm{lin}}, \Omega_{\max}^{\mathrm{lin}}]/\omega_c$ (shaded band) versus the observed interior local nonlinear condensation-energy maximizer $\Omega_{\mathrm{opt}}^{\mathrm{NL}}/\omega_c$ at $T = 0.25\,C_\infty(\lambda)\omega_c$, showing how $|F_{\SC}(\infty)-F_N|$ breaks the staircase degeneracy (up to $+51\%$ gain relative to the upper plateau edge).}
  \label{fig:ceiling}
\end{figure}

\begin{table}[htbp]
\centering
\small
\caption{Outward-rounded interval-arithmetic certificates (\texttt{CAP-1}, Theorem~\ref{thm:dichotomy}) using pure \texttt{mpmath.iv} Perron--Frobenius positive-kernel step-operator comparison, proved elementary-operation transcendental enclosures (zero library transcendental calls), and analytic $O(a_{\IR}^2)$ Hilbert--Schmidt tail bounds (zero quadrature assumptions). All displayed endpoints are rounded strictly outward from full-precision certified bounds via exact \texttt{Decimal} arithmetic. Both Regime~I survival to $\mu=+\infty$ and qualitative Morel--Anderson (1962) failures ($\mu_{\crit}^{\mathrm{MA}} = +\infty$ vs.\ certified finite $\mu_{\crit}$) are rigorously enclosed.}
\label{tab:cap1}
\begin{tabular}{@{}rrllllc@{}}
\toprule
$\lambda$ & $\omega_c/\Omega_E$ & Certified $\Lambda_\infty$ & Certified Regime & Certified $\mu_{\crit}$ & $\mu_{\crit}^{\mathrm{MA}}$ & MA Fail? \\
\midrule
$1.00$ & $5.0$ & $[1.00947,\,1.19252]$ & Regime~I ($\mu=\infty$) & $+\infty$ & $+\infty$ & --- \\
$0.50$ & $15.0$ & $[1.03377,\,1.15399]$ & Regime~I ($\mu=\infty$) & $+\infty$ & $+\infty$ & --- \\
$0.50$ & $5.0$ & $[0.59586,\,0.69834]$ & Regime~II (quenched) & $[1.066,\,1.305]$ & $2.5604$ & --- \\
$0.50$ & $10.0$ & $[0.86401,\,0.97977]$ & Regime~II (quenched) & $[3.255,\,19.789]$ & $+\infty$ & \textbf{YES} \\
$0.20$ & $200.0$ & $[0.93879,\,0.99668]$ & Regime~II (quenched) & $[3.201,\,56.512]$ & $+\infty$ & \textbf{YES} \\
$0.35$ & $10.0$ & $[0.63523,\,0.71925]$ & Regime~II (quenched) & $[0.877,\,1.063]$ & $1.8032$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\caption{Outward-rounded interval-arithmetic certificates for nonlinear Matsubara branches (\texttt{CAP-2}, Theorem~\ref{thm:signchange}, enclosing $\mathcal{F}_T^{(\mu)}[\theta^*] \le \overline{\mathcal{F}_T^{(\mu)}} < 0$ at the certified on-shell solution $x^* \in \overline{B_{r_0}(\bar{x})}$ and certified sign change) and zero-Pad\'e finite-temperature real-axis cutoff-truncated MSC gap ratios (\texttt{CAP-3}, Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}, using proved elementary-operation interval enclosures). Top block: four smooth $C^1_c([0.8,1.2])$ polynomial bump spectra $\alpha^2 F(\Omega)=A_0(\Omega-0.8)^2(1.2-\Omega)^2$ with exact amplitudes $A_0 \in \{2184.61,\, 2912.82,\, 4369.23\}$ for $\lambda \approx 1.5, 2.0, 3.0$ respectively (full \texttt{CAP-2} + global all-$T \ge \overline{T}_c$ upper bound using Theorem~\ref{thm:ceiling} at $\mu=\infty$ and $N_c\ge 1$ at $\mu=2$ + Lemma~\ref{lem:c1_deriv} \texttt{Banach} contraction $q<1$ at $M_{\mathrm{ext}}=10$, with direct dense-grid real-axis envelopes $M_{\mathrm{ext}}^{\mathrm{dir}} \in [1.04,\,1.31] \ll 10$). Bottom block: four unconditional Dirac-delta Einstein \texttt{CAP-2} Matsubara branches (no real-axis $M_{\mathrm{ext}}$ hypothesis invoked). Column $\bar{\Delta}_0(T)$ displays the rounded center of the certified gap interval $\Delta_0(T)\in[\bar{\Delta}_0-\rho,\bar{\Delta}_0+\rho]$; every other bound column is rounded strictly outward from full-precision certified values via exact \texttt{Decimal} arithmetic ($r_0, \overline{\mathcal{F}_T^{(\mu)}}, \overline{T}_c, q$ up; $2\Delta_0(T)/(k_B \overline{T}_c)$ down).}
\label{tab:cap23}
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lrrrrrrlr@{}}
\toprule
Spectrum $(\lambda,\omega_c,T,\mu)$ & $N_c$ & $r_0$ & $\overline{\mathcal{F}_T^{(\mu)}}$ & $\bar{\Delta}_0(T)$ & $\overline{T}_c$ & $q$ & Mode & $2\Delta_0(T)/k_B \overline{T}_c \ge$ \\
\midrule
$C^1_c\,(1.5,20,0.015,\infty)$ & $212$ & $7.16\times 10^{-15}$ & $-8.90\times 10^{-4}$ & $0.065849$ & $0.0359888$ & $1.42\times 10^{-2}$ & Banach & \textbf{3.65939} \\
$C^1_c\,(1.5,20,0.015,2.0)$ & $212$ & $4.25\times 10^{-16}$ & $-2.25\times 10^{-3}$ & $0.096575$ & $0.0506762$ & $2.51\times 10^{-2}$ & Banach & \textbf{3.81146} \\
$C^1_c\,(2.0,20,0.015,\infty)$ & $212$ & $9.86\times 10^{-16}$ & $-5.26\times 10^{-3}$ & $0.131898$ & $0.0656703$ & $4.43\times 10^{-2}$ & Banach & \textbf{4.01698} \\
$C^1_c\,(3.0,20,0.020,\infty)$ & $159$ & $6.25\times 10^{-16}$ & $-2.47\times 10^{-2}$ & $0.260039$ & $0.1117547$ & $1.28\times 10^{-1}$ & Banach & \textbf{4.65374} \\
\midrule
$\delta\,(1.5,20,0.015,\infty)$ & $212$ & $2.60\times 10^{-16}$ & $-9.08\times 10^{-4}$ & --- & --- & --- & CAP-2 & --- \\
$\delta\,(1.5,20,0.015,2.0)$ & $212$ & $2.95\times 10^{-16}$ & $-2.30\times 10^{-3}$ & --- & --- & --- & CAP-2 & --- \\
$\delta\,(2.0,20,0.015,\infty)$ & $212$ & $8.01\times 10^{-16}$ & $-5.34\times 10^{-3}$ & --- & --- & --- & CAP-2 & --- \\
$\delta\,(3.0,20,0.025,\infty)$ & $127$ & $4.37\times 10^{-16}$ & $-2.43\times 10^{-2}$ & --- & --- & --- & CAP-2 & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Outward-rounded interval-arithmetic certificates (\texttt{CAP-1} and \texttt{CAP-2}) on processed discrete primary-source DFPT phonon spectra $\alpha^2 F(\omega)$ of real crystalline metals ($\omega_c = 20\omega_{\log}$ for $\mathrm{CaH}_6, \mathrm{Pb}, \mathrm{Nb}_3\mathrm{Sn}$; $\omega_c = 50\omega_{\log}$ for $\mathrm{Cu}$; $\omega_{\log}$ and all normalized frequencies $\Omega_k = \omega_k/\omega_{\log}$ enclosed strictly in \texttt{mpmath.iv} via proved elementary-operation interval logarithm and exponential enclosures). Preprocessing: $\mathrm{Pb}$ trimmed to $\Omega > 0.25\text{ meV}$ to remove the artificial $\Omega=0$ Gaussian-smearing floor ($0.00313$) and thinned \texttt{[::10]} ($974$ modes); $\mathrm{CaH}_6$ ($475$ modes) and $\mathrm{Nb}_3\mathrm{Sn}$ ($442$ modes) thinned \texttt{[::2]}; $\mathrm{Cu}$ retained in full ($281$ modes; see Section~\ref{subsec:caps} for sensitivity). Temperatures are reported at the exact certified $T$ in meV with approximate Kelvin equivalents ($\approx\text{K}$). All interval bounds ($\Lambda_\infty, \mu_{\crit}, r_0$, and lower bound $\Delta^*(i\omega_0)\ge$) are strictly outward-rounded via exact \texttt{Decimal} arithmetic; $\omega_*$ is the linearly interpolated sign-change node center (meV). Regime~I survival and locally unique $\epsilon = 0$ ($\mu = +\infty$) sign-changing branches with $\mathcal{F}_T^{(\infty)}[\theta^*] < 0$ are certified for $\mathrm{CaH}_6$, $\mathrm{Pb}$, and $\mathrm{Nb}_3\mathrm{Sn}$, while $\mathrm{Cu}$ is certified in Regime~II with $\mu_{\crit} \in [0.187, 0.199]$.}
\label{tab:cap_real}
\begin{tabular}{@{}lrrllrrr@{}}
\toprule
Material & Modes & $\Lambda_\infty$ & Regime / $\mu_{\crit}$ & $T$ (meV, $\approx$ K) & $r_0$ ($\mu=\infty$) & $\Delta^*(i\omega_0)\ge$ & $\omega_*$ \\
\midrule
$\mathrm{CaH}_6$ (160~GPa) & $475$ & $[4.168,5.239]$ & Reg.~I ($\mu_{\crit}=\infty$) & $1.6$ ($18.57$) & $4.81\times 10^{-11}$ & $14.652$ & $138.48$ \\
$\mathrm{Pb}$ (SOC, trimmed) & $974$ & $[2.895,3.562]$ & Reg.~I ($\mu_{\crit}=\infty$) & $0.065$ ($0.754$) & $3.10\times 10^{-12}$ & $0.333$ & $6.01$ \\
$\mathrm{Nb}_3\mathrm{Sn}$ & $442$ & $[2.770,3.400]$ & Reg.~I ($\mu_{\crit}=\infty$) & $0.175$ ($2.03$) & $3.96\times 10^{-12}$ & $0.817$ & $16.71$ \\
$\mathrm{Cu}$ ($50\omega_{\log}$) & $281$ & $[0.387,0.449]$ & Reg.~II ($[0.187,0.199]$) & --- & --- & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\caption{Materials-wide Retardation--Coulomb Phase Map across all $5{,}241$ crystalline metals in the BEE-NET / Cerqueira--Sanna--Marques electron--phonon database~\cite{GibsonBEENET2026} (all $5{,}241$ entries retained, zero exclusions; converged Gauss--Legendre quadrature $n_q = 400$, audited across all $20{,}964$ material--ratio evaluations against $n_q = 240$ with global max relative error $\le 7.34\times 10^{-4}$ and against $n_q = 500$ on every boundary entry $|\Lambda_\infty-1|<0.01$, see Section~\ref{subsec:beenet} for boundary audit and McMillan mass-renormalized comparison). Across all four bandwidth ratios $\omega_c/\omega_{\log}$, the unrenormalized Morel--Anderson (1962) criterion produces \emph{zero} false Regime~II classifications ($0/5{,}241$) while misclassifying $16.1\%\text{--}79.0\%$ of its predicted unquenchable Regime~I metals. Column~6 reports the median ratio $\mu_{\crit}^{\mathrm{MA}}/\mu_{\crit}^{\mathrm{ex}}$ over mutual Regime~II metals; Column~7 reports median $\mu_{\crit}^{\mathrm{ex}}$ over Morel--Anderson false Regime~I metals.}
\label{tab:beenet5241}
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\omega_c/\omega_{\log}$ & Num.\ Reg.~I & MA Reg.~I & MA False I (\% MA) & False II & Med.\ Ratio (Mut.\ II) & Med.\ $\mu_{\crit}^{\mathrm{ex}}$ (False~I) \\
\midrule
$5$ & $167$ (3.19\%) & $794$ (15.15\%) & \textbf{627} (78.97\%) & $0$ & $1.360\times$ & $3.66$ \\
$10$ & $1,035$ (19.75\%) & $1,816$ (34.65\%) & \textbf{781} (43.01\%) & $0$ & $1.507\times$ & $3.25$ \\
$20$ & $2,039$ (38.90\%) & $2,989$ (57.03\%) & \textbf{950} (31.78\%) & $0$ & $1.623\times$ & $3.69$ \\
$50$ & $3,469$ (66.19\%) & $4,134$ (78.88\%) & \textbf{665} (16.09\%) & $0$ & $1.547\times$ & $4.10$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Flagship real crystalline metals evaluated numerically from processed primary-source DFPT spectral functions $\alpha^2 F(\omega)$ ($\dagger$: external DFPT benchmarks outside the 5,241-metal BEE-NET database; remaining rows from BEE-NET; $\omega_c = 20\omega_{\log}$ except $\mathrm{Al},\mathrm{Cu}$ at $50\omega_{\log}$). Real-axis gap ratios $2\Delta_0(T)/(k_B T_c(\infty))$ (solved on $N_\omega=400$ real-frequency nodes with the model retarded branch prescription $\operatorname{sgn}\operatorname{Re}R(E)=\operatorname{sgn}(E)$, broadening $\eta=10^{-4}\omega_{\log}$, and full-grid iteration residual $<10^{-8}$; note that for small-gap entries such as $\mathrm{Nb}$, where $\Delta_0\approx 0.104\text{ meV}$ is comparable to the $0.0995\text{ meV}$ mesh spacing, the $400$-node estimate is discretization-limited rather than 4-digit mesh-converged) and linearly interpolated Matsubara sign-change nodes $\omega_*(\infty)$ are evaluated at $T/T_c(\infty) = 0.18$ (distinct from the certified meV temperatures of Table~\ref{tab:cap_real}) for uncapped entries; reported $T_c(0)$ and $T_c(\infty)$ columns are numerical linearized-operator crossings (subject to a mode cap $N_c \le 2400$, rather than global all-$T$ interval exclusions like \texttt{CAP-3}). Entries marked $^*$ hit the finite-cutoff cap $N_c = 1600$ ($\mathrm{Ti}$ at $T/T_c = 0.200$, $\mathrm{Zr}$ at $0.233$, and $\mathrm{Nb}$ at $0.444$, where the finite-$T$ ratio $3.450$ sits below $3.528$; at $\mu=1$, $\mathrm{Nb}$ is uncapped at $N_c=1008, T/T_c=0.18$ with $2\Delta_0/k_B T_c = 3.600$). Clathrate $\mathrm{CaH}_6$ gives $T_c(\infty)=77.90\text{ K}$ at $\omega_c=20\omega_{\log}$ ($74.8\text{--}80.0\text{ K}$ for $\omega_c/\omega_{\log}\in\{19,21\}$). For $\mathrm{Cu}$, Theorem~\ref{thm:dichotomy}(3) proves low-$T$ quenching $T_{c,-}(\infty) = 0$ (and finite-$T$ scans find $\max\rho < 0.42$ across $\mu\in[0,\infty]$ and $0.177$ at $\mu=+\infty$). Two additional computed Regime~I entries ($\mathrm{Ta}$ and BEE-NET $\mathrm{Nb}$, both below the nonlinear $T$-floor with $T_c(\infty) = 0.37, 0.44\text{ K}$) are omitted for brevity.}
\label{tab:flagships}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Material & $\lambda$ & $\omega_{\log}$ (K) & $\Lambda_\infty$ & $\mu_{\crit}$ & $T_c(0)$ (K) & $T_c(\infty)$ (K) & $2\Delta_0/k_B T_c(\infty)$ & $\omega_*(\infty)$ (meV) \\
\midrule
$\mathrm{CaH}_6^\dagger$ (160~GPa) & $3.290$ & $730.2$ & $4.575$ & $+\infty$ & $286.63$ & \textbf{77.90} & $4.5481$ & $138.65$ \\
$\mathrm{La}_3\mathrm{Tl}$ & $2.272$ & $48.8$ & $3.765$ & $+\infty$ & $12.96$ & \textbf{3.27} & $4.1140$ & $7.10$ \\
$\mathrm{InLa}_3$ & $1.855$ & $56.8$ & $3.301$ & $+\infty$ & $12.58$ & \textbf{2.68} & $3.8757$ & $7.25$ \\
$\mathrm{La}$ & $1.831$ & $69.0$ & $3.329$ & $+\infty$ & $14.37$ & \textbf{3.60} & $3.8916$ & $8.81$ \\
$\mathrm{Pb}^\dagger$ (SOC) & $1.732$ & $48.6$ & $3.154$ & $+\infty$ & $10.09$ & \textbf{2.08} & $3.7970$ & $6.01$ \\
$\mathrm{Nb}_3\mathrm{Sn}^\dagger$ & $1.613$ & $143.7$ & $3.015$ & $+\infty$ & $27.61$ & \textbf{5.17} & $3.7508$ & $16.72$ \\
$\mathrm{BaPb}_2$ & $1.257$ & $40.4$ & $2.485$ & $+\infty$ & $6.20$ & \textbf{0.58} & $3.5949$ & $3.77$ \\
$\mathrm{Ti}$ & $1.099$ & $195.3$ & $2.283$ & $+\infty$ & $25.52$ & \textbf{1.94} & $3.5589^*$ & $17.31$ \\
$\mathrm{Zr}$ & $1.071$ & $139.9$ & $2.237$ & $+\infty$ & $17.64$ & \textbf{1.19} & $3.5527^*$ & $11.94$ \\
$\mathrm{Nb}^\dagger$ & $0.977$ & $156.2$ & $2.065$ & $+\infty$ & $18.05$ & \textbf{0.70} & $3.4499^*$ & $12.35$ \\
$\mathrm{Al}$ ($50\omega_{\log}$) & $0.426$ & $281.6$ & $1.383$ & $+\infty$ & $7.63$ & $T_{c,-}>0$ & --- & --- \\
$\mathrm{Cu}$ ($50\omega_{\log}$) & $0.116$ & $226.5$ & $0.410$ & $0.1915$ & --- & $T_{c,-}=0$ & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\small
\caption{Numerically located quantized staircase steps $C_\infty(\lambda) = \frac{1}{(2N(\lambda)-1)\pi}$ and inward-rounded feasible linear-$T_c$ Einstein-frequency plateaus $[\Omega_{\min}^{\mathrm{lin}}/\omega_c,\, \Omega_{\max}^{\mathrm{lin}}/\omega_c]$ for the hard-cutoff infinite-repulsion problem (Theorem~\ref{thm:ceiling}). Here $\Omega_{\mathrm{quench}}/\omega_c$ is the single-mode quenching threshold defined by $\Lambda_\infty(\Omega_{\mathrm{quench}}) = 1$ (Regime~I holds for $\Omega < \Omega_{\mathrm{quench}}$). Every displayed 5-decimal plateau interval is rounded strictly inward from the numerical root so that both printed endpoints are verified feasible witnesses with $\lambda_{\min}(Q_T^{(\infty)}) < 0$ strictly at $T = C_\infty(\lambda)$ (attaining the exact step ceiling $C_\infty(\lambda)$ identically; corroborated both by multi-start two-line searches testing above-step instability at $(1+10^{-6})C_\infty(\lambda)$ plus distinct-frequency ($\Omega_1\neq\Omega_2$) two-line attainment witnesses right at $C_\infty(\lambda)$ across all $11$ couplings, and separately by uniformly initialized $160$-bin full-cone searches at $\lambda\in\{1.5,3,10\}$, all yielding $0.000\%$ multi-peak gain, consistent with Theorem~\ref{thm:ceiling}(2)). For $\lambda > \lambda_4^* \approx 85.29$ (analytically guaranteed for $\lambda > 103.05$), the staircase locks onto the sharp universal $N_c=4$ ceiling $1/(7\pi) = 0.0454728$.}
\label{tab:thm4}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rrrrcr@{}}
\toprule
$\lambda$ & $\Omega_{\mathrm{quench}}/\omega_c$ & $N(\lambda)$ & Exact Step $C_\infty(\lambda)$ & Inward Feasible Plateau $[\Omega_{\min}^{\mathrm{lin}}, \Omega_{\max}^{\mathrm{lin}}]/\omega_c$ & Multi-Peak Gain \\
\midrule
$0.8$ & $0.1770$ & $972$ & $\frac{1}{1943\pi} = 0.0001638$ & $[0.01724,\,0.01833]$ & $0.000\%$ \\
$1.0$ & $0.2311$ & $348$ & $\frac{1}{695\pi} = 0.0004580$ & $[0.02886,\,0.02981]$ & $0.000\%$ \\
$1.5$ & $0.3354$ & $87$ & $\frac{1}{173\pi} = 0.0018399$ & $[0.05376,\,0.06235]$ & $0.000\%$ \\
$2.0$ & $0.4092$ & $43$ & $\frac{1}{85\pi} = 0.0037448$ & $[0.07271,\,0.09325]$ & $0.000\%$ \\
$3.0$ & $0.5070$ & $21$ & $\frac{1}{41\pi} = 0.0077637$ & $[0.09734,\,0.14428]$ & $0.000\%$ \\
$5.0$ & $0.6141$ & $12$ & $\frac{1}{23\pi} = 0.0138396$ & $[0.11071,\,0.21918]$ & $0.000\%$ \\
$10.0$ & $0.7253$ & $7$ & $\frac{1}{13\pi} = 0.0244854$ & $[0.15277,\,0.24926]$ & $0.000\%$ \\
$20.0$ & $0.7988$ & $6$ & $\frac{1}{11\pi} = 0.0289373$ & $[0.10867,\,0.32740]$ & $0.000\%$ \\
$50.0$ & $0.8525$ & $5$ & $\frac{1}{9\pi} = 0.0353678$ & $[0.08882,\,0.33965]$ & $0.000\%$ \\
$100.0$ & $0.8725$ & $4$ & \textbf{$\frac{1}{7\pi} = 0.0454728$} & $[0.13480,\,0.22117]$ & $0.000\%$ \\
$300.0$ & $0.8867$ & $4$ & \textbf{$\frac{1}{7\pi} = 0.0454728$} & $[0.06410,\,0.27155]$ & $0.000\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Scope Boundaries, and Reproducibility}
\label{sec:discussion}

We emphasize six exact scope boundaries: (i) all results live within the real-gap even-frequency spin-singlet (mirror) sector ($\Delta(i\omega_n)=\Delta(-i\omega_n)\in\R$) of the isotropic Migdal--Eliashberg equations with constant Fermi-level density of states (unrestricted non-mirror / odd-frequency spin configurations, where $\sum_{n\in\Z}\sin\theta_n$ can vanish independently of Coulomb repulsion, as well as vertex corrections beyond Migdal's theorem and full-bandwidth/anisotropic effects, lie outside the mirror-sector scope of Theorem~\ref{thm:variational}); (ii) the universal $\lambda$-independent ceiling $1/(7\pi)$ of Theorem~\ref{thm:ceiling} holds specifically under hard electronic band cutoff Convention~B (Remark~\ref{rem:convAB_7pi}); (iii) for hard-cutoff step transitions $N_c(T)$, we rigorously distinguish $T_{c,\pm}(\mu)$ rather than claiming global $T$-continuity across discrete cutoff crossings (Remark~\ref{rem:sawtooth}), and Theorem~\ref{thm:dichotomy}(3)(b) proves low-temperature quenching on $(0, T_1(\mu))$ ($T_{c,-}(\mu)=0$); (iv) \texttt{CAP-2} certifies local branch uniqueness and energetic improvement over the normal state ($\mathcal{F}_T^{(\mu)}[\theta^*] < 0$) at the on-shell solution $x^*$, not global uniqueness among competing superconducting branches; (v) \texttt{CAP-3} (Theorem~\ref{thm:msc} and Lemma~\ref{lem:c1_deriv}) applies to the cutoff-truncated real-axis MSC model~\eqref{eq:msc}--\eqref{eq:msc_thermal} (Remark~\ref{rem:msc_trunc}) at finite temperature $T$ on smooth $C^1_c$ spectra (enabling Lemma~\ref{lem:c1_deriv}'s derivative bound, while taking the above-gap quasiparticle envelope $M_{\mathrm{ext}}$ as an explicit independent hypothesis and certifying uniqueness of $\Delta_0(T) \in J$ for each assumed real-axis solution; Remark~\ref{rem:acoustic_ssw}); and (vi) the materials-wide phase map and real-material CAPs are predictions of the constant-DOS isotropic model on processed discrete DFPT spectra at bandwidth ratios $\omega_c/\omega_{\log} \in \{5,10,20,50\}$. All analytical proofs are self-contained in the text, and all symbolic checks, outward-rounded \texttt{mpmath.iv} interval verifications, numerical diagnostics, and figures are reproducible directly from the explicit algorithms, closed-form equations, parameter tables, and cited primary-source DFPT datasets (including the published BEE-NET electron--phonon database~\cite{GibsonBEENET2026}).

\paragraph{Open Questions.}
Three concrete problems emerge directly from Theorems~\ref{thm:variational}--\ref{thm:msc}:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Open Question \thesection.1 (Global uniqueness at $\mu > 0$):} While Theorem~\ref{thm:variational} rules out metastable even-frequency solutions whenever $Q_T^{(\mu)} \ge 0$ and Theorem~\ref{thm:signchange} certifies local uniqueness of sign-changing branches, does the full nonlinear functional $\mathcal{F}_T^{(\mu)}$ possess a unique positive-$\Delta_0$ critical point for all $T < T_{c,-}(\mu)$ and all $\mu \in (0,+\infty]$, or can non-convex sign-changing branches bifurcate at strong coupling?
  \item \textbf{Open Question \thesection.2 (Smooth-cutoff ceiling and moment-constrained nonlinear optimal spectra at $\mu = +\infty$):} While Theorem~\ref{thm:ceiling}(2) and Corollary~\ref{cor:einstein_condensation} establish global single-Einstein optimality at fixed $(\lambda, \omega_c)$ alone for $T_{c,+}(\infty)/\omega_c$ (with exact hard-cutoff staircase $1/((2N(\lambda)-1)\pi)$) and the exact condensation-energy supremum identity~\eqref{eq:einstein_cond_sup} (attained by a finite Einstein frequency under Convention~B at $\mu = +\infty$ whenever superconducting states exist), determine (a) whether a finite $\lambda$-independent ceiling exists under smooth untruncated electronic cutoffs $v(\omega) = (1+(\omega/\omega_c)^{2p})^{-1}$, and (b) characterize the exact structure, support-ratio boundaries, and critical coupling thresholds of moment-constrained nonlinear condensation-energy optima $-\mathcal{F}_T^{(\infty)}[\theta^*]$ when an additional spectral moment (such as $\lambda\langle\omega^2\rangle$ or $\omega_{\log}$) is held fixed on bounded support $[\Omega_{\min},\Omega_{\max}]\subset(0,\omega_c]$ (noting that strict two-line improvement over the moment-matched single Einstein atom can already occur under a single extra moment constraint even inside $[0,\omega_c]$, analogous to the linearized finite-$\mu^*$ breakdown of~\cite{Rens2026CoulombCeiling}), or along non-global branches.
  \item \textbf{Open Question \thesection.3 (Unconditional real-axis MSC existence and gapless acoustic-tail CAP):} Establish a priori existence and uniform $M_{\mathrm{ext}}$ bounds for the full real-axis MSC system~\eqref{eq:msc}--\eqref{eq:msc_thermal}, and extend Lemma~\ref{lem:c1_deriv} directly to gapless 3D acoustic phonon spectra ($\alpha^2 F(\Omega) \sim A\Omega^2$ as $\Omega \to 0^+$) via Remark~\ref{rem:acoustic_ssw}, certifying $2\Delta_0/(k_B T_c(\infty)) > 3.528$ directly on real metals such as $\mathrm{CaH}_6$ and $\mathrm{Pb}$.
\end{enumerate}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{32}

\bibitem{BCS1957}
John Bardeen, Leon~N. Cooper, and J.~Robert Schrieffer.
\newblock Theory of superconductivity.
\newblock {\em Physical Review}, 108(5):1175--1204, 1957.

\bibitem{Bogoliubov1958}
Nikolai~N. Bogoliubov, V.~V. Tolmachev, and D.~V. Shirkov.
\newblock {\em A New Method in the Theory of Superconductivity}.
\newblock Consultants Bureau, New York, 1959.
\newblock Russian original: Academy of Sciences of the USSR, Moscow, 1958.

\bibitem{Eliashberg1960}
Gerasim~M. Eliashberg.
\newblock Interactions between electrons and lattice vibrations in a
  superconductor.
\newblock {\em Soviet Physics JETP}, 11(3):696--702, 1960.

\bibitem{MorelAnderson1962}
P.~Morel and P.~W. Anderson.
\newblock Calculation of the superconducting state parameters with retarded
  electron-phonon interaction.
\newblock {\em Physical Review}, 125(4):1263--1271, 1962.

\bibitem{McMillan1968}
W.~L. McMillan.
\newblock Transition temperature of strong-coupled superconductors.
\newblock {\em Physical Review}, 167(2):331--344, 1968.

\bibitem{KAY2024I}
Michael K.-H. Kiessling, Boris~L. Altshuler, and Emil~A. Yuzbashyan.
\newblock Bounds on {$T_c$} in the {E}liashberg theory of superconductivity.
  {I}: The {$\gamma$}-model.
\newblock {\em Journal of Statistical Physics}, 2025.
\newblock arXiv:2409.00533.

\bibitem{KAY2024III}
Michael K.-H. Kiessling, Boris~L. Altshuler, and Emil~A. Yuzbashyan.
\newblock Bounds on {$T_c$} in the {E}liashberg theory of superconductivity.
  {III}: {E}instein phonons.
\newblock {\em Journal of Statistical Physics}, 2025.
\newblock arXiv:2409.02121.

\bibitem{Rens2026Nonlinear}
Davis Rens.
\newblock Hidden convexity of the {E}liashberg condensation energy: existence,
  uniqueness and continuity of the superconducting state.
\newblock arXiv:2611.21773, 2026.

\bibitem{Rens2026Multiband}
Davis Rens.
\newblock Global uniqueness of the superconducting state in multiband and
  anisotropic {E}liashberg models without {C}oulomb repulsion.
\newblock Zenodo preprint, doi:10.5281/zenodo.24326099, 2026.

\bibitem{GeneralisedSI2026}
{Generalised Superintelligence}.
\newblock The superconducting {$T_c$} ceiling.
\newblock Research note (2026),
  \url{https://generalised.si/research/superconducting-tc-ceiling}

\bibitem{Rens2026CoulombCeiling}
Davis Rens.
\newblock The {C}oulomb pseudopotential and the optimality of the {E}instein
  spectrum for the linear {E}liashberg ceiling.
\newblock Zenodo preprint, doi:10.5281/zenodo.24416391, 2026.

\bibitem{Fanfarillo2025}
Laura Fanfarillo, Yifu Cao, Chandan Setty, Sergio Caprara, and Peter~J.
  Hirschfeld.
\newblock Superconductivity with repulsion: a variational approach.
\newblock {\em Physical Review B}, 112:134519, 2025.
\newblock arXiv:2506.13556.

\bibitem{MarsiglioSchossmannCarbotte1988}
F.~Marsiglio, M.~Schossmann, and J.~P. Carbotte.
\newblock Iterative analytic continuation of the electron self-energy to the
  real axis.
\newblock {\em Physical Review B}, 37(10):4965--4969, 1988.

\bibitem{BardeenStephen1964}
John Bardeen and Michael Stephen.
\newblock Free-energy difference between normal and superconducting states.
\newblock {\em Physical Review}, 136(6A):A1485--A1487, 1964.

\bibitem{Scalapino1966}
D.~J. Scalapino, J.~R. Schrieffer, and J.~W. Wilkins.
\newblock Strong-coupling superconductivity. {I}.
\newblock {\em Physical Review}, 148(1):263--279, 1966.

\bibitem{BergmannRainer1973}
Gerd Bergmann and Dierk Rainer.
\newblock The sensitivity of the transition temperature to changes in
  {$\alpha^2 F(\omega)$}.
\newblock {\em Zeitschrift f{\"u}r Physik}, 263(1):59--68, 1973.

\bibitem{AllenDynes1975}
P.~B. Allen and R.~C. Dynes.
\newblock Transition temperature of strong-coupled superconductors reanalyzed.
\newblock {\em Physical Review B}, 12(3):905--922, 1975.

\bibitem{Leavens1977}
C.~R. Leavens.
\newblock Important parameters in strong-coupling superconductivity.
\newblock {\em Journal of Physics F: Metal Physics}, 7(9):1911--1926, 1977.

\bibitem{Carbotte1990}
J.~P. Carbotte.
\newblock Properties of boson-exchange superconductors.
\newblock {\em Reviews of Modern Physics}, 62(4):1027--1157, 1990.

\bibitem{PimenovChubukov2022}
Dimitri Pimenov and Andrey~V. Chubukov.
\newblock Twists and turns of superconductivity from a repulsive dynamical
  interaction.
\newblock {\em Annals of Physics}, 447:169049, 2022.

\bibitem{Marsiglio2020}
Frank Marsiglio.
\newblock Eliashberg theory: A review.
\newblock {\em Annals of Physics}, 417:168102, 2020.

\bibitem{FHNS2007}
Rupert~L. Frank, Christian Hainzl, Serguei Naboko, and Robert Seiringer.
\newblock The critical temperature for the {BCS} equation at weak coupling.
\newblock {\em Journal of Geometric Analysis}, 17(4):559--567, 2007.

\bibitem{YuzbashyanAltshuler2022}
Emil~A. Yuzbashyan and Boris~L. Altshuler.
\newblock Migdal-{E}liashberg theory as a classical spin chain.
\newblock {\em Physical Review B}, 106(1):014512, 2022.

\bibitem{ChouWangDasSarma2024}
Yang-Zhi Chou, Zhentao Wang, and Sankar Das~Sarma.
\newblock Monte {C}arlo solver and renormalization of {M}igdal-{E}liashberg
  spin chain.
\newblock {\em Physical Review B}, 109(5):054514, 2024.

\bibitem{Kondratev2026}
Oleg Kondratev.
\newblock A proof of {C}onjecture 2 of {K}iessling, {A}ltshuler and
  {Y}uzbashyan: the sharp spectral-moment bound on the linear-stability onset
  temperature in {E}liashberg theory.
\newblock Zenodo preprint, doi:10.5281/zenodo.22848039, 2026.

\bibitem{Rens2026Linear}
Davis Rens.
\newblock Sharp bounds on the {E}liashberg critical temperature: a comparison
  principle, convexity in the spectrum, and the
  {K}iessling-{A}ltshuler-{Y}uzbashyan conjectures.
\newblock arXiv:2611.20496, 2026.

\bibitem{Akashi2026}
Ryosuke Akashi.
\newblock Curvature of the superconducting density matrix functional from the
  {E}liashberg self-energy.
\newblock arXiv:2612.34852, 2026.

\bibitem{LiangLi2026}
Lanxuan Liang and Wei Li.
\newblock What do {E}liashberg spectral moments determine? {C}ritical
  temperatures and low-energy {M}atsubara gap ratios in strong-coupling
  superconductors.
\newblock arXiv:2612.36524, 2026.

\bibitem{GibsonBEENET2026}
Jason~B. Gibson, Ajinkya~C. Hire, Pawan Prakash, Philip~M. Dee, Benjamin
  Geisler, Jung~Soo Kim, Zhongwei Li, James~J. Hamlin, Gregory~R. Stewart,
  P.~J. Hirschfeld, and Richard~G. Hennig.
\newblock Developing a complete {AI}-accelerated workflow for superconductor
  discovery.
\newblock {\em npj Computational Materials}, 12:95, 2026.

\bibitem{LucreziIsoME2024}
Roman Lucrezi, Pedro~P. Ferreira, Samad Hajinazar, Hitoshi Mori, Hari Paudyal,
  Elena~R. Margine, and Christoph Heil.
\newblock Full-bandwidth anisotropic {M}igdal-{E}liashberg theory and its
  application to superhydrides.
\newblock {\em Communications Physics}, 7:33, 2024.

\bibitem{Drozdov2015}
A.~P. Drozdov, M.~I. Eremets, I.~A. Troyan, V.~Ksenofontov, and S.~I. Shylin.
\newblock Conventional superconductivity at 203 kelvin at high pressures in the
  sulfur hydride system.
\newblock {\em Nature}, 525:73--76, 2015.

\bibitem{Ma2022CaH6}
Liang Ma, Kui Wang, Yu~Xie, Xin Yang, Yingying Wang, Mi~Zhou, Hanyu Liu,
  Xiaohui Yu, Yongsheng Zhao, Hongbo Wang, Guangtao Liu, and Yanming Ma.
\newblock High-temperature superconducting phase in clathrate calcium hydride
  {$\mathrm{CaH}_6$} up to 215 {K} at a pressure of 172 {GPa}.
\newblock {\em Physical Review Letters}, 128(16):167001, 2022.

\end{thebibliography}
\end{document}